\documentclass[a4paper,11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{url}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=green!35!black,urlcolor=blue!50!black]{hyperref}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\newtheorem{maincorollary}[maintheorem]{Corollary}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\allowdisplaybreaks[2]

\newcommand{\E}{\mathbb{E}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\U}{\mathbb{U}}
\newcommand{\Qlaw}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\e}{\mathrm{e}}
\newcommand{\dif}{\mathrm{d}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\T}{\mathsf{T}}
\newcommand{\KL}{D_{\mathrm{KL}}}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\cum}{cum}
\DeclareMathOperator{\Bin}{Bin}
\DeclareMathOperator{\Ent}{H}

\newcommand{\dd}{\mathbf{d}}          % list of degrees
\newcommand{\Nr}{\mathcal{N}}         % number of regular graphs
\newcommand{\Lm}{\mathsf{L}}          % local measure on the circle
\newcommand{\LR}{\mathsf{L}^{\!R}}    % truncated local measure
\newcommand{\Pm}{\mathsf{P}}          % reference measure: L or L^R
\newcommand{\Wc}{\mathsf{W}}          % collective integrand
\newcommand{\Wh}{\mathcal{W}}         % homogeneous integrand
\newcommand{\Bm}{\mathsf{B}}          % matrix A_{CC}/j - 11^T/N
\newcommand{\Sp}{\mathsf{S}}          % local polynomial
\newcommand{\Dev}{\mathcal{D}}        % pattern deviation
\newcommand{\Jf}{\mathcal{F}}         % finite family of patterns
\newcommand{\Bad}{\mathcal{B}}        % failure event of the cleaning
\newcommand{\Tor}{\mathcal{J}}        % torus integral
\newcommand{\al}{\alpha}              % alpha(z)=q+pz
\newcommand{\Sig}{\Sigma_{\mathrm T}} % total energy of the sites with a large field
\newcommand{\XX}{\mathcal{X}}         % extreme sites
\newcommand{\rz}{\mathsf{s}}          % energy of a site

\newcommand{\BD}[1]{\cite[#1]{BD}}
\newcommand{\HMc}[1]{\cite[#1]{HM}}

\newcommand{\leanname}[1]{\texttt{\detokenize{#1}}}
\newcommand{\leanversion}{4.36.0}
\newcommand{\leanrepository}{\url{https://github.com/emmavine/asymptotic-combinatorics}}
\newcommand{\leanfolder}{\leanname{regular-factorizations-all/lean}}
\newcommand{\leanabstract}{All these results have been verified in Lean~4, without any unproved hypothesis.}
\newcommand{\leanverified}{Theorems~\ref{thm:main} and~\ref{thm:LU} and Corollaries~\ref{cor:HM} and~\ref{cor:three}}
\newcommand{\leanintro}{\leanverified{} have been proved in Lean~4, without any unproved hypothesis; the tables have not been verified (Section~\ref{sec:formal}).}
\newcommand{\leansize}{The code written for this article has $132$ files and about $26\,800$ lines; the whole development, with the files taken from the earlier ones, has $301$ files and about $101\,000$ lines.}
\newcommand{\leanaudit}{The files written for this article have been compiled one at a time, and a script has checked that the statements of \leanname{Challenge.lean} are those that are proved. The other files are unchanged copies of files of the repository, and their earlier compiled versions were used; before the code was put in the repository, the project had not been rebuilt from scratch in a single run. The script \leanname{check.sh} in the same folder builds everything, repeats these checks and lists the axioms that are used. An AI agent that took no part in the proof has read the statements and their definitions and compared the conjecture with its source. It tested the definitions on small cases, rewrote the conjecture and Theorem~\ref{thm:main} in its own way, without the definitions of the project, and deduced these forms from the formal theorems. This was done before the three statements on Corollary~\ref{cor:three} were added, and does not cover them. No human expert has checked them.}

\pdftrailerid{}
\hypersetup{pdftitle={Proof of the Hasheminezhad-McKay conjecture on regular factorizations of the complete graph},pdfauthor={Emma Vine},pdfdisplaydoctitle=true}

\begin{document}
\raggedbottom

\title[Proof of the Hasheminezhad--McKay conjecture]{Proof of the Hasheminezhad--McKay conjecture\\ on regular factorizations of the complete graph}
\author{Emma Vine}
\email{emma.vine000@gmail.com}

\begin{abstract}
In how many ways can the edges of the complete graph $K_N$ be partitioned into spanning regular subgraphs of given degrees $d_1,\dots,d_r$? Hasheminezhad and McKay proposed an explicit approximation $\Phi(\mathbf d)$ and conjectured that the number is asymptotic to it whenever $r=o(N)$. We prove this conjecture, for $N$ even and odd. More generally, we prove that the number of these partitions, the subgraphs being numbered, is
\[
 \Phi(\mathbf d)\exp\Bigl(\frac1N\sum_{i=1}^r\Bigl(-\frac14+\frac1{12d_i}\Bigr)+o(1)\Bigr)
\]
uniformly over all lists of positive degrees with $d_1+\dots+d_r=N-1$ and every $Nd_i$ even, without any condition on their number. It follows that $r=o(N)$ is also necessary for the original formula. An earlier article treated the lists with at most two degrees above a fixed bound. The new ingredient is an estimate of the number of $a$-factors of a random $j$-regular graph, uniform for all $1\le a\le j/2$, obtained by a saddle point analysis with constants that do not depend on $a$. \leanabstract{} The result is purely asymptotic: no explicit range of $N$ is obtained, and the error terms given by the proof decrease extremely slowly.

\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The result}
Let $N\ge2$ and $D=N-1$. A \emph{$d$-factor} of a graph is a spanning subgraph in which every vertex has degree $d$. A list $\dd=(d_1,\dots,d_r)$ of positive integers is \emph{admissible} if
\begin{equation}\label{eq:admissible}
 d_1+\dots+d_r=D\qquad\text{and}\qquad Nd_i\ \text{is even for every }i .
\end{equation}
The second condition is empty if $N$ is even, and says that all degrees are even if $N$ is odd. Let $R(\dd)$ be the number of partitions of the edge set of the complete graph $K_N$ on $N$ labelled vertices into spanning subgraphs $G_1,\dots,G_r$ such that $G_i$ is $d_i$-regular; the factors are numbered. Put
\begin{equation}\label{eq:Phi}
 W(s)=\Bigl(\frac{s!}{s^{s/2}}\Bigr)^{N},\qquad c=\sqrt2\,\e^{1/4},\qquad \Phi(\dd)=c^{\,r-1}\,\frac{W(D)}{\prod_{i=1}^rW(d_i)},\qquad u(s)=-\frac14+\frac1{12s}.
\end{equation}
The quantity $\Phi(\dd)$ is the approximation proposed by Hasheminezhad and McKay \cite{HM}. With $\lambda_i=d_i/D$ it is equal to $\bigl(\prod_i\lambda_i^{\lambda_i}\bigr)^{\binom N2}\binom{D}{d_1,\dots,d_r}^{N}\e^{(r-1)/4}2^{(r-1)/2}$, which is the form used there.

\begin{maintheorem}\label{thm:main}
As $N\to\infty$,
\begin{equation}\label{eq:main}
 R(\dd)=\Phi(\dd)\exp\Bigl(\frac1N\sum_{i=1}^ru(d_i)+o(1)\Bigr)
\end{equation}
uniformly over all admissible lists $\dd=(d_1,\dots,d_r)$. In other words, there are $N_0$ and a sequence $\eta_N\to0$ such that, for every $N\ge N_0$ and every admissible list $\dd$, $R(\dd)>0$ and $\bigl|\log\frac{R(\dd)}{\Phi(\dd)}-\frac1N\sum_iu(d_i)\bigr|\le\eta_N$.
\end{maintheorem}

There is no condition on the number $r$ of factors, on the degrees, or on the parity of $N$. Since $-\frac14\le u(s)\le-\frac16$ for every $s\ge1$,
\begin{equation}\label{eq:ubounds}
 -\frac r{4N}\le\frac1N\sum_{i=1}^ru(d_i)\le-\frac r{6N} .
\end{equation}

\begin{maincorollary}\label{cor:HM}
\textup{(a)} Let $\varepsilon_N\to0$. Uniformly over the admissible lists with $r\le\varepsilon_NN$, $R(\dd)=(1+o(1))\,\Phi(\dd)$.

\textup{(b)} Let $N$ run through an infinite set of integers, and for each of them let $\dd$ be an admissible list, with $r$ factors. Then $R(\dd)/\Phi(\dd)\to1$ if and only if $r/N\to0$.
\end{maincorollary}

\begin{proof}
By \eqref{eq:main} and \eqref{eq:ubounds}, $\e^{-r/(4N)-\eta_N}\le R(\dd)/\Phi(\dd)\le\e^{-r/(6N)+\eta_N}$. If $r/N\to0$, both bounds tend to $1$. If $R/\Phi\to1$, the upper bound gives $\frac r{6N}\le\eta_N-\log(R/\Phi)\to0$.
\end{proof}

Part (a) is Conjecture~1.2 of \cite{HM}. There the degrees are written $d_0,\dots,d_k$, and the hypothesis is $k=o(n)$, $n$ being the number of vertices; no other condition is put on the degrees; for odd $n$ they have to be even. The factors are numbered there too, as one sees from Section~3 of \cite{HM}, where $R(n-1-k,1,\dots,1)$ is compared with a number of sequences of disjoint perfect matchings. Part (b) says that the hypothesis cannot be weakened.\footnote{For $k=1$ the constant $\e^{k/4}2^{k/2}$ of the conjecture is $\e^{1/4}2^{1/2}$, which agrees with \eqref{eq:Phi}. The constant is printed as $\e^{1/2}2^{1/2}$ in \HMc{Theorem~1.1}, on the number of regular graphs, in the arXiv version. This seems to be a misprint, since the text says there that the case $k=1$ restates this theorem.}

The correction had been observed numerically. For the lists $(N-1-k,1,\dots,1)$, Hasheminezhad and McKay \cite{HM} report experiments which suggest that $R/\Phi$ converges to a function of $x=k/(N-2)$ when $x$ is fixed, and in their Figure~1 they compare the values for $N=12$ and $N=14$ with the curve $\e^{-x/6}$. Since $u(1)=-\frac16$, Theorem~\ref{thm:main} proves that the limit exists and is equal to $\e^{-x/6}$, uniformly in $k$.

\begin{maincorollary}\label{cor:three}
Let $\mu_j$ be the uniform law on the $j$-regular graphs on $N$ labelled vertices, and let $Z_a(G)$ be the number of $a$-factors of a graph $G$. Uniformly over the integers $1\le a<j\le D$ with $Na$ and $Nj$ even,
\[
 \E_{\mu_j}Z_a=(1+o(1))\,c\,\frac{W(j)}{W(a)W(j-a)} .
\]
\end{maincorollary}

This is the formula of Conjecture~1.6 of Isaev, McKay, Southwell and Zhukovskii \cite{ISMZ}. It was proved before, as a consequence of the case of a fixed number of factors, in \cite[Proposition~11.1]{RU}; we include it because it follows at once from Theorem~\ref{thm:main} (see the end of Section~\ref{sec:reduction}).

\subsection{The local estimate}
The proof rests on an estimate of $Z_a(G)$ for a random $j$-regular graph $G$. For $1\le a\le j$ put
\begin{equation}\label{eq:Bja}
 B(j,a)=c\,\frac{W(j)}{W(a)W(j-a)}=c\binom ja^{N}\Bigl[\Bigl(\frac aj\Bigr)^{a}\Bigl(1-\frac aj\Bigr)^{j-a}\Bigr]^{N/2},\qquad X_{j,a}(G)=\frac{Z_a(G)}{B(j,a)\,\e^{u(a)/N}} ,
\end{equation}
with $W(0)=1$, and let $b=\lfloor N^{1/200}\rfloor$.

\begin{maintheorem}\label{thm:LU}
There are absolute constants $\varepsilon\in(0,1)$, $K$ and $N_0$ with the following property. Let $N\ge N_0$, $b\le j\le D$ and $1\le a\le j/2$ with $Nj$ and $Na$ even, and put $\lambda=j^{1+\varepsilon}/a$. Then $X=X_{j,a}$ satisfies
\begin{equation}\label{eq:LU}
 \E_{\mu_j}|X-1|\le K\,\frac aj\,j^{-\varepsilon},\qquad \frac1\lambda\log\E_{\mu_j}X^{\lambda}\le K\,\frac aj\,j^{-\varepsilon} .
\end{equation}
\end{maintheorem}

Here $j\ge b$ tends to infinity with $N$. For \emph{fixed} $j$ and $a$ the situation is different: Adler and Haber \cite{AH} prove that $Z_a/\E_{\mu_j}Z_a$ then converges in distribution to an explicit random variable, which depends on the numbers of short cycles (we have consulted only the abstract of this preprint). The two ranges are disjoint. The case of Theorem~\ref{thm:LU} where $a$ is bounded, with constants depending on the bound, is \BD{Theorem~3.2}. What is needed here, and what is new, is the uniformity in $a$. If factors of degrees $a_1,a_2,\dots$ are removed one after the other, and $j_1>j_2>\cdots$ are the degrees of the successive graphs, so that $a_t=j_t-j_{t+1}$, then the errors in \eqref{eq:LU} add up to at most
\[
 K\sum_ta_t\,j_t^{-1-\varepsilon}\le K\int_b^\infty x^{-1-\varepsilon}\,\dif x=\frac K\varepsilon\,b^{-\varepsilon}=o(1),
\]
whatever the number of removals. This is why the number of factors plays no role.

\subsection{What was known}\label{ss:known}
For two factors, $R(d_0,d_1)$ is the number of $d_0$-regular graphs, whose asymptotic value is known for all degrees, by work of McKay and Wormald \cite{MW,MWdense} and of Liebenau and Wormald \cite{LW}. For more factors, the conjecture of Hasheminezhad and McKay was known in the following cases. We write the degrees as $d_0,\dots,d_k$, as in \cite{HM}, and $s=d_1+\dots+d_k$.
\begin{enumerate}
\item[(a)] $s^3=o(N)$ and $\sum_{1\le i\le l<t\le k}d_id_ld_t^2=o(N)$ \HMc{Theorem~3.6}.
\item[(b)] $d_1=\dots=d_k=1$ and $k=o(N^{5/6})$, from a theorem of McLeod \cite{McLeod}, as explained in \HMc{Section~3}.
\item[(c)] $\min\{d_1,N-1-d_1\}\ge cN/\log N$ for a constant $c>\frac23$, and $d_2+\dots+d_k=O(N^{\delta})$ for a sufficiently small $\delta>0$ \HMc{Theorem~3.7}.
\item[(d)] Three factors, two of them of degree $\omega(N/\log N)$ \cite[Theorem~1.7]{ISMZ}.
\item[(e)] Any fixed number of factors of arbitrary degrees \cite[Theorem~5]{RU}. This had first been proved conditionally on a theorem of a preprint of Isaev and McKay \cite[Theorem~1.2]{IM}, in \cite{RF}.
\item[(f)] The lists in which at most two degrees exceed a fixed bound $\Delta$, and those in which the degrees larger than $\Delta$, the largest one excepted, add up to at most $2N^{1/150}$ \BD{Theorem~A}.
\item[(g)] The lists in which every degree is at most $\Delta$ or at least $N/\omega(N)$, where $\omega(N)=o(\log N)$, and those in which at most two degrees are at least $N/\omega(N)$ and the other degrees larger than $\Delta$ add up to at most $\frac12N^{1/100}$ \cite[Theorem~A]{FL}.
\end{enumerate}
In cases (f) and (g) the formula~\eqref{eq:main} is proved, also when $r$ is not $o(N)$. Two special cases of (f) had been proved before: one-factorizations \cite{OF}, where all degrees are $1$, and $2$-factorizations \cite{TF}. The articles \cite{OF,TF,BD,FL,RF,RU} are preprints by the author and have not been refereed. The statements of \cite{HM,ISMZ} have been compared with the arXiv versions of these articles; that of \cite{McLeod} is quoted from the articles which cite it.

For instance, the following lists are not covered by (a)--(g), as far as we can see: about $\sqrt N$ factors of degree about $\sqrt N$; $k\to\infty$ factors whose degrees are pairwise comparable, when $k\ge\log N$ and $k=o(N)$; $N$ even, a growing number of perfect matchings, and three factors of degree about $N^{1/2}$ besides one large factor. When $r$ is linear in $N$, we know of no formula outside (f) and (g). These statements rest on a search of the literature which cannot be exhaustive.

Corollary~\ref{cor:three} had been proved when $a$ is bounded \BD{Corollary~D}, when $a$ and $j-a$ are $\omega(N/\log N)$ \cite[Theorem~1.7]{ISMZ}, in other ranges listed in \cite{ISMZ}, and then in general \cite[Proposition~11.1]{RU}. For fixed $j$ and $a$, the distribution of $Z_a$ is studied in \cite{AH}.

\subsection{What comes from the earlier article, and what is new}\label{ss:new}
The structure of the proof is that of \cite{BD}: the factors are removed one at a time, the number of choices at each step is compared with an explicit function through relative entropy, and the local estimate is proved with an exact integral formula, the removal of a small dense part of the graph, a cluster expansion and the concentration of small pattern counts. Through \cite{BD} and \cite{OF} several ideas go back to Mira's preprint on Latin squares \cite{Mira}, in particular the comparison of consecutive degrees in the lower bound, the payment of the last steps by blocks revealed early, and a part of the cluster expansion; the Gaussian representation of Section~\ref{sec:zerofree} extends an identity of Divoux and Wang \cite{DW}, and the interpolation used there is a variant of that of Abdesselam and Rivasseau \cite{AR}. The details of these attributions are given in \BD{Section~1.5}. We have not checked the proofs of \cite{Mira} and do not use its statements.

The statements of \cite{BD} which are used without change are listed in Section~\ref{ss:imports}; none of them involves the demand $a$, except the local estimate for bounded $a$. All the steps of \cite{BD} in which $a$ was bounded are proved again here with constants independent of $a$; where the arguments are close to those of \cite{BD}, we say so. The following points are new.
\begin{enumerate}
\item The site measure of the integral formula has a total variation and exponential moments bounded by absolute constants for all $a\le j/2$ (Lemma~\ref{lem:site}). In \cite{BD} its support, and with it all constants, depended on the bound for $a$.
\item A comparison of product measures in which the measures at some of the sites are perturbed arbitrarily, at the cost of a constant factor for each of them (Proposition~\ref{prop:compare}).
\item For unbounded $a$ the fields at the sites are unbounded, and a bound of the integrand by its absolute value loses a factor $C^N$. The region far from the saddle point is therefore decomposed according to the set $T$ of the sites with a large field. If $T$ is large, absolute values suffice, by an exact energy identity (Lemma~\ref{lem:peak}); if $T$ is small, it is integrated out together with the few sites that have many neighbours in it, and the cost of its influence on the other sites is a small fraction of its energy (Section~\ref{sec:large}).
\item For $a$ close to $j/2$ the field has a pole on the circle. The sites near the pole are treated separately.
\item The deduction of Theorem~\ref{thm:main} from Theorem~\ref{thm:LU} for lists with at most one large degree, which needs blocks of factors of different degrees (Section~\ref{sec:reduction}).
\end{enumerate}

\subsection{Limits}\label{ss:limits}
Theorem~\ref{thm:main} is a purely asymptotic statement. The constant $\varepsilon$ of Theorem~\ref{thm:LU} given by the proof is smaller than $10^{-28}$, and the error term in \eqref{eq:main} given by the proof is at least of order $b^{-\varepsilon}/\varepsilon$; with such an $\varepsilon$ this is less than $1$ only if $\log N>10^{32}$. So the proof gives no information for any $N$ of practical size. We have not tried to optimize the constants, and no threshold is stated. The exact values for small $N$ in Section~\ref{sec:numerics} only test the conventions and the constants of the formula. The true error is probably much smaller than what we prove: for a fixed number of factors one expects $O(1/N)$.

\leanintro{} No human expert has checked the proof (see Section~\ref{sec:formal} and the declaration at the end).

\subsection{Organisation}
Section~\ref{sec:idea} describes the proof. Section~\ref{sec:notation} fixes the notation and the order of the constants, and lists the imported statements. Section~\ref{sec:reduction} deduces Theorem~\ref{thm:main} from Theorem~\ref{thm:LU}. The rest of the paper proves Theorem~\ref{thm:LU}: the site measures (Section~\ref{sec:site}), weakly interacting sites (Section~\ref{sec:zerofree}), perturbed site measures (Section~\ref{sec:perturbed}), the local polynomial and the central integral (Section~\ref{sec:poly}), the reduction to one peak (Section~\ref{sec:peak}), moderate demands $a\le j^\zeta$ (Section~\ref{sec:moderate}) and large demands $a>j^\zeta$ (Section~\ref{sec:large}). Section~\ref{sec:numerics} contains a few exact values, and Section~\ref{sec:formal} says what has been formalized.

\section{The idea of the proof}\label{sec:idea}

\emph{From factorizations to one random graph.} If the factors are removed one at a time from $K_N$, the remaining edges form a regular graph $G$ of decreasing degree $j$, and the number of choices for a factor of degree $a$ is $Z_a(G)$. If $G$ were a uniformly random $j$-regular graph and $Z_a(G)$ were equal to $B(j,a)\e^{u(a)/N}$, the product of the numbers of choices would telescope to the right side of \eqref{eq:main}. Theorem~\ref{thm:LU} says that this is almost true for one step, with errors that can be summed. The passage from one step to all of them is the entropy argument of \cite{BD}, which goes back to \cite{Mira,OF}: the lower bound is obtained by coupling a random greedy process with uniform regular graphs, the upper bound by the chain rule for the entropy, where the divergence between the law of a union of factors and the uniform law appears on both sides and cancels. Near the end of the removal, when the degree falls below $b=\lfloor N^{1/200}\rfloor$, the local estimate is not available. So on each of the two sides of the argument one group of factors is kept until the end: either one factor of degree at least $b$, or a \emph{block} of factors of degrees less than $b$ and of total degree in $[b,2b)$, whose factorizations are counted by a second moment computation imported from \cite{BD}.

\emph{An exact formula.} Let $p=a/j$ and $q=1-p$. If each edge of $G$ is kept with probability $p$, the probability that all degrees become $a$ is $Z_a(G)p^{Na/2}q^{N(j-a)/2}$, and it is a coefficient of $\prod_{uv\in G}(q+pz_uz_v)$. Written as an integral over $N$ circles, this gives
\[
 \frac{cZ_a(G)}{B(j,a)}=\bigotimes_{v}\Lm\Bigl[\prod_{uv\in G}\Bigl(1+\frac{\xi_u\xi_v}j\Bigr)\Bigr],\qquad \xi(z)=\sqrt{aq}\,\frac{z-1}{q+pz},
\]
where $\Lm$ is an explicit complex measure of mass $1$ and mean $0$ on the circle. When $a$ is large, $\Lm$ is close to the law of $\mathrm i$ times a standard Gaussian variable, and $\int\e^{|\xi|^2/20}|\dif\Lm|$ is bounded by an absolute constant. A Gaussian integral over one real variable $x$ separates the constant direction $\sum_v\xi_v$. What remains is an interaction through the matrix $A/j-\ind\ind^\T/N$, which has a small norm for most graphs, once a small set $S$ of vertices has been removed.

\emph{Near the saddle point} $x=0$, the cluster expansion of \cite{BD} applies, with constants that no longer depend on $a$. It gives the logarithm of the integrand as a polynomial in normalised counts of small patterns in $G$, which are concentrated. The point $x=0$ and the opposite peak, at $z_v=-1$ for all $v$, contribute equally; this is the factor $2$ contained in $c$.

\emph{Far from the saddle point.} For bounded $a$ the whole circle can be used in the previous step. For unbounded $a$ it cannot: on a part of the circle $|\xi|$ is as large as $\sqrt a$ or more. Let $T$ be the set of the sites $v$ with $|\xi_v|>R$, where $R$ is a small power of $j$. The density of $\Lm$ gives a factor $\exp(-\rz_v)$ at each site, where $\rz_v=aq(1-\cos\phi_v)$ is at least $R^2/4$ on $T$. If $|T|$ is at least $Nj^{-60\rho}$, the total gain $\exp(-c|T|R^2)$ beats the loss $C^N$ of an estimate by absolute values. If $|T|$ is smaller, fix the variables of $T$. A site $v$ outside $T$ then sees the additional factor $\exp(\gamma_v\xi_v)$ with $\gamma_v=\frac1j\sum_{u\in T,\,u\sim v}\xi_u$, and
\[
 \sum_v|\gamma_v|^2\le\Bigl\|\frac{A_{T^c,T}}j\Bigr\|^2\sum_{u\in T}|\xi_u|^2\le j^{-c}\sum_{u\in T}\rz_u ,
\]
because the norm of $A/j$ is small away from the constant direction and $T$ is small. So the influence of $T$ costs much less than what $T$ gains, and the sum over the nonempty sets $T$ is negligible. The sites where $\gamma_v$ is not small are few, and are paid for by Proposition~\ref{prop:compare}.

\emph{The removed set.} The edges at $S$ have to be taken back into account. If $a\ge j^{\zeta}$, a crude bound suffices: the exponent $\lambda=j^{1+\varepsilon}/a$ needed in Theorem~\ref{thm:LU} is small enough for a cost $j^C$ per vertex of $S$. If $a$ is bounded or grows slowly, this is not enough, and we use the more precise method of \cite{BD}, where the edges at $S$ are represented by a Gaussian field and compared with Poisson variables. This is why three regimes appear: $a\le a_1$, where the theorem of \cite{BD} is quoted, $a_1<a\le j^\zeta$, and $j^\zeta<a\le j/2$.

\section{Notation, constants and imported statements}\label{sec:notation}

\subsection{Notation}\label{ss:notation}
Throughout, $D=N-1$ and $b=\lfloor N^{1/200}\rfloor$. Unless stated otherwise, $N\ge N_0$, $b\le j\le D$, $1\le a\le j/2$, and $Nj$ and $Na$ are even. For $N$ large, $j\ge b$ implies
\begin{equation}\label{eq:Nj}
 j\ge N^{1/201},\qquad\text{that is,}\qquad N\le j^{201},
\end{equation}
so a condition of the form $j\ge j_0$ holds as soon as $N\ge N_0(j_0)$. A $j$-regular graph on $[N]$ exists if and only if $0\le j\le D$ and $Nj$ is even; $\mu_j$ is the uniform law on these graphs, $\Nr_j$ their number, and $Z_a(G)$ the number of $a$-factors of $G$. If $G$ is $j$-regular, $Z_a(G)=Z_{j-a}(G)$.

$C$ and $c'$ denote positive constants which may change from line to line; they are \emph{absolute}, except that inside a regime (Section~\ref{ss:constants}) they may depend on the constants of that regime fixed before. \emph{They never depend on $N$, $j$, $a$, the graph, or the demands.} This is the main point of the paper, and we shall repeat it where it matters. The letter $C$ also denotes a set of vertices, as in $|C|$, $\Bm_C$ or $v\in C$; no confusion is possible.

For $C\subset[N]$ and a graph $G$ with adjacency matrix $A$, $G[C]$ is the induced subgraph, $A_{C,C}$ its adjacency matrix, and
\[
 \Bm_C=\frac{A_{C,C}}j-\frac{\ind_C\ind_C^\T}N .
\]
$\|M\|$ is the operator norm of a matrix, $\|M\|_{\infty\to\infty}$ the maximal absolute row sum, $\|M\|_{1\to1}$ the maximal absolute column sum. For a vector $h$, $\|h\|_1$, $\|h\|_2=|h|$ and $\|h\|_\infty$ are the usual norms. For a complex measure $\nu$, $|\dif\nu|$ is the total variation measure, $\nu[f]=\int f\dif\nu$, and $\bigotimes_v\nu_v$ is a product measure.

For the chosen $a$ and $j$,
\begin{equation}\label{eq:pq}
 p=\frac aj\le\frac12,\qquad q=1-p,\qquad \sigma=\sqrt{jpq}=\sqrt{aq}\in\Bigl[\sqrt{a/2},\sqrt a\Bigr].
\end{equation}

\subsection{Patterns}\label{ss:patterns}
The following definitions are those of \BD{Definition~6.5}. A \emph{pattern} $F$ is a connected multigraph on a finite vertex set $V(F)$ of size $v$, with two kinds of links, $m=m(F)$ \emph{adjacency links} and $l$ \emph{constant links}; loops and repeated links are allowed. Put $e=m+l$, and $z=1$ if $e=v-1$, $z=0$ if $e\ge v$. For a $j$-regular graph $G$ on $[N]$,
\begin{equation}\label{eq:s11a}
 T_F(G)=\frac1{j^mN^{l+z}}\sum_\phi\prod_{xy}A_{\phi(x)\phi(y)},
\end{equation}
where $\phi$ runs over the injective maps $V(F)\to[N]$ and the product over the adjacency links, with multiplicity. Let $F$ have no adjacency loop, let $u$ be the number of pairs of vertices joined by at least one adjacency link, and $\iota$ the number of unordered pairs of such pairs which share a vertex. The \emph{typical value} is
\begin{equation}\label{eq:s11b}
 t_F=\frac{(N)_v\,(j/D)^u}{j^mN^{l+z}}\Bigl(1-\iota\Bigl(\frac1j-\frac1D\Bigr)\Bigr),
\end{equation}
where $(N)_v=N(N-1)\cdots(N-v+1)$. The pattern is \emph{admissible} if $u+l+z\ge v$. For an integer $L_0$ let $\Jf=\Jf(L_0)$ be the finite family of all admissible patterns without adjacency loop and with at most $L_0$ links, up to isomorphism, and
\begin{equation}\label{eq:Dev}
 \Dev(G)=\sum_{F\in\Jf}|T_F(G)-t_F| .
\end{equation}

\subsection{The order of the constants}\label{ss:constants}
Two sets of constants are used, one for each of the \emph{regimes}
\[
 \text{(II)}\quad a_1<a\le j^\zeta,\qquad\qquad\text{(III)}\quad j^\zeta<a\le j/2 ;
\]
the remaining case, $1\le a\le a_1$, is regime (I). For a given $\rho\in(0,\frac1{500})$ we put, in this order, as in \BD{Section~6},
\begin{equation}\label{eq:constants}
\begin{gathered}
 \tau=\frac{\rho^2}{10^7},\qquad k_0=\Bigl\lceil\frac{500}\rho\Bigr\rceil,\qquad L_0\ \text{with}\ \tau(L_0+1)>2000,\qquad m_0=32+L_0,\\
 0<\alpha_\star<\frac1{1000(m_0+1)},\qquad 0<\omega<\min\Bigl(\frac{\alpha_\star}{20},\frac14\Bigr).
\end{gathered}
\end{equation}
Then $\tau k_0\le\rho/10^4$ and $(\rho-\tau)k_0\ge499.9$. The constants are fixed once and for all in the following order.
\begin{enumerate}
\item[(C1)] $\rho_1=\frac1{600}$, and $\tau_1$, $L_1$, \dots, $\omega_1$ by \eqref{eq:constants}; $\zeta=\rho_1/100$; $\rho_2=\zeta/100$, and $\tau_2$, $L_2$, \dots, $\omega_2$ by \eqref{eq:constants}.
\item[(C2)] In each regime, the radius $x_0$ of Lemma~\ref{lem:tilt}, which is absolute, then $c_0\le x_0$ (Lemma~\ref{lem:central}).
\item[(C3)] In each regime, $C_0$, then $\kappa_0$ (Lemma~\ref{lem:far} and, in regime (II), Lemma~\ref{lem:IIfar}).
\item[(C4)] In each regime, the constant $c_1$ of Corollary~\ref{st:I.14}, then the constant $c_2$ of Proposition~\ref{prop:compare} and its constant $C$.
\item[(C5)] In regime (II), $a_1$, large enough in terms of the previous constants of this regime. In regime (III), a constant $C_8$ which depends on the constants of Proposition~\ref{prop:compare} and of Lemma~\ref{lem:far}, and then $\eta_0\in(0,\frac1{10})$ with $C_8\eta_0\le\e^{-1/2}$.
\item[(C6)] The constants $\varepsilon_0$, $\omega_0$, $C$ of Theorem~\ref{thm:BDlocal} for $\Delta=a_1$; then $\varepsilon$ and $K$ of Theorem~\ref{thm:LU}; and finally $j_0$ and $N_0$.
\end{enumerate}
There is no circle: $\zeta$ and $\rho_2$ do not depend on $a_1$, and $\eta_0$ is chosen after every constant which enters $C_8$. Inside a regime we write $\rho,\tau,k_0,L_0,\dots$ without index.

\subsection{Imported statements}\label{ss:imports}
The following statements are quoted from \cite{BD} without change. None of them involves the number $a$, except Theorem~\ref{thm:BDlocal}, which is used for $a\le a_1$ only. Section~\ref{ss:gaussimports} quotes in addition a few general lemmas about Gaussian expectations and hard-core gases.

\begin{theorem}[local estimate for bounded demands, {\BD{Theorem~3.2}}]\label{thm:BDlocal}
For every $\Delta\ge1$ there are $0<\varepsilon_0<\omega_0<\frac14$, $C$ and $N_0$ such that, for $N\ge N_0$, $b\le j\le D$ and $1\le a\le\Delta$ with $Nj$ and $Na$ even,
\[
 \E_{\mu_j}|X_{j,a}-1|\le C\,j^{-1-\omega_0},\qquad\E_{\mu_j}X_{j,a}^{\lambda_0}\le1+C\lambda_0\,j^{-1-\omega_0},\qquad\lambda_0=j^{1+\varepsilon_0}.
\]
\end{theorem}

\begin{proposition}[number of regular graphs, {\BD{Proposition~3.3}}]\label{prop:regular}
Uniformly for $1\le s\le D-1$ with $Ns$ even, $\Nr_s=(1+o(1))\,B(D,s)$.
\end{proposition}

For a finite list $\mathbf a=(a_1,\dots,a_m)$ of positive integers with sum $s$, every $Na_i$ being even, and an $s$-regular graph $H$ on $[N]$, let $T_{\mathbf a}(H)$ be the number of lists $(H_1,\dots,H_m)$ of edge-disjoint spanning subgraphs of $H$ with union $H$, $H_i$ being $a_i$-regular. Put
\[
 \Phi_s(\mathbf a)=c^{\,m-1}\frac{W(s)}{\prod_iW(a_i)},\qquad f_{\mathbf a}(H)=\frac{T_{\mathbf a}(H)}{\Phi_s(\mathbf a)} .
\]

\begin{proposition}[lists of small total degree, {\BD{Proposition~3.4}}]\label{prop:smalllists}
Uniformly over the lists $\mathbf a$ as above with $s\le N^{1/100}$, the number of lists of edge-disjoint spanning subgraphs of $K_N$ of degrees $a_1,\dots,a_m$ is $(1+o(1))B(D,s)\,\Phi_s(\mathbf a)$.
\end{proposition}

In \cite{BD} this is proved for $s\le N^{1/10}$; we only need $s\le N^{1/100}$.

\begin{proposition}[second moment, {\BD{Proposition~3.5}}]\label{prop:blocks}
\textup{(1)} Uniformly over the lists $\mathbf a$ as above with $b\le s\le N^{1/100}$, $\E_{\mu_s}f_{\mathbf a}^2=1+o(1)$ and $\E_{\mu_s}|f_{\mathbf a}-1|=o(1)$.

\textup{(2)} Let $\mathbf a,\mathbf a'$ be two such lists, of sums $s,s'\ge b$ with $s+s'\le N^{1/100}$, and let $\Qlaw$ be the uniform law on the lists of edge-disjoint spanning subgraphs of $K_N$ of degrees $a_1,\dots,a_m,a'_1,\dots,a'_{m'}$. Let $H$ and $H'$ be the unions of the subgraphs of the first and of the second group. Then $\E_\Qlaw f_{\mathbf a}(H)f_{\mathbf a'}(H')=1+o(1)$, uniformly.
\end{proposition}

In both propositions \emph{the degrees $a_i$ are arbitrary}; only their sum is bounded. We have checked that the proofs in \BD{Sections~4 and~5} use no other bound: the bounds $m\le s$, $M_\gamma\ge N/(2s)$ for the numbers of half-edges in the cells, and $a_ia_l\ge1$ are all that is needed.

\begin{proposition}[pattern counts, {\BD{Corollary~6.15}}]\label{prop:patterns}
Let $\rho$ and the constants \eqref{eq:constants} be given, and $\Jf=\Jf(L_0)$. For every $\Gamma>0$ there are $C$ and $N_0$ such that, for $N\ge N_0$ and $N^{1/201}\le j\le D$ with $Nj$ even, $\E_{\mu_j}\exp\bigl(\Gamma j^{1+\omega}\Dev\bigr)\le C$. Moreover, for every $j$-regular $G$ and $F\in\Jf$, $0\le T_F\le N/j+1$ and $0\le t_F\le2^{L_0}$, so that $\Dev\le CN/j$.
\end{proposition}

\begin{proposition}[cleaning, {\BD{Proposition~6.16}}]\label{prop:cleaning}
Let $0<\rho<\frac1{500}$. For $N\ge N_0(\rho)$ and $N^{1/201}\le j\le D$ with $Nj$ even, there is a deterministic rule which assigns to every $j$-regular graph $G$ on $[N]$ a set $S\subset[N]$ and a verdict, ``failure'' or ``no failure'', such that the event $\Bad$ of failure satisfies
\begin{equation}\label{eq:Pfail}
 \PP_{\mu_j}(\Bad)\le\exp(-Nj^{1-70\rho}),
\end{equation}
and such that, if $G\notin\Bad$, $n_S=|S|<Nj^{-60\rho}$ and $C=[N]\setminus S$ satisfies, with $r_v=|N_G(v)\cap S|$,
\begin{equation}\label{eq:s21}
 \|\Bm_C\|\le j^{-\rho},\qquad r_v\le j^{1-6\rho}\quad(v\in C).
\end{equation}
Moreover, with $R_S=\sum r_v$ over the $v\in C$ with $r_v\ge j^{1-12\rho}$, and $\mathsf L_S=n_Sj^{1-6\rho}+R_S$,
\begin{equation}\label{eq:s22}
 \E_{\mu_j}\bigl[\ind_{\{G\notin\Bad,\ n_S>0\}}\,\e^{\mathsf L_S}\bigr]\le\e^{-j^{1-7\rho}} .
\end{equation}
\end{proposition}

We shall write $w_v=r_v/j$ for $v\in C$. Each vertex of $S$ has $j$ neighbours, so
\begin{equation}\label{eq:wsum}
 \sum_{v\in C}w_v\le n_S,\qquad \sum_{v\in C}w_v^2\le n_Sj^{-12\rho}+R_Sj^{-1-6\rho};
\end{equation}
for the second inequality, $w_v^2\le w_vj^{-12\rho}$ if $r_v<j^{1-12\rho}$, and $w_v^2\le\frac{r_v}j\,j^{-6\rho}$ otherwise.

Neither the patterns nor the cleaning involve $a$: Propositions~\ref{prop:patterns} and~\ref{prop:cleaning} concern the law $\mu_j$ only. Both hold for every $\rho\in(0,\frac1{500})$, and are used for $\rho=\rho_1$ and for $\rho=\rho_2$.

Finally we use without proof the inequality of Bernstein, the maximal coupling of two laws on a finite set, the elementary properties of entropy, Cauchy's inequalities for holomorphic functions, and the basic theorems of integration.

\section{From the local estimate to the main theorem}\label{sec:reduction}

In this section we assume Theorem~\ref{thm:LU} and deduce Theorem~\ref{thm:main}. The argument is that of \BD{Section~3}; what changes is that the factors removed may have any degree, that the errors are summed differently, and that the blocks consist of factors of different degrees.

\subsection{Colours and terminals}\label{ss:terminals}
Fix an admissible list $\dd=(d_1,\dots,d_r)$. The elements of $[r]$ are called \emph{colours}. For $J\subset[r]$ let $s_J=\sum_{i\in J}d_i$ and $\Phi(J)=c^{|J|-1}W(s_J)/\prod_{i\in J}W(d_i)$ for $J\ne\varnothing$; for an $s_J$-regular graph $H$ let $T_J(H)$ be the number of ways to partition its edges into numbered factors of degrees $d_i$, $i\in J$, and $f_J=T_J/\Phi(J)$. For a factorization $(G_1,\dots,G_r)$ put $G_J=\bigcup_{i\in J}G_i$, an $s_J$-regular graph. The complement of $J$ in $[r]$ is written $J^c$.

\begin{lemma}\label{lem:telescope}
Let $\varnothing\ne E\subset J\subset[r]$, $J\setminus E=\{i_1,\dots,i_m\}$, $j_0=s_J$ and $j_t=j_{t-1}-d_{i_t}$. Then $\prod_{t=1}^mB(j_{t-1},d_{i_t})\cdot\Phi(E)=\Phi(J)$. If $J\ne[r]$, then $B(D,s_J)\Phi(J)\Phi(J^c)=\Phi(\dd)$.
\end{lemma}

\begin{proof}
We have $B(j_{t-1},d_{i_t})=cW(j_{t-1})/(W(d_{i_t})W(j_t))$. So the product is equal to $c^mW(s_J)/(W(s_E)\prod_tW(d_{i_t}))$, and $m+|E|-1=|J|-1$. For the second identity, the powers of $c$ add up to $1+(|J|-1)+(|J^c|-1)=r-1$, and $W(s_J)$, $W(D-s_J)$ cancel.
\end{proof}

A colour $i$ is \emph{large} if $d_i\ge b$. A \emph{block} is a set of colours which are not large, of total degree in $[b,2b)$. \emph{Every set of colours which are not large and have total degree at least $b$ contains a block}: add its colours one at a time until the total degree is at least $b$; the last one added has degree less than $b$. A block has at most $2b$ colours. We distinguish four cases.
\begin{enumerate}
\item[(A)] There are at least two large colours. Let $L$ and $P$ be two colours of the largest degrees, so that $d_i\le\min(d_L,d_P)$ for every other colour $i$. The \emph{terminals} are $\{L\}$ and $\{P\}$.
\item[(B)] There is exactly one large colour, say $r$, and $s=D-d_r>N^{1/100}$. The terminals are $\{r\}$ and the blocks.
\item[(B$'$)] There is exactly one large colour $r$, and $s=D-d_r\le N^{1/100}$.
\item[(C)] There is no large colour. The terminals are the blocks.
\end{enumerate}
Case (B$'$) is immediate. If $r=1$, then $R(\dd)=\Phi(\dd)=1$. Otherwise a factorization is a list of edge-disjoint factors of degrees $d_1,\dots,d_{r-1}$ of $K_N$, the last factor being the complement of their union. Since $B(D,s)=cW(D)/(W(s)W(d_r))$, Proposition~\ref{prop:smalllists} gives
\[
 R(\dd)=(1+o(1))\,\frac{cW(D)}{W(s)W(d_r)}\cdot c^{\,r-2}\frac{W(s)}{\prod_{i<r}W(d_i)}=(1+o(1))\,\Phi(\dd),
\]
and $\frac1N\sum_i|u(d_i)|\le\frac r{4N}\le\frac{N^{1/100}+1}{4N}=o(1)$. From now on we are in one of the cases (A), (B), (C), and $N$ is large.

Let $\mathcal I$ be the family of the sets $I\subset[r]$ such that there are two terminals $E_1\subset I$ and $E_2\subset I^c$, where in case (B) one of $E_1,E_2$ is $\{r\}$. (In case (B) this means that the one of $I,I^c$ which does not contain $r$ contains a block; in case (A) it means that $I$ contains exactly one of $L,P$.) The family is stable under complementation. It is not empty: this is clear in case (A); in case (B) the colours other than $r$ have total degree $s>N^{1/100}\ge b$, so they contain a block; in case (C), $D\ge4b$, and after removing a block there remains a total degree at least $D-2b\ge b$. If $I\in\mathcal I$, then $b\le s_I\le D-b$.

\emph{Removals.} Let $J\in\mathcal I$, let $E\subset J$ and $E'\subset J^c$ be terminals as in the definition of $\mathcal I$, and remove from $G_J$ the colours of $J\setminus E$ one at a time, in a fixed order. The successive graphs are $G_{J_0},G_{J_1},\dots,G_{J_m}$ with $J=J_0\supset J_1\supset\dots\supset J_m=E$; all the $J_t$ belong to $\mathcal I$, with the same terminals $E,E'$. Let $j_t=s_{J_t}$ and let $a_t=j_{t-1}-j_t$ be the degree of the $t$-th colour removed. Then
\begin{equation}\label{eq:halfcond}
 a_t\le\min(s_E,s_{E'}),\qquad j_{t-1}\ge s_E+a_t\ge2a_t,\qquad D-j_{t-1}+a_t\ge s_{E'}+a_t\ge2a_t .
\end{equation}
Indeed, in case (A) the removed colours have degree at most $\min(d_L,d_P)$; in cases (B) and (C) they are not large (in case (B) the colour $r$ belongs to one of the terminals), so $a_t<b\le\min(s_E,s_{E'})$. By \eqref{eq:halfcond}, Theorem~\ref{thm:LU} applies to $X_{j_{t-1},a_t}$ and to $X_{D-j_t,a_t}$, where $D-j_t=D-j_{t-1}+a_t$.

\begin{lemma}[sum of the errors]\label{lem:sum}
Put $\beta_N=b^{-\varepsilon}/\varepsilon$, which tends to $0$. In a removal as above,
\[
 \sum_{t=1}^m\frac{a_t}{j_{t-1}}\,j_{t-1}^{-\varepsilon}\le\beta_N,\qquad\sum_{t=1}^m\frac{a_t}{D-j_t}\,(D-j_t)^{-\varepsilon}\le\beta_N .
\]
With $\lambda_t=j_{t-1}^{1+\varepsilon}/a_t$, the first sum is also $\sum_t1/\lambda_t$.
\end{lemma}

\begin{proof}
As $a_t=j_{t-1}-j_t$ and $x^{-1-\varepsilon}\ge j_{t-1}^{-1-\varepsilon}$ on $[j_t,j_{t-1}]$, $a_tj_{t-1}^{-1-\varepsilon}\le\int_{j_t}^{j_{t-1}}x^{-1-\varepsilon}\dif x$. The intervals $[j_t,j_{t-1}]$ are consecutive and contained in $[s_E,\infty)\subset[b,\infty)$, and $\int_b^\infty x^{-1-\varepsilon}\dif x=\beta_N$. In the same way $a_t=(D-j_t)-(D-j_{t-1})$, and the intervals $[D-j_{t-1},D-j_t]$ are consecutive and contained in $[s_{E'},\infty)$.
\end{proof}

Put $R_0=\Phi(\dd)\exp(\frac1N\sum_{i=1}^ru(d_i))$. The colours of at most three terminals number at most $6b$, and $|u|\le\frac14$; so, when a sum $\frac1N\sum u(d_i)$ is taken over all colours except those of at most three terminals, it differs from the sum over all colours by at most $\frac{6b}{4N}=o(1)$.

\subsection{The lower bound}\label{ss:lower}
\begin{proposition}\label{prop:lower}
In the cases (A), (B), (C), $R(\dd)\ge(1-o(1))R_0$, uniformly.
\end{proposition}

\begin{proof}
Choose two disjoint terminals $E_1,E_2$: $E_1=\{P\}$ and $E_2=\{L\}$ in case (A); $E_1$ a block and $E_2=\{r\}$ in case (B); two disjoint blocks in case (C). Let $J=E_1^c$, which belongs to $\mathcal I$ with the terminals $E_2\subset J$ and $E_1\subset J^c$, let $i_1,\dots,i_m$ be the colours of $J\setminus E_2$, $a_t=d_{i_t}$, $j_0=D-s_{E_1}$ and $j_t=j_{t-1}-a_t$, so that $j_m=s_{E_2}$. Consider the following random process.
\begin{enumerate}
\item[(0)] Choose uniformly a list of edge-disjoint factors of $K_N$ of the colours of $E_1$. Their number is $n_0=(1+o(1))B(D,s_{E_1})\Phi(E_1)$, by Proposition~\ref{prop:smalllists} if $E_1$ is a block (then $s_{E_1}<2b\le N^{1/100}$) and by Proposition~\ref{prop:regular} if $E_1=\{P\}$ (then $\Phi(E_1)=1$, and $s_{E_1}=d_P\le D-d_L\le D-1$). Let $G_0$ be the complement of their union; it is $j_0$-regular.
\item[(1)] For $t=1,\dots,m$, choose uniformly an $a_t$-factor $F_t$ of $G_{t-1}$, and put $G_t=G_{t-1}\setminus F_t$. If $Z_{a_t}(G_{t-1})=0$, the process fails.
\end{enumerate}
The final graph $G_m$ is $s_{E_2}$-regular. Let $Y=n_0\prod_{t=1}^mZ_{a_t}(G_{t-1})\cdot T_{E_2}(G_m)$, and $Y=0$ on failure. A trajectory has probability $(n_0\prod_tZ_{a_t}(G_{t-1}))^{-1}$, so $\E Y$ is the sum of $T_{E_2}(G_m)$ over the trajectories, that is, $\E Y=R(\dd)$.

Write $X_t=X_{j_{t-1},a_t}(G_{t-1})$. By Lemma~\ref{lem:telescope}, applied to $E_2\subset J$ and then to $J$ (note that $B(D,s_J)=B(D,s_{E_1})$), and by the remark on the sums of $u$,
\begin{equation}\label{eq:Yratio}
 \frac Y{R_0}=(1+o(1))\prod_{t=1}^mX_t\cdot f_{E_2}(G_m),
\end{equation}
with a deterministic $1+o(1)$.

\emph{Comparison with uniform graphs.} Let $\nu^{(t)}$ be the uniform law on the pairs $(G,F)$, $G$ a $j_{t-1}$-regular graph and $F$ an $a_t$-factor of $G$. Its first marginal has the density $X/\E X$ with respect to $\mu_{j_{t-1}}$, with $X=X_{j_{t-1},a_t}$. As $\frac12\E|X/m-1|\le\E|X-1|/m$ for $m=\E X$, and $m\ge1-\E|X-1|$, its total variation distance to $\mu_{j_{t-1}}$ is at most $2K\frac{a_t}{j_{t-1}}j_{t-1}^{-\varepsilon}$ for $N$ large, by Theorem~\ref{thm:LU}. The map $(G,F)\mapsto(G\setminus F,F)$ is a bijection onto the pairs $(G',F)$, $G'$ a $j_t$-regular graph and $F$ an $a_t$-factor of the complement of $G'$. So the law of $G\setminus F$ has a density proportional to $Z_{a_t}(K_N\setminus G')$ with respect to $\mu_{j_t}$. The complement of a graph of law $\mu_{j_t}$ has the law $\mu_{D-j_t}$, and by \eqref{eq:halfcond} Theorem~\ref{thm:LU} applies to $X_{D-j_t,a_t}$. Hence the distance between the law of $G\setminus F$ and $\mu_{j_t}$ is at most $2K\frac{a_t}{D-j_t}(D-j_t)^{-\varepsilon}$. Finally, the union of the factors chosen in step (0) has the density $f_{E_1}/\E f_{E_1}$ with respect to $\mu_{s_{E_1}}$. In case (A) this is $1$. Otherwise $b\le s_{E_1}<2b$, and by Proposition~\ref{prop:blocks}(1) its distance to $\mu_{s_{E_1}}$ is $o(1)$. So the law of $G_0$ is at distance $o(1)$ from $\mu_{j_0}$.

\emph{Coupling.} We construct on one probability space the process and graphs $H_t$ of law $\mu_{j_t}$, $0\le t\le m$. Couple $H_0$ maximally with $G_0$. For $t\ge1$, given everything so far, take $\hat G$ with the first marginal of $\nu^{(t)}$, maximally coupled with $H_{t-1}$; take $F$ uniform among the $a_t$-factors of $\hat G$, with fresh randomness, so that $(\hat G,F)$ has the law $\nu^{(t)}$; and take $H_t$ of law $\mu_{j_t}$, maximally coupled with $\hat G\setminus F$. If $G_{t-1}=H_{t-1}=\hat G$, the process uses $F_t=F$, which respects its law. After the first disagreement the process continues independently. By Lemma~\ref{lem:sum} the probability of a disagreement is at most $o(1)+4K\beta_N=o(1)$.

If there is no disagreement, $G_{t-1}=H_{t-1}$ for all $t$, and $G_m=H_m$. Now
\[
 \E\sum_{t=1}^m|X_{j_{t-1},a_t}(H_{t-1})-1|\le K\beta_N=o(1)
\]
by Theorem~\ref{thm:LU} and Lemma~\ref{lem:sum}, and $f_{E_2}(H_m)\to1$ in probability: in cases (A) and (B), $f_{E_2}=1$, and in case (C) this is Proposition~\ref{prop:blocks}(1). If $\sum_t|x_t-1|\le\delta\le\frac12$, then $|\log\prod_tx_t|\le2\delta$. Hence $Y/R_0\to1$ in probability, by \eqref{eq:Yratio}, and $R(\dd)/R_0=\E[Y/R_0]\ge\E\min(Y/R_0,1)\to1$. All the bounds are uniform in the list.
\end{proof}

In particular $R(\dd)>0$ for $N$ large. Let $\U$ be the uniform law on the factorizations of type $\dd$, and put
\[
 v=\log\frac{R(\dd)}{R_0}\ge-o(1),\qquad D_I=\KL\bigl(\mathcal L_\U(G_I)\,\Vert\,\mu_{s_I}\bigr),\qquad M=\max_{I\in\mathcal I}D_I .
\]
As complementation maps $\mu_s$ to $\mu_{D-s}$ and $G_I$ to $G_{I^c}$, $D_I=D_{I^c}$.

\subsection{The upper bound}\label{ss:upper}
Let $\mathsf p\ll\mathsf q$ be probability laws on a finite set, and $g\ge0$ with $g>0$ $\mathsf p$-almost surely. By Jensen's inequality, $\E_{\mathsf p}\log\bigl(g\,\frac{\dif\mathsf q}{\dif\mathsf p}\bigr)\le\log\E_{\mathsf q}g$, that is,
\begin{equation}\label{eq:entropyineq}
 \E_{\mathsf p}\log g\le\KL(\mathsf p\,\Vert\,\mathsf q)+\log\E_{\mathsf q}g .
\end{equation}
Consider a removal as in Section~\ref{ss:terminals}. Under $\U$, $X_{j_{t-1},a_t}(G_{J_{t-1}})>0$, since $G_{J_{t-1}}$ contains an $a_t$-factor. Apply \eqref{eq:entropyineq} with $\mathsf p=\mathcal L_\U(G_{J_{t-1}})$, $\mathsf q=\mu_{j_{t-1}}$ and $g=X_{j_{t-1},a_t}^{\lambda_t}$. As $J_{t-1}\in\mathcal I$, Theorem~\ref{thm:LU} gives
\[
 \E_\U\log X_{j_{t-1},a_t}(G_{J_{t-1}})\le\frac{M}{\lambda_t}+K\,\frac{a_t}{j_{t-1}}\,j_{t-1}^{-\varepsilon},
\]
and, by Lemma~\ref{lem:sum},
\begin{equation}\label{eq:sumlog}
 \sum_{t=1}^m\E_\U\log X_{j_{t-1},a_t}(G_{J_{t-1}})\le(M+K)\,\beta_N=o(1)(1+M).
\end{equation}

\begin{proposition}\label{prop:upper1}
For $I\in\mathcal I$, with terminals $E_1\subset I$ and $E_2\subset I^c$ as in the definition of $\mathcal I$,
\[
 v+D_I\le\E_\U\bigl(\log f_{E_1}(G_{E_1})+\log f_{E_2}(G_{E_2})\bigr)+o(1)(1+M),
\]
uniformly.
\end{proposition}

\begin{proof}
We apply the chain rule to the entropy $\Ent(\U)=\log R(\dd)$, revealing in this order: $G_I$; the colours of $I\setminus E_1$, one at a time, inside $G_I$; the list of the factors of the colours of $E_1$ inside $G_{E_1}$; the colours of $I^c\setminus E_2$, one at a time, inside $G_{I^c}=K_N\setminus G_I$; and the list of the factors of the colours of $E_2$ inside $G_{E_2}$. First, $\Ent(G_I)=\log\Nr_{s_I}-D_I$, because $\mu_{s_I}$ is uniform. A conditional entropy is at most the expected logarithm of the number of possible values. Revealing a colour of degree $a$ inside $G_J$, of degree $j$, there are at most $Z_a(G_J)$ possible values, and $\log Z_a=\log B(j,a)+\frac{u(a)}N+\log X_{j,a}$. For the list of $E_\iota$ there are $T_{E_\iota}(G_{E_\iota})=\Phi(E_\iota)f_{E_\iota}(G_{E_\iota})$ possible values. Both sequences are removals in the sense of Section~\ref{ss:terminals}. Adding up, and using \eqref{eq:sumlog} for each of them, Lemma~\ref{lem:telescope} for $E_1\subset I$, $E_2\subset I^c$ and for $J=I$, Proposition~\ref{prop:regular} ($b\le s_I\le D-b$), and the remark on the sums of $u$, we get
\[
 \log R(\dd)\le\log R_0-D_I+\E_\U\bigl(\log f_{E_1}+\log f_{E_2}\bigr)+o(1)(1+M).\qedhere
\]
\end{proof}

\begin{proposition}\label{prop:upper2}
For terminals $E_1,E_2$ as in Proposition~\ref{prop:upper1}, $\E_\U\bigl(\log f_{E_1}(G_{E_1})+\log f_{E_2}(G_{E_2})\bigr)\le\frac M2+o(1)(1+M)$, uniformly.
\end{proposition}

\begin{proof}
If $E=\{i\}$, then $f_E=1$. So in case (A) the left side is $0$.

We first note the following: if $E$ is a block and $E\in\mathcal I$, then
\begin{equation}\label{eq:oneblock}
 \E_\U\log f_E(G_E)\le\tfrac M2+o(1).
\end{equation}
Indeed $f_E(G_E)>0$ under $\U$, and \eqref{eq:entropyineq} with $g=f_E^2$ gives $\E_\U\log f_E=\frac12\E_\U\log f_E^2\le\frac12(D_E+\log\E_{\mu_{s_E}}f_E^2)$, where $D_E\le M$ and the last term is $o(1)$ by Proposition~\ref{prop:blocks}(1), since $b\le s_E<2b\le N^{1/100}$.

In case (B) one of the two terminals is $\{r\}$; the other one, $E$, is a block, and $E\in\mathcal I$ because its complement contains $r$. So \eqref{eq:oneblock} gives the claim.

In case (C), $E_1$ and $E_2$ are disjoint blocks. The other colours have total degree at least $D-4b\ge b$, so they contain a block $E_3$. Let $\mathcal L$ be the list of the factors of the colours of $E_1\cup E_2$ under $\U$, let $\Qlaw$ be the uniform law on all lists of edge-disjoint factors of $K_N$ of these colours, and $\mathcal K=\KL(\mathcal L_\U(\mathcal L)\,\Vert\,\Qlaw)$. Reveal $\mathcal L$; then the colours outside $E_1\cup E_2\cup E_3$, one at a time, inside $K_N\setminus G_{E_1\cup E_2}$; then the list of the factors of $E_3$ inside $G_{E_3}$. The second step is a removal from $J=(E_1\cup E_2)^c$ to the terminal $E_3$, the other terminal being $E_1\subset J^c$. The entropy of $\mathcal L$ is the logarithm of the number of lists minus $\mathcal K$, and by Proposition~\ref{prop:smalllists} ($s_{E_1\cup E_2}<4b\le N^{1/100}$) the number of lists is $(1+o(1))B(D,s_{E_1\cup E_2})\Phi(E_1\cup E_2)$. As in the previous proof,
\[
 v+\mathcal K\le\E_\U\log f_{E_3}(G_{E_3})+o(1)(1+M)\le\frac M2+o(1)(1+M),
\]
the last inequality by \eqref{eq:oneblock}, as $E_3\in\mathcal I$. On the other hand, \eqref{eq:entropyineq} with $\mathsf p=\mathcal L_\U(\mathcal L)$, $\mathsf q=\Qlaw$ and $g=f_{E_1}f_{E_2}$, which is a function of $\mathcal L$, and Proposition~\ref{prop:blocks}(2) give
\[
 \E_\U\bigl(\log f_{E_1}+\log f_{E_2}\bigr)\le\mathcal K+\log\E_\Qlaw(f_{E_1}f_{E_2})=\mathcal K+o(1)\le\frac M2-v+o(1)(1+M),
\]
and $-v\le o(1)$ by Proposition~\ref{prop:lower}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}, assuming Theorem~\ref{thm:LU}]
Case (B$'$) has been treated. In the other cases choose $I\in\mathcal I$ with $D_I=M$; the family is finite and not empty. Propositions~\ref{prop:upper1} and~\ref{prop:upper2} give $v+M\le\frac M2+o(1)(1+M)$, that is, $M(\frac12-o(1))\le-v+o(1)\le o(1)$. Hence $M=o(1)$, and then $v\le o(1)$. With Proposition~\ref{prop:lower}, $v=o(1)$, which is \eqref{eq:main}. All the terms $o(1)$ depend only on $N$, not on the list, the sets $I$, $E_\iota$, or the order of the removals.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:three}]
Let first $j<D$. The factorizations of type $(a,j-a,D-j)$ correspond to the pairs $(G,F)$ where $G$ is a $j$-regular graph, the union of the first two factors, and $F$ is an $a$-factor of $G$. So $R(a,j-a,D-j)=\Nr_j\,\E_{\mu_j}Z_a$. By Theorem~\ref{thm:main} the left side is $(1+o(1))\Phi(a,j-a,D-j)=(1+o(1))B(D,j)B(j,a)$, since the correction is $O(1/N)$, and $\Nr_j=(1+o(1))B(D,j)$ by Proposition~\ref{prop:regular}. If $j=D$, then $\E_{\mu_j}Z_a=\Nr_a=(1+o(1))B(D,a)$ by the same proposition.
\end{proof}

\section{The exact formula and the site measures}\label{sec:site}

In this section $1\le a\le j/2$, and $p,q,\sigma$ are as in \eqref{eq:pq}. All constants are absolute.

\subsection{The exact formula}\label{ss:formula}
For $z=\e^{\mathrm i\phi}$ on the unit circle put
\begin{equation}\label{eq:sitedef}
 \al(z)=q+pz,\qquad \xi(z)=\sigma\,\frac{z-1}{\al(z)},\qquad \rz(z)=aq(1-\cos\phi),\qquad \theta_0=\binom jap^aq^{j-a} .
\end{equation}
If $p=\frac12$, $\xi$ has a pole at $z=-1$; this is a null set and $\xi$ is left undefined there. Let $\Lm$ be the complex measure on the circle with density $\frac1{2\pi\theta_0}\al(z)^jz^{-a}$ with respect to $\dif\phi$. We integrate against $\Lm$ functions of $z$, in particular functions of $\xi=\xi(z)$; the map $\xi$ is injective, so that conversely $z$ is a function of $\xi$. We write $\al_v,\xi_v,\rz_v$ for $\al(z_v)$, $\xi(z_v)$, $\rz(z_v)$. For all $z,w$ on the circle, since $\sigma^2/j=pq$,
\begin{equation}\label{eq:key}
 \al(z)\al(w)\Bigl(1+\frac{\xi(z)\xi(w)}j\Bigr)=\al(z)\al(w)+pq(z-1)(w-1)=q+pzw .
\end{equation}

Let $G$ be a $j$-regular graph on $[N]$, $C\subset[N]$, and $r_v=|N_G(v)\setminus C|$ for $v\in C$. Let $l=(l_v)_{v\in C}$ be integers with
\begin{equation}\label{eq:demands}
 0\le l_v\le\min(a,r_v),\qquad\sum_{v\in C}(a-l_v)\ \text{even},
\end{equation}
and put
\begin{equation}\label{eq:torus}
 \Tor_C(l)=\frac1{(2\pi\theta_0)^{|C|}}\int_{[-\pi,\pi]^C}\prod_{uv\in G[C]}(q+pz_uz_v)\prod_{v\in C}z_v^{\,l_v-a}\,\dif\phi,\qquad g_v(z)=z^{l_v}\al(z)^{-r_v} .
\end{equation}

\begin{lemma}\label{lem:formula}
\textup{(a)} $\Tor_C(l)=\theta_0^{-|C|}\,\PP(\mathcal E_l)\ge0$, where $\mathcal E_l$ is the event that, when each edge of $G[C]$ is kept independently with probability $p$, every $v\in C$ lies in exactly $a-l_v$ kept edges.

\textup{(b)} $\Tor_C(l)=\bigotimes_{v\in C}(g_v\Lm)\bigl[\prod_{uv\in G[C]}(1+\frac{\xi_u\xi_v}j)\bigr]$.

\textup{(c)} $\Tor_{[N]}(0)=cZ_a(G)/B(j,a)$.
\end{lemma}

In (b) the density of the product of the measures is $\prod_v\al_v^{j-r_v}z_v^{l_v-a}/(2\pi\theta_0)$, and its product with the bracket is the bounded integrand of \eqref{eq:torus}, by \eqref{eq:key}, even if $p=\frac12$.

\begin{proof}
(a) The integral extracts the coefficient of $\prod_vz_v^{a-l_v}$ in $\prod_{uv\in G[C]}(q+pz_uz_v)$; expanding, each edge contributes $q$ if it is not kept and $pz_uz_v$ if it is kept. (b) Every $v\in C$ lies in $j-r_v$ edges of $G[C]$, so \eqref{eq:key} gives $\prod_v\al_v^{j-r_v}\prod_{uv\in G[C]}(1+\xi_u\xi_v/j)=\prod_{uv\in G[C]}(q+pz_uz_v)$. (c) By (a), $\Tor_{[N]}(0)=\theta_0^{-N}Z_a(G)p^{Na/2}q^{N(j-a)/2}=Z_a(G)\bigl(\binom jap^{a/2}q^{(j-a)/2}\bigr)^{-N}$, which is $cZ_a(G)/B(j,a)$ by \eqref{eq:Bja}.
\end{proof}

\subsection{Uniform bounds for the site measure}\label{ss:site}
For $R>0$ with $\Lm[\ind_{|\xi|\le R}]\ne0$ let
\[
 \LR=\frac{\ind_{\{|\xi|\le R\}}\,\Lm}{\Lm[\ind_{\{|\xi|\le R\}}]} .
\]

\begin{lemma}\label{lem:site}
There is an absolute $R_\star\ge1$ with the following properties, for all $1\le a\le j/2$.
\begin{enumerate}
\item[(a)] $|\al|^2=1-\frac{2\rz}j\le\e^{-2\rz/j}$; $|\al|^2|\xi|^2=2\rz$; $|\al|^2=(1+|\xi|^2/j)^{-1}$; $\Re\xi=-\frac{(q-p)|\xi|^2}{2\sigma}$; $\al=(1-\frac{p\xi}\sigma)^{-1}$ and $z=(1+\frac{q\xi}\sigma)(1-\frac{p\xi}\sigma)^{-1}$.
\item[(b)] $\theta_0\ge\frac1{3\sigma}$. Hence $|\dif\Lm|\le\sigma\e^{-\rz}\dif\phi$, and for every $\kappa>0$, $\int_{-\pi}^\pi\sigma\,\e^{-\kappa\rz}\dif\phi\le C_\kappa$.
\item[(c)] If $|\xi|>R$ and $R^2\le j$, then $\rz\ge R^2/4$. If $R_\star\le R\le\sqrt j$, then $|\Lm[\ind_{|\xi|\le R}]-1|\le C\e^{-R^2/8}\le\frac12$.
\item[(d)] Let $\Pm$ be $\Lm$ if $p\le\frac14$, or $\LR$ if $R_\star\le R\le\sqrt j$. On its support $\rz\ge|\xi|^2/8$ and $|\al|\ge\frac12$, and
\begin{equation}\label{eq:expmoment}
 \int\e^{|\xi|^2/20}\,|\dif\Pm|\le C .
\end{equation}
\item[(e)] Let $m_k=\Lm[\xi^k]$ for $0\le k\le j/2$. Then $|m_k|\le C_k$, $m_0=1$, $m_1=0$, and
\begin{equation}\label{eq:moments}
 m_2=-\frac j{j-1},\qquad m_3=O(1),\qquad m_3^2=\frac4a+O\Bigl(\frac1j\Bigr),\qquad m_4=3-\frac6a+O\Bigl(\frac1j\Bigr),
\end{equation}
with absolute constants. For $R_\star\le R\le\sqrt j$, $|\LR[\xi^k]-m_k|\le C_k\e^{-R^2/20}$.
\item[(f)] For every $C_0>0$ and $\delta>0$ there is $A$ such that $\sup_{x\in[-C_0,C_0]}\bigl|\Pm[\e^{x\xi}]-\e^{-x^2/2}\bigr|\le\delta$ for $\Pm=\Lm$ if $a\ge A$ and $p\le\frac14$, and for $\Pm=\LR$ if $a\ge A$ and $A\le R\le\sqrt j$.
\end{enumerate}
\end{lemma}

Note that $m_3$ itself is $\frac2{\sqrt a}+O(\frac{\sqrt a}j)$, and not $\frac2{\sqrt a}+O(\frac1j)$ uniformly in $a$; only $m_3=O(1)$ and the value of $m_3^2$ will be used.

\begin{proof}
(a) $|q+pz|^2=q^2+p^2+2pq\cos\phi=1-2pq(1-\cos\phi)$, and $pq(1-\cos\phi)=\rz/j$. As $|z-1|^2=2(1-\cos\phi)$, $|\al|^2|\xi|^2=2\sigma^2(1-\cos\phi)=2\rz$. So $|\al|^2=1-|\al|^2|\xi|^2/j$, which gives the third formula. Next, $(z-1)\overline{\al(z)}=(z-1)(q+p\bar z)=qz-p\bar z-(q-p)$ has real part $-(q-p)(1-\cos\phi)$, so $\Re\xi=-\sigma(q-p)(1-\cos\phi)/|\al|^2=-(q-p)|\xi|^2/(2\sigma)$. Finally $1-p\xi/\sigma=(\al-p(z-1))/\al=(q+p)/\al=1/\al$, and $\al(1+q\xi/\sigma)=\al+q(z-1)=z$.

(b) There are a constant $\kappa_\star$ and $\vartheta_m\in[0,1]$ with $m!=\kappa_\star\sqrt m(m/\e)^m\e^{\vartheta_m/(12m)}$ for $m\ge1$; by Stirling's formula, $\kappa_\star=\sqrt{2\pi}$. Hence
\[
 \theta_0=\frac1{\sqrt{2\pi}}\sqrt{\frac j{a(j-a)}}\;\e^{\vartheta_j/(12j)-\vartheta_a/(12a)-\vartheta_{j-a}/(12(j-a))}\ge\frac{\e^{-1/6}}{\sqrt{2\pi}\,\sigma}\ge\frac1{3\sigma},
\]
and also $\theta_0\sigma\sqrt{2\pi}\to1$ as $a\to\infty$, uniformly in $j\ge2a$. As $|\al|^j\le\e^{-\rz}$ by (a), the density of $|\Lm|$ is at most $\frac{3\sigma}{2\pi}\e^{-\rz}\le\sigma\e^{-\rz}$. Since $1-\cos\phi\ge2\phi^2/\pi^2$ on $[-\pi,\pi]$, $\rz\ge2\sigma^2\phi^2/\pi^2$, and the last claim follows by the substitution $w=\sigma\phi$.

(c) By (a), $\rz=\frac{|\xi|^2/2}{1+|\xi|^2/j}$, an increasing function of $|\xi|$, which for $|\xi|=R\le\sqrt j$ is at least $R^2/4$. So by (b) the variation of $\Lm$ on $\{|\xi|>R\}$ is at most $\e^{-R^2/8}\int\sigma\e^{-\rz/2}\dif\phi\le C\e^{-R^2/8}$, and $\Lm[1]=1$ (the integral extracts $[z^a]\al(z)^j=\theta_0$).

(d) If $p\le\frac14$, $|\al|\ge q-p\ge\frac12$. If $|\xi|\le R\le\sqrt j$, $|\al|^2\ge\frac12$. In both cases $\rz=|\al|^2|\xi|^2/2\ge|\xi|^2/8$. So $\e^{|\xi|^2/20}\e^{-\rz}\le\e^{-3\rz/5}$, and (b) and (c) give \eqref{eq:expmoment}.

(e) For $k\le j$, $\al^j\xi^k=\sigma^k(z-1)^k\al^{j-k}$ is a polynomial in $z$, so $m_k=\theta_0^{-1}\sigma^k[z^a]\,(z-1)^k(q+pz)^{j-k}$. Substituting $z=\frac qpw$, so that $q+pz=q(1+w)$ and $z-1=\sqrt{q/p}\,(\sqrt{q/p}\,w-\sqrt{p/q})$, and expanding the product of the $j$ factors according to the set of those which contribute a power of $w$, we get $m_k=j^{k/2}\,\E[Y_1\cdots Y_k]$, where $Y_1,\dots,Y_k$ are drawn without replacement from an urn with $a$ balls of value $\sqrt{q/p}$ and $j-a$ balls of value $-\sqrt{p/q}$. This is \BD{Lemma~6.2}; the computation is algebraic and holds for every $0<p<1$. The power sums of the urn are $P_1=0$, $P_2=j$, $P_3=j(q-p)/\sqrt{pq}$, $P_4=j(\frac1{pq}-3)$. The sums of products over ordered tuples of distinct balls are $-P_2$ for $k=2$, $2P_3$ for $k=3$, and $3P_2^2-6P_4$ for $k=4$. Dividing by $j(j-1)\cdots(j-k+1)$ and multiplying by $j^{k/2}$,
\[
 m_2=-\frac j{j-1},\qquad m_3=\frac2{\sqrt a}\,\frac{q-p}{\sqrt q}\,\frac{j^2}{(j-1)(j-2)},\qquad m_4=\frac{3j^4-6j^4/(aq)+18j^3}{j(j-1)(j-2)(j-3)} .
\]
As $\frac{(q-p)^2}q=\frac{(1-2p)^2}{1-p}=1+O(p)$ and $\frac pa=\frac1j$, $m_3^2=\frac4a+O(\frac1j)$; as $\frac1{aq}=\frac1a+\frac1{jq}$, $m_4=3-\frac6a+O(\frac1j)$. For the bound of $m_k$, $k\le j/2$: $|\xi|^k|\al|^j=(2\rz)^{k/2}|\al|^{j-k}\le(2\rz)^{k/2}\e^{-\rz/2}\le C_k\e^{-\rz/4}$, and (b) applies. In the same way the integral of $|\xi|^k|\dif\Lm|$ over $\{|\xi|>R\}$ is at most $C_k\e^{-R^2/20}$, since there $\rz\ge R^2/4$ and $\e^{-\rz/4}\le\e^{-R^2/20}\e^{-\rz/20}$. With (c) this gives the last claim.

(f) Suppose that the claim is false. Then there are $x_n\to x$ in $[-C_0,C_0]$, $a_n\to\infty$, $j_n\ge2a_n$ and, in the second case, $R_n\to\infty$, for which the difference stays larger than $\delta$. Put $w=\sigma\phi$. The density of $\Lm$ in $w$ is $(\al(\e^{\mathrm i\phi})\e^{-\mathrm ip\phi})^j/(2\pi\theta_0\sigma)$, and $2\pi\theta_0\sigma\to\sqrt{2\pi}$. For fixed $w$, $\phi=w/\sigma\to0$, and the logarithm of the characteristic function $\al(\e^{\mathrm i\phi})\e^{-\mathrm ip\phi}$ of a centred Bernoulli variable is $-\frac{pq\phi^2}2+O(pq|\phi|^3)$, so the density tends to $(2\pi)^{-1/2}\e^{-w^2/2}$; moreover $\xi\to\mathrm iw$, and the indicator of $\{|\xi|\le R_n\}$ tends to $1$. On the support of $\Pm$, $|\al|\ge\frac12$, so $|\xi|\le2\sigma|\phi|=2|w|$, and the integrand is dominated by $C\e^{-2w^2/\pi^2+2C_0|w|}$. By dominated convergence $\Pm[\e^{x_n\xi}]\to(2\pi)^{-1/2}\int\e^{-w^2/2+\mathrm ixw}\dif w=\e^{-x^2/2}$, a contradiction.
\end{proof}

\emph{The reference measure.} In regime (II), $\Pm=\Lm$; there $p\le j^{\zeta-1}\le\frac14$, and by Lemma~\ref{lem:site}(d) its support is contained in $\{|\xi|\le4\sqrt a\}$, since $|\xi|\le\sigma\cdot2/\frac12$. In regime (III), $\Pm=\LR$ with
\begin{equation}\label{eq:Rchoice}
 R=j^{31\rho}\qquad(\rho=\rho_2=\zeta/100),\qquad\text{so that}\qquad R^2=j^{62\rho}\le a\,j^{-38\rho},\qquad \e^{-R^2/20}\le N^{-100},
\end{equation}
because $a>j^\zeta=j^{100\rho}$ and $N\le j^{201}$. In both regimes we put $m_k^\circ=\Pm[\xi^k]$, so that $m^\circ_0=1$, $m^\circ_1=O(N^{-100})$ (and $m^\circ_1=0$ in regime (II)).

\begin{lemma}[tilted measures]\label{lem:tilt}
Put $c_\star=\frac1{200}$. There are absolute constants $x_0\in(0,\frac12]$ and $C_\star\ge1$ such that, for complex $x$ with $|x|\le2x_0$, $\psi(x)=\Pm[\e^{x\xi}]$ satisfies $|\psi(x)-1|\le\frac12$, and $\Pm_x=\e^{x\xi}\Pm/\psi(x)$ has mass $1$, a mean $m(x)=\Pm_x[\xi]$ with
\begin{equation}\label{eq:mean}
 |m(x)|\le C|x|+CN^{-100},\qquad|m(x)|\le1,
\end{equation}
and $\int\e^{c_\star|\xi-m(x)|^2}|\dif\Pm_x|\le C_\star$, $\int\e^{|\xi|^2/40}|\dif\Pm_x|\le C_\star$. For real $x$, $\psi(x)$ and all the moments of $\Pm_x$ are real, and $\psi(x)\in[\frac12,\frac32]$.
\end{lemma}

\begin{proof}
By \eqref{eq:expmoment}, $|\psi(x)-1|\le\int|x||\xi|\e^{|x||\xi|}|\dif\Pm|\le C|x|$ for $|x|\le1$, which is at most $\frac12$ if $x_0$ is small. The function $\psi$ is holomorphic, $|\psi''|\le C$, and $\psi'(0)=m^\circ_1$, so $m(x)=\psi'(x)/\psi(x)$ satisfies \eqref{eq:mean} if $x_0$ is small and $N$ large. The exponential moments follow from \eqref{eq:expmoment}, as $|\e^{x\xi}|\le\e^{|\xi|}$ and $|\xi-m|^2\le2|\xi|^2+2$. The density of $\Lm$ at $\bar z$ is the conjugate of its density at $z$, and $\xi(\bar z)=\overline{\xi(z)}$; the set $\{|\xi|\le R\}$ is invariant under conjugation. So $\Pm[g(\xi)]$ is real whenever $g(\bar w)=\overline{g(w)}$.
\end{proof}

\subsection{The collective variable}\label{ss:collective}
Let $C\subset[N]$ and let $Q_v$, $v\in C$, be complex measures of finite total variation carried by a bounded set of values of $\xi$. For $x\in\R$ and $t\in\C$ put
\begin{gather}
 \Wc_C(x;Q_v)=\bigotimes_{v\in C}Q_v\Bigl[\exp\Bigl(x\sum_{v\in C}\xi_v-\frac1{2N}\Bigl(\sum_{v\in C}\xi_v\Bigr)^2\Bigr)\prod_{uv\in G[C]}\Bigl(1+\frac{\xi_u\xi_v}j\Bigr)\Bigr],\label{eq:Wdef}\\
 \Wh_C(t;Q_v)=\bigotimes_{v\in C}Q_v\Bigl[\e^{t\xi^\T\Bm_C\xi/2}\prod_{uv\in G[C]}(1+y_{uv})\e^{-y_{uv}}\Bigr],\qquad y_{uv}=\frac{t\xi_u\xi_v}j,\label{eq:Whdef}
\end{gather}
with $N$, and not $|C|$, in the denominators. When all $Q_v$ are equal to $Q$ we write $\Wc_C(x;Q)$ and $\Wh_C(t;Q)$.

\begin{lemma}\label{lem:collective}
For every bounded measurable function $f$ of the variables $(z_v)$,
\begin{equation}\label{eq:gaussx}
 \bigotimes_{v\in C}Q_v\Bigl[f\prod_{uv\in G[C]}\Bigl(1+\frac{\xi_u\xi_v}j\Bigr)\Bigr]=\sqrt{\frac N{2\pi}}\int_\R\e^{-Nx^2/2}\,\bigotimes_{v\in C}Q_v\Bigl[f\,\e^{x\sum\xi_v-(\sum\xi_v)^2/(2N)}\prod_{uv}\Bigl(1+\frac{\xi_u\xi_v}j\Bigr)\Bigr]\dif x .
\end{equation}
Moreover $\Wc_C(x;Q_v)=\Wh_C(1;\e^{x\xi}Q_v)$. If $Q_v=\Psi_v\Pm$ and $|x|\le2x_0$ is real, this is $\psi(x)^{|C|}\,\Wh_C(1;\Psi_v\Pm_x)$.
\end{lemma}

\begin{proof}
For every complex $s$, $\sqrt{N/(2\pi)}\int_\R\e^{-Nx^2/2+xs}\dif x=\e^{s^2/(2N)}$; take $s=\sum_C\xi_v$ and apply Fubini's theorem, the variables $\xi_v$ being bounded. Since $A$ is symmetric with zero diagonal, $\sum_{uv\in G[C]}\frac{\xi_u\xi_v}j-\frac1{2N}(\sum_C\xi_v)^2=\frac12\xi^\T\Bm_C\xi$, which gives the second claim; the last one is clear.
\end{proof}

\section{Weakly interacting sites}\label{sec:zerofree}

This section adapts \BD{Section~7}. There the site measures are carried by $\{|\xi|\le j^{2\tau}\}$ and the boundary of $C$ satisfies the bounds given by the cleaning. Here we need larger supports, because of the truncation radius $R=j^{31\rho}$, and weaker bounds at the boundary, because sets $T$ of sites will be removed from $C$. The general lemmas of \cite{BD} which do not involve the site measures are quoted in Section~\ref{ss:gaussimports}; everything else is proved again.

\subsection{Setting}\label{ss:zf-setting}
Let $\rho\in(0,\frac1{500})$ and let $\tau,k_0$ be given by \eqref{eq:constants}. Let $\chi\ge0$ be a constant with
\begin{equation}\label{eq:chi}
 2\tau+4\chi+2\rho<1 .
\end{equation}
In regime (II) we shall take $\chi=\zeta$ (the supports are in $\{|\xi|\le4j^{\zeta/2}\}$), in regime (III) $\chi=31\rho$; in both cases \eqref{eq:chi} holds. Throughout this section $G$ is a $j$-regular graph on $[N]$, $N^{1/201}\le j\le D$, $C\subset[N]$, $r_v=|N_G(v)\setminus C|$ for $v\in C$, and we assume
\begin{equation}\label{eq:zf-standing}
 \|\Bm_C\|\le j^{-\rho},\qquad r_v\le2j^{1-\rho/2}\quad(v\in C),\qquad |[N]\setminus C|\le4Nj^{-60\rho}.
\end{equation}
These conditions are weaker than \eqref{eq:s21}. We put $S=[N]\setminus C$. The constants $C$ and the thresholds $N_0$ depend only on $\rho$, $\chi$ and the constants $c_\star,C_\star$ of \eqref{eq:s29}, unless said otherwise.

\emph{Site families.} A \emph{site family} is a family $(P_v)_{v\in C}$ of complex measures with $P_v[1]=1$, carried by $\{|\xi|\le j^\chi\}$, whose means $m_v=P_v[\xi]$ satisfy $|m_v|\le2$, and such that
\begin{equation}\label{eq:s29}
 \int\e^{c_\star|\xi-m_v|^2}\,|\dif P_v|\le C_\star\qquad(v\in C),
\end{equation}
for constants $0<c_\star\le1\le C_\star$. We write $V_v=P_v[(\xi-m_v)^2]$ and $V=\operatorname{diag}(V_v)$. Then $\int|\dif P_v|\le C_\star$ and $|V_v|\le C_\star/c_\star=:K_0$. For $t\in\C$ with $|t|\le j^\tau$ put
\begin{equation}\label{eq:zf-OmegaSigma}
 \Omega=t\Bm_C,\qquad \Sigma=(I-\Omega V)^{-1}\Omega ;
\end{equation}
since $\|\Omega V\|\le K_0j^{\tau-\rho}\le\frac12$, $I-\Omega V$ is invertible, and $\Sigma=\sum_{k\ge1}(\Omega V)^{k-1}\Omega=\Omega(I-V\Omega)^{-1}$ is symmetric. For $uv\in G[C]$ put $y_{uv}=t\xi_u\xi_v/j$ and $R_{uv}=(1+y_{uv})\e^{-y_{uv}}-1$, and for $v\in C$, $w\in\C$,
\[
 U_v(w,\xi)=\exp\bigl((\xi-m_v)w-V_vw^2/2\bigr).
\]

\begin{lemma}[norms of $\Sigma$]\label{st:VII.0}
Let $(P_v)$ be a site family.
\begin{enumerate}
\item[(a)] For $|t|\le j^\tau$, with $\delta=2j^{\tau-\rho}$ and $\alpha_R=\e j^{-2+2\tau+4\chi}$,
\begin{equation}\label{eq:s31}
 \|\Sigma\|\le\delta,\qquad \|\Sigma\|_{\infty\to\infty}\le j^{\rho/1000},\qquad |R_{uv}|\le\alpha_R\quad\text{if }|\xi_u|,|\xi_v|\le j^\chi.
\end{equation}
More precisely, the matrix $\Sigma^*$ with entries $\Sigma^*_{uv}=\sup_{|t|\le j^\tau}|\Sigma_{uv}|$ satisfies $\|\Sigma^*\|_{\infty\to\infty}\le j^{\rho/1000}$.
\item[(b)] For $|t|\le1$, $\|\Sigma\|_{\infty\to\infty}=\|\Sigma\|_{1\to1}\le C_\Sigma$ and
\begin{equation}\label{eq:s32}
 |\Sigma_{uv}|\le C_\Sigma K_{uv},\qquad K=\frac{\ind_C\ind_C^\T}N+\sum_{k=1}^{k_0}\Big(\frac{A_{C,C}}j+\frac{\ind_C\ind_C^\T}N\Big)^k,
\end{equation}
where $C_\Sigma=(2+2K_0)^{k_0+2}$. The matrix $K$ is symmetric and nonnegative, $\|K\|_{\infty\to\infty}\le2^{k_0+1}$, and $K_{uv}\le2^{k_0+1}/j$ for all $u,v$. In particular the matrix of the $\sup_{|t|\le1}|\Sigma_{uv}|$ has row sums at most $2^{k_0+1}C_\Sigma$.
\item[(c)] $\|\Bm_C\ind_C\|_1\le2|S|$ and $\|\Bm_C\ind_C\|_\infty\le3j^{-\rho/2}$. For $|t|\le1$, $\|\Sigma\ind_C\|_1\le C|S|$ and $\|\Sigma\ind_C\|_\infty\le Cj^{-\rho/2}$. If $m_v=m$ for all $v\in C$, then $\|\Sigma m\ind_C\|_\infty\le\frac12j^{-\rho/3}$ for $|t|\le j^\tau$.
\end{enumerate}
\end{lemma}

\begin{proof}
The row sums of $A_{C,C}$ are $j-r_v\le j$ and $|C|\le N$, so $\|\Bm_C\|_{\infty\to\infty}\le2$, and $|\Bm_C|\le A_{C,C}/j+\ind_C\ind_C^\T/N$. Split $\Sigma=\Sigma_\le+\Sigma_>$, where $\Sigma_\le=\sum_{k\le k_0}(\Omega V)^{k-1}\Omega$.

(a) As $\|\Omega V\|\le\frac12$, $\|\Sigma\|\le2\|\Omega\|\le2j^{\tau-\rho}$ and $\|\Sigma_>\|\le2(K_0j^{\tau-\rho})^{k_0}j^{\tau-\rho}\le j^{-499}$, uniformly in $|t|\le j^\tau$; so every entry of $\Sigma_>$ is at most $j^{-499}$, and, as $N\le j^{201}$, every row of $|\Sigma_>|$ has sum at most $j^{-298}$. Next, entrywise and uniformly in $|t|\le j^\tau$, $|\Sigma_\le|\le\sum_{k\le k_0}j^{\tau k}K_0^{k-1}|\Bm_C|^k$, a matrix with row sums at most $\sum_{k\le k_0}(2j^\tau)^k\max(1,K_0)^{k-1}\le Cj^{\tau k_0}\le Cj^{\rho/10^4}$. This gives the bounds on $\|\Sigma^*\|_{\infty\to\infty}$ and $\|\Sigma\|_{\infty\to\infty}$. On the supports, $|y_{uv}|\le j^{\tau+2\chi-1}\le1$ by \eqref{eq:chi}, and $(1+y)\e^{-y}-1=\sum_{l\ge2}\kappa_ly^l$ with $\kappa_l=(-1)^l(1-l)/l!$, $|\kappa_l|\le1/(l-2)!$, so $|R_{uv}|\le\e|y_{uv}|^2\le\alpha_R$.

(b) For $|t|\le1$, $|(\Omega V)^{k-1}\Omega|\le K_0^{k-1}(A_{C,C}/j+\ind_C\ind_C^\T/N)^k$, while every entry of $\Sigma_>$ is at most $\|\Sigma_>\|\le2(K_0j^{-\rho})^{k_0}j^{-\rho}\le j^{-499}\le N^{-2}$. This gives \eqref{eq:s32}, as $\max(1,K_0)^{k_0}+1\le C_\Sigma$; the bound is uniform in $|t|\le1$. The row sums of $|\Sigma|$ are at most $\sum_{k\le k_0}2^k\max(1,K_0)^{k-1}+j^{-298}\le C_\Sigma$, and $\Sigma$ is symmetric. The entries of $A_{C,C}/j+\ind_C\ind_C^\T/N$ are at most $2/j$ and its row sums at most $2$, so the entries of its $k$-th power are at most $2^k/j$; summing over $k\le k_0$ and adding $1/N$ gives $K_{uv}\le2^{k_0+1}/j$, and similarly $\|K\|_{\infty\to\infty}\le1+\sum_{k\le k_0}2^k\le2^{k_0+1}$.

(c) For $v\in C$, $(\Bm_C\ind_C)_v=(j-r_v)/j-|C|/N=-r_v/j+|S|/N$. As $\sum_{v\in C}r_v\le j|S|$, $\|\Bm_C\ind_C\|_1\le2|S|$, and by \eqref{eq:zf-standing} $\|\Bm_C\ind_C\|_\infty\le2j^{-\rho/2}+4j^{-60\rho}\le3j^{-\rho/2}$. For $|t|\le1$, $(I-\Omega V)^{-1}=\sum_{k\ge0}(\Omega V)^k$ has $\|\cdot\|_{1\to1}$ and $\|\cdot\|_{\infty\to\infty}$ at most $\sum_{k\le k_0}(2K_0)^k+2\sqrt N(K_0j^{-\rho})^{k_0+1}\le C$, and $\Sigma\ind_C=(I-\Omega V)^{-1}t\Bm_C\ind_C$; this gives the two bounds for $|t|\le1$. For the last statement, $\|\Omega\ind_C\|_\infty\le3j^{\tau-\rho/2}$ and $\|\Omega V\|_{\infty\to\infty}\le2K_0j^\tau$. Hence $\|\Sigma_\le m\ind_C\|_\infty\le2\sum_{k\le k_0}(2K_0j^\tau)^{k-1}3j^{\tau-\rho/2}\le Cj^{\tau k_0-\rho/2}\le Cj^{-\rho/2+\rho/10^4}$, and $\|\Sigma_>m\ind_C\|_\infty\le2j^{-298}$. Both are small compared with $j^{-\rho/3}$.
\end{proof}

\subsection{Quoted lemmas}\label{ss:gaussimports}
The following statements are proved in \BD{Sections~7.2--7.4 and~7.6}. They concern arbitrary finite index sets, matrices, entire functions and weights; no site measure, no graph and no number $a$ occurs in them, and we use them as they are stated there.

Let $I$ be a finite set and $Q$ a complex symmetric $I\times I$ matrix. For a polynomial in $w=(w_u)_{u\in I}$, $\E_Q$ is defined by Wick's formula: for a finite set $H$ and a map $\mathsf a:H\to I$,
\begin{equation}\label{eq:zf-wick}
 \E_Q\prod_{h\in H}w_{\mathsf a(h)}=\sum_\pi\prod_{\{h,h'\}\in\pi}Q_{\mathsf a(h)\mathsf a(h')},
\end{equation}
the sum over the perfect matchings $\pi$ of $H$, extended linearly.
\begin{enumerate}
\item[(G1)] \BD{Lemma~7.4}. Let $\delta>0$ and $\|Q\|\le\delta$. There is a centred Gaussian vector $\eta$ in $\C^I\simeq\R^{2|I|}$, a \emph{realisation of $Q$ with parameter $\delta$}, whose real covariance matrix has its spectrum in $[\frac\delta2,\frac{3\delta}2]$, with $\E f(\eta)=\E_Qf$ for every polynomial $f$ and $\E\e^{\zeta^\T\eta}=\e^{\zeta^\T Q\zeta/2}$ for $\zeta\in\C^I$. Its density is at most $3^{|I|}$ times that of the \emph{reference law} $\PP_\delta$, under which the $2|I|$ real coordinates are independent centred Gaussian variables of variance $\frac{3\delta}2$. Under $\PP_\delta$,
\begin{equation}\label{eq:zf-refmoment}
 \E_\delta\e^{\gamma|\eta|^2}=(1-3\gamma\delta)^{-|I|}\qquad(0\le3\gamma\delta<1).
\end{equation}
\item[(G2)] \BD{Lemma~7.5 and Definition~7.6}. If $f$ is entire on $\C^I$, $|f(w)|\le C_f\e^{\gamma|w|^2}$, $\|Q\|\le\delta$ and $12\e\gamma\delta<1$, then $f(\eta)$ is integrable for every realisation $\eta$ of $Q$ with a parameter in $[\|Q\|,\delta]$, and $\E f(\eta)$ is the limit of $\E_Q$ of the Taylor truncations of $f$; this number is written $\E_Qf$. If $Q$ and $f$ depend holomorphically on parameters, with these bounds locally uniform, then $\E_Qf$ is holomorphic in the parameters.
\item[(G3)] \BD{Lemma~7.7}. Let $f_u$ $(u\in I)$ be entire functions of one variable, $|f_u(w)|\le C_g\e^{\gamma|w|^2}$, and $Q_0,Q_1$ complex symmetric matrices, $Q_1$ with zero diagonal, with $\|Q_0+sQ_1\|\le\delta$ for $0\le s\le1$ and $48\e^2\gamma\delta<1$. Then
\[
 \E_{Q_0+Q_1}\prod_uf_u(w_u)-\E_{Q_0}\prod_uf_u(w_u)=\int_0^1\sum_{\{u,v\}\subset I}(Q_1)_{uv}\,\E_{Q_0+sQ_1}\Bigl[f'_u(w_u)f'_v(w_v)\prod_{y\ne u,v}f_y(w_y)\Bigr]\dif s .
\]
\item[(G4)] \BD{Lemma~7.8}. Let $K_1>0$, $\delta_0K_1\le\frac1{100}$, $\|Q\|<\delta_0$, $M$ a complex diagonal matrix with $|M_{vv}|<K_1$, $\mu\in\C^I$, and $F$ entire on $\C^I$ with $|F(w)|\le C_F\e^{\gamma_F|w|^2}$, $100\e(\gamma_F+K_1+1)\delta_0<1$. Put $\Sigma_Q=(I-QM)^{-1}Q$. Then
\begin{equation}\label{eq:zf-square}
 \E_Q\bigl[\e^{w^\T Mw/2+w^\T\mu}F(w)\bigr]=\det(I-QM)^{-1/2}\,\e^{\mu^\T\Sigma_Q\mu/2}\,\E_{\Sigma_Q}\bigl[F(w+\Sigma_Q\mu)\bigr],
\end{equation}
where $\det(I-QM)^{-1/2}=\exp(\frac12\sum_{k\ge1}\frac1k\tr(QM)^k)$.
\item[(G5)] \BD{Lemma~7.13 and Proposition~7.15}. Let $C$ be a finite set, and let the weights $w(B)\in\C$, $\varnothing\ne B\subset C$, be holomorphic functions of parameters $\theta$ in a connected open set $\Theta$, and $|w(B)|_{\mathrm{maj}}\ge\sup_\Theta|w(B)|$ numbers with $\sup_{x\in C}\sum_{B\ni x}|w(B)|_{\mathrm{maj}}\e^{5|B|}\le\frac1{10}$. Let $\Xi=\sum\prod_iw(B_i)$, the sum over the families $\{B_1,\dots,B_k\}$, $k\ge0$, of pairwise disjoint nonempty subsets of $C$. Then $\Xi\ne0$ on $\Theta$, and $\Xi$ has a holomorphic logarithm
\begin{equation}\label{eq:zf-cluster}
 \log\Xi=\sum_{k\ge1}\frac1{k!}\sum_{(B_1,\dots,B_k)}\varphi^{\mathrm T}(B_1,\dots,B_k)\prod_{i=1}^kw(B_i),
\end{equation}
the \emph{cluster sum}, where the $\varphi^{\mathrm T}(B_1,\dots,B_k)$ are integers which depend only on the intersections of the $B_i$. The series converges absolutely and uniformly, $|\log\Xi|\le|C|/10$, and for every $x\in C$
\begin{equation}\label{eq:zf-clusterbound}
 \sum_{k\ge1}\frac1{k!}\sum_{(B_1,\dots,B_k):\,x\in\bigcup_iB_i}\bigl|\varphi^{\mathrm T}(B_1,\dots,B_k)\bigr|\prod_{i=1}^k|w(B_i)|_{\mathrm{maj}}\ \e^{2|\bigcup_iB_i|}\le\frac1{10}.
\end{equation}
The set $\bigcup_iB_i$ is the \emph{support} of the term of $(B_1,\dots,B_k)$; if each $w(B)$ depends only on parameters attached to the points of $B$, the term depends only on the parameters attached to its support.
\end{enumerate}

\subsection{The Gaussian representation}\label{ss:zf-gaussrep}
Let $(P_v)$ be a site family, $J\subset C$, and let $Q_v$, $v\in C$, be complex measures of finite total variation carried by $\{|\xi|\le j^\chi\}$, with $Q_v=P_v$ for $v\notin J$. For $h\in\C^C$ put
\begin{equation}\label{eq:zf-Xi}
 \Xi(h;Q_v)=\E_\Sigma\bigotimes_{v\in C}Q_v\Bigl[\prod_{v\in C}U_v(w_v+h_v,\xi_v)\prod_{uv\in G[C]}(1+R_{uv})\Bigr],
\end{equation}
where $\Sigma$, $m_v$, $V_v$ and $U_v$ \emph{are those of the family} $(P_v)$, also at the sites of $J$. We write $\Xi(h)=\Xi(h;P_v)$.

\begin{proposition}[Gaussian representation]\label{st:I.11}
For $|t|\le j^\tau$, $\Xi(h;Q_v)$ is well defined, holomorphic in $(t,h)$ for $|t|<j^\tau$, and, with $\mathbf m=(m_v)_{v\in C}$,
\begin{equation}\label{eq:s30}
 \Wh_C(t;Q_v)=\det(I-\Omega V)^{-1/2}\,\exp\bigl(\mathbf m^\T\Sigma\mathbf m/2\bigr)\,\Xi(\Sigma\mathbf m;Q_v).
\end{equation}
\end{proposition}

\begin{proof}
Let $\eta$ be a realisation of $\Omega$ with parameter $\delta_0=2j^{\tau-\rho}$. For fixed $\xi$, $\e^{\xi^\T\Omega\xi/2}=\E\e^{\xi^\T\eta}$ by (G1). The measures $Q_v$ have finite total variation, $|\xi_v|\le j^\chi$ and $|1+R_{uv}|\le2$ on the supports by \eqref{eq:s31}, so Fubini's theorem gives $\Wh_C(t;Q_v)=\E\bigotimes_vQ_v[\e^{\xi^\T\eta}\prod(1+R_{uv})]$. The identity
\begin{equation}\label{eq:pointwise}
 \e^{\xi^\T\eta}=\e^{\eta^\T\mathbf m}\,\e^{\eta^\T V\eta/2}\prod_{v\in C}U_v(\eta_v,\xi_v)
\end{equation}
holds for all $\xi$ and $\eta$: it is the definition of $U_v$, and it does not depend on the measures against which one integrates. Hence $\Wh_C(t;Q_v)=\E_\Omega\bigl[\e^{w^\T Vw/2+w^\T\mathbf m}F(w)\bigr]$ with $F(w)=\bigotimes_vQ_v[\prod_vU_v(w_v,\xi_v)\prod(1+R_{uv})]$. This function is entire, and as $|U_v(w,\xi)|\le\e^{(j^\chi+2)|w|+K_0|w|^2/2}$ on the supports, $|F(w)|\le C_F\e^{(K_0+1)|w|^2}$, where $C_F$ may depend on $N$ and on all the data. Apply (G4) with $Q=\Omega$, $M=V$, $\mu=\mathbf m$, $K_1=\gamma_F=K_0+1$ and $\delta_0=2j^{\tau-\rho}$; its conditions hold for $j\ge j_0$. This is \eqref{eq:s30}, with $\Xi(h;Q_v)=\E_\Sigma F(w+h)$, which is well defined and holomorphic in $(t,h)$ by (G2), since $\|\Sigma\|\le2j^{\tau-\rho}$.
\end{proof}

\subsection{The polymer gas}\label{ssec:zf-polymers}
\emph{Derivative bounds.} For $v\in C$ put $1+g_v(w)=P_v[U_v(w,\cdot)]$.

\begin{lemma}\label{lem:zf-derivatives}
There is $C_d\ge K_0+1$, depending only on $c_\star,C_\star$, such that for every site family, $v\in C$, $z\in\C$ and $r\ge0$,
\begin{equation}\label{eq:zf-derivatives}
 \int|\partial_w^rU_v(z,\xi)|\,|\dif P_v|(\xi)\le C_d^{r+1}\sqrt{r!}\,\e^{C_d|z|^2},\qquad |g_v^{(r)}(z)|\le C_d^{r+1}\sqrt{r!}\,|z|^{(3-r)_+}\e^{C_d|z|^2}.
\end{equation}
In particular $g_v$ has a zero of order at least $3$ at $0$.
\end{lemma}

\begin{proof}
For $|\zeta|\le\varrho$, $|U_v(\zeta,\xi)|\le\exp(|\xi-m_v||\zeta|+K_0|\zeta|^2/2)\le\exp(c_\star|\xi-m_v|^2+\gamma_0|\zeta|^2)$ with $\gamma_0=1/(4c_\star)+K_0/2$. Cauchy's inequality on the circle of radius $\sqrt{r+1}$ around $z$, \eqref{eq:s29} and $|\zeta|^2\le2|z|^2+2(r+1)$ give $\int|\partial^r_wU_v(z,\xi)||\dif P_v|\le r!(r+1)^{-r/2}C_\star\e^{2\gamma_0(r+1)}\e^{2\gamma_0|z|^2}$, and $r!(r+1)^{-r/2}\le\sqrt{r!}$ because $r!\le(r+1)^r$. Next, $P_v[\e^{(\xi-m_v)w}]=1+V_vw^2/2+O(w^3)$ (mass $1$, mean $m_v$, variance $V_v$), so $1+g_v(w)=\e^{-V_vw^2/2}P_v[\e^{(\xi-m_v)w}]=1+O(w^3)$. For $r\ge1$, $g_v^{(r)}(z)=P_v[\partial_w^rU_v(z,\cdot)]$ obeys the first bound; for $r\le2$ and $|z|\le1$, Taylor's formula gives $|g_v^{(r)}(z)|\le|z|^{3-r}\max_{|\zeta|\le1}|g_v^{(3)}(\zeta)|$; for $|z|\ge1$, $|z|^{(3-r)_+}\ge1$, and $|g_v(z)|\le1+C_\star\e^{2\gamma_0}\e^{2\gamma_0|z|^2}$. All this gives \eqref{eq:zf-derivatives} for a suitable $C_d$.
\end{proof}

\emph{Insertions.} In Section~\ref{sec:perturbed} we need a slightly more general gas. Let $J\subset C$ and $z\in\C^J$. For $v\in J$ let $\nu_v$ be a complex measure of finite total variation carried by $\{|\xi|\le j^\chi\}$, and $K_v(w,\xi)$ a continuous function on $\C\times\{|\xi|\le j^\chi\}$, entire in $w$, such that, for some constants $C_{\mathrm{ins}}\ge1$ and $C_K<\infty$ (the latter may depend on $N$ and on all the data),
\begin{equation}\label{eq:zf-insertion}
 \int|\partial_w^rK_v(w,\xi)|\,|\dif\nu_v|(\xi)\le C_{\mathrm{ins}}^{r+1}\sqrt{r!}\,\e^{C_{\mathrm{ins}}|w|^2}\quad(r\ge0,\ w\in\C),\qquad |K_v(w,\xi)|\le C_K\e^{C_{\mathrm{ins}}|w|^2}.
\end{equation}
For $v\in C$ let $\kappa_v(w,\dif\xi)=U_v(w,\xi)P_v(\dif\xi)$ if $v\notin J$, and $\kappa_v(w,\dif\xi)=U_v(w,\xi)P_v(\dif\xi)+z_vK_v(w,\xi)\nu_v(\dif\xi)$ if $v\in J$, and put
\begin{equation}\label{eq:zf-Xiz}
 \Xi_z(h)=\E_\Sigma\int\prod_{v\in C}\kappa_v(w_v+h_v,\dif\xi_v)\prod_{uv\in G[C]}(1+R_{uv}),
\end{equation}
meaning, as in \eqref{eq:zf-Xi}, $\E_\Sigma$ applied to the entire function of $w$ obtained after integration in $\xi$. It is affine in each $z_v$, and $\Xi_z(h)=\Xi(h)$ if $J=\varnothing$ or $z=0$. We put $k_v(w)=\int K_v(w,\xi)\,\nu_v(\dif\xi)$ for $v\in J$.

\emph{The interpolated integrals.} In the rest of this subsection $|t|\le j^\tau$, $\|h\|_\infty\le1$, $J$, $z$ and $(\nu_v,K_v)_{v\in J}$ are as above, $\delta=2j^{\tau-\rho}$ (so that $\|\Sigma\|\le\delta$ by Lemma~\ref{st:VII.0}(a)), and $E$ is the edge set of $G[C]$. Let $Y\subset C$, $n=(n_v)\in\mathbb N^Y$, $Q$ a complex symmetric $C\times C$ matrix with $\|Q\|\le\delta$, $\theta\in[0,1]^E$, and $F$ a set of edges of $G[Y]$. Put
\begin{equation}\label{eq:zf-T}
 T_Y(n,Q,\theta,F)=\E_Q\int\prod_{v\in Y}\partial_w^{n_v}\kappa_v(w_v+h_v,\dif\xi_v)\prod_{e\in F}R_e\prod_{e\in E(G[Y])}(1+\theta_eR_e),
\end{equation}
where $\E_Q$ acts on $(w_v)_{v\in Y}$ with the covariance $Q_{Y\times Y}$, and $Z(Y)=T_Y(0,\Sigma,1,\varnothing)$, $Z(\varnothing)=1$. By definition, $\Xi_z(h)=Z(C)$. For $X\subset C$ and $0\le s\le1$ let $Q^{X,s}$ be obtained from $Q$ by multiplying by $s$ the entries $Q_{uv}$ with exactly one of $u,v$ in $X$, and define $\theta^{X,s}$ in the same way. Then $\|Q^{X,s}\|\le\|Q\|$, because $Q^{X,s}=\frac{1+s}2Q+\frac{1-s}2\mathsf DQ\mathsf D$, where $\mathsf D$ is the diagonal matrix equal to $1$ on $X$ and to $-1$ off $X$.

\emph{Clusters.} For $\varnothing\ne X\subset B\subset C$ we define $\mathsf K_B(X,n,Q,\theta,F)$, where $n$ is supported on $X$ and $F\subset E(G[X])$, by $\mathsf K_X(X,n,Q,\theta,F)=T_X(n,Q,\theta,F)$ and, for $B\ne X$,
\begin{multline}\label{eq:zf-K}
 \mathsf K_B(X,n,Q,\theta,F)=\sum_{u\in X}\sum_{v\in B\setminus X}\int_0^1\Big[Q_{uv}\,\mathsf K_B\big(X\cup\{v\},n+\mathbf e_u+\mathbf e_v,Q^{X,s},\theta^{X,s},F\big)\\
 +\ind_{uv\in E}\,\theta_{uv}\,\mathsf K_B\big(X\cup\{v\},n,Q^{X,s},\theta^{X,s}[uv\to0],F\cup\{uv\}\big)\Big]\dif s ,
\end{multline}
where $\theta[e\to0]$ is $\theta$ with its value at $e$ replaced by $0$. We call $(X,n,Q,\theta,F)$ together with $\lambda\in[0,1]^X$ \emph{admissible data} if $\|Q\|\le\delta$, $Q_{uv}=\Sigma_{uv}$ and $\theta_{uv}=1$ for $u,v\notin X$, and $Q_{uv}=\lambda_u\Sigma_{uv}$ and $\theta_{uv}=\lambda_u$ for $u\in X$, $v\notin X$ (the statements on $\theta$ for $uv\in E$). If the data are admissible, then so are those of both terms of \eqref{eq:zf-K}, with $\lambda$ replaced by $\lambda^{v,s}$, where $\lambda^{v,s}_w=s\lambda_w$ for $w\in X$ and $\lambda^{v,s}_v=1$.

\begin{lemma}[decomposition]\label{st:zf-decomp}
For admissible data and $X\subset Y\subset C$,
\[
 T_Y(n,Q,\theta,F)=\sum_{X\subset B\subset Y}\mathsf K_B(X,n,Q,\theta,F)\,Z(Y\setminus B).
\]
\end{lemma}

\begin{proof}
Induction on $|Y\setminus X|$; for $Y=X$ there is nothing to prove. Put $H(s_1,s_2)=T_Y(n,Q^{X,s_1},\theta^{X,s_2},F)$, so that the left-hand side is $H(1,1)$. At $s_1=s_2=0$ the covariance is block diagonal along $X$ and $Y\setminus X$, so the two groups of Gaussian variables are independent, and the edges between them carry the factor $1$. Hence $H(0,0)=T_X(n,Q,\theta,F)\,Z(Y\setminus X)$. Next, $\frac{\dif}{\dif s}H(s,s)$ is the sum of the two partial derivatives. The derivative in the covariance is given by (G3), applied for fixed values of the variables $\xi$ (the hypotheses hold for $j\ge j_0$, by \eqref{eq:zf-derivatives}, \eqref{eq:zf-insertion} and Cauchy's inequality): it is $\sum_{u\in X}\sum_{v\in Y\setminus X}Q_{uv}T_Y(n+\mathbf e_u+\mathbf e_v,Q^{X,s},\theta^{X,s},F)$. The derivative in the edge factors is $\sum\theta_{uv}T_Y(n,Q^{X,s},\theta^{X,s}[uv\to0],F\cup\{uv\})$, over the edges $uv\in E$ with $u\in X$, $v\in Y\setminus X$. In both sums apply the induction hypothesis to $X\cup\{v\}$, integrate over $s\in[0,1]$, and exchange the sums over $v$ and $B$. By \eqref{eq:zf-K} this gives the terms with $B\ne X$, and $H(0,0)$ is the term $B=X$.
\end{proof}

For $a\in B\subset C$ let $w_a(B)=\mathsf K_B(\{a\},0,\Sigma,1,\varnothing)-\ind_{B=\{a\}}$. These are the values of $\mathsf K_B$ on admissible data with $X=\{a\}$ and $\lambda_a=1$.

\begin{lemma}[polymer representation]\label{st:I.7}
Let $|t|\le j^\tau$, $\|h\|_\infty\le1$, and $J$, $z$, $(\nu_v,K_v)_{v\in J}$ as above. Then
\begin{equation}\label{eq:zf-gas}
 \Xi_z(h)=\sum_{\{B_1,\dots,B_k\}}\prod_{i=1}^kw(B_i),
\end{equation}
the sum over all families ($k\ge0$) of pairwise disjoint nonempty subsets of $C$, with no other constraint. The weight $w(B)$ depends on $h$ and $z$ only through $h_v,z_v$ with $v\in B$, and it is analytic in $(t,h,z)$ for $|t|<j^\tau$.
\end{lemma}

\begin{proof}
Lemma~\ref{st:zf-decomp} with $X=\{a\}$ gives, for every $Y\subset C$ and every $a\in Y$,
\begin{equation}\label{eq:zf-rec}
 Z(Y)=Z(Y\setminus\{a\})+\sum_{a\in B\subset Y}w_a(B)\,Z(Y\setminus B).
\end{equation}
By induction on $|Y|$ we show that $w_a(Y)$ does not depend on $a\in Y$ and that $Z(Y)$ is the sum in \eqref{eq:zf-gas} over the families of subsets of $Y$, with $w(B)=w_a(B)$. In \eqref{eq:zf-rec}, by induction, all terms except $w_a(Y)Z(\varnothing)$ add up to the sum over the families of subsets of $Y$ other than the family $\{Y\}$. Hence $w_a(Y)$ is $Z(Y)$ minus this sum, which does not involve $a$. As $Z(C)=\Xi_z(h)$, this is \eqref{eq:zf-gas}. The locality is clear from \eqref{eq:zf-T} and \eqref{eq:zf-K}, and the analyticity follows from (G2) and dominated convergence in $(\xi,s)$.
\end{proof}

\begin{lemma}[the bound \eqref{eq:s33}]\label{st:I.8}
There is a constant $C'_1\ge1$, depending only on $c_\star,C_\star,C_{\mathrm{ins}}$, with the following property. Let $\mathcal T$ be a set of values of $t$ with $|t|\le j^\tau$, let $\Sigma^{\mathcal T}_{vw}=\sup_{t\in\mathcal T}|\Sigma_{vw}|$, and let $\tilde u\in(0,1)$, $\Lambda\ge1$, $\bar h\in[0,1]$ satisfy
\[
 \sqrt\delta+\bar h\le\tilde u,\qquad\|\Sigma^{\mathcal T}\|_{\infty\to\infty}\le\Lambda,\qquad j\alpha_R\tilde u^{-6}\le1,\qquad C'_1\tilde u\Lambda\le1 .
\]
Consider the weights of Lemma~\ref{st:I.7} for $t\in\mathcal T$, $\|h\|_\infty\le\bar h$ and $|z_v|\le\tilde u^3$. Then, for $N\ge N_0(c_\star,C_\star,C_{\mathrm{ins}})$, there are numbers $|w(B)|_{\mathrm{maj}}\ge\sup|w(B)|$, the supremum being over these parameters, such that for every $x\in C$
\begin{equation}\label{eq:zf-maj}
 \sum_{B\ni x}|w(B)|_{\mathrm{maj}}\,\e^{5|B|}\le C'_1\tilde u^3 .
\end{equation}
In particular, for $J=\varnothing$, $|t|\le j^\tau$ and $\|h\|_\infty\le j^{-\rho/3}$, and $N\ge N_0$,
\begin{equation}\label{eq:s33}
 \sup_{x\in C}\sum_{B\ni x}|w(B)|_{\mathrm{maj}}\,\e^{5|B|}\le\frac1{10}.
\end{equation}
\end{lemma}

\begin{proof}
Let $C_2=\max(C_d,C_{\mathrm{ins}})$ ($C_2=C_d$ if $J=\varnothing$), $\beta=\alpha_R\tilde u^{-6}$, and, for $m\ge0$, $\Phi(m)=M_1C_2^m\sqrt{m!}\,\tilde u^{(3-m)_+}$, where the constant $M_1$ is fixed below.

\emph{Step 1: one set of sites.} Let $(X,n,Q,\theta,F)$ be admissible. Suppose that every $v\in X$ has $n_v\ge1$ or lies on an edge of $F$. Then
\begin{equation}\label{eq:zf-base}
 |T_X(n,Q,\theta,F)|\le\beta^{|F|}\prod_{v\in X}\Phi(n_v),
\end{equation}
and if $X=\{a\}$, $n_a=0$, $F=\varnothing$, then $|T_X-1|\le\Phi(0)$. To prove this, expand $\prod_{e\in E(G[X])}(1+\theta_eR_e)$ into the sum over the sets $F'$ of edges of $\theta^{F'}R^{F'}$, and let $V'$ be the set of the ends of the edges of $F\cup F'$. For $v\notin V'$ the variable $\xi_v$ appears only in $\kappa_v$, and we integrate it first: it gives $\partial_w^{n_v}(g_v+z_vk_v)(w_v+h_v)$, plus $1$ if $n_v=0$, where $k_v(w)=\int K_v(w,\xi)\,\nu_v(\dif\xi)$ (and no term $z_vk_v$ if $v\notin J$). For $v\in V'$ we bound the integral over $\xi_v$ by taking moduli, and $|R_e|\le\alpha_R$ by \eqref{eq:s31}. In the case $X=\{a\}$, $n_a=0$, the term $1$ is the subtracted one. By (G1), the Gaussian expectation of the modulus is at most $3^{|X|}$ times that under the reference law $\PP_\delta$, under which the $\eta_v$ are independent. Put $\zeta_v=\eta_v+h_v$. By \eqref{eq:zf-derivatives}, \eqref{eq:zf-insertion} and $|z_v|\le\tilde u^3<1$, the factor of $v$ is at most $2C_2^{n_v+1}\sqrt{n_v!}\,\e^{C_2|\zeta_v|^2}$ if $v\in V'$, and at most $C_2^{n_v+1}\sqrt{n_v!}\,\big(|\zeta_v|^{(3-n_v)_+}+\tilde u^3\big)\e^{C_2|\zeta_v|^2}$ if $v\notin V'$. Under $\PP_\delta$, for $0\le k\le3$ and $|h_v|\le\bar h\le1$, we have $|\zeta_v|^k\le4(|\eta_v|^k+|h_v|^k)$ and $\e^{C_2|\zeta_v|^2}\le\e^{2C_2}\e^{2C_2|\eta_v|^2}$; by the Cauchy--Schwarz inequality and \eqref{eq:zf-refmoment}, $\E_\delta|\eta_v|^k\e^{2C_2|\eta_v|^2}\le(\E_\delta|\eta_v|^{2k})^{1/2}(\E_\delta\e^{4C_2|\eta_v|^2})^{1/2}\le C\delta^{k/2}$ for $\delta\le1/(24C_2)$. Hence $\E_\delta|\zeta_v|^k\e^{C_2|\zeta_v|^2}\le C_3(\sqrt\delta+|h_v|)^k\le C_3\tilde u^k$, with $C_3$ depending only on $C_2$. So the factor of $v$ has expectation at most $2C_2C_3\,C_2^{n_v}\sqrt{n_v!}$, times $\tilde u^{(3-n_v)_+}$ if $v\notin V'$. As $|V'|\le2(|F|+|F'|)$, the product of the missing factors $\tilde u^{-(3-n_v)_+}$, $v\in V'$, is at most $\tilde u^{-6(|F|+|F'|)}$. Finally $\sum_{F'}\beta^{|F'|}=(1+\beta)^{|E(G[X])|}\le\e^{\beta j|X|/2}\le\e^{|X|/2}$. This proves \eqref{eq:zf-base} with $M_1=6\e^{1/2}C_2C_3$.

\emph{Step 2: a majorant.} Let $A_{uv}$ be the adjacency matrix of $G$. For $X\subset B$, $n\in\mathbb N^X$, $F\subset E(G[X])$, $\lambda\in[0,1]^X$, define $\mathsf M_B(X,n,F,\lambda)$ by $\mathsf M_X=\beta^{|F|}\prod_{v\in X}\Phi(n_v)$ and, for $B\ne X$,
\begin{multline*}
 \mathsf M_B(X,n,F,\lambda)=\sum_{u\in X}\sum_{v\in B\setminus X}\lambda_u\int_0^1\Big[\Sigma^{\mathcal T}_{uv}\,\mathsf M_B(X\cup\{v\},n+\mathbf e_u+\mathbf e_v,F,\lambda^{v,s})\\
 +A_{uv}\,\mathsf M_B(X\cup\{v\},n,F\cup\{uv\},\lambda^{v,s})\Big]\dif s .
\end{multline*}
By induction on $|B\setminus X|$, using \eqref{eq:zf-base}, \eqref{eq:zf-K}, $|Q_{uv}|\le\lambda_u\Sigma^{\mathcal T}_{uv}$ and $\theta_{uv}=\lambda_u$, we get $|\mathsf K_B(X,n,Q,\theta,F)|\le\mathsf M_B(X,n,F,\lambda)$ for admissible data satisfying the assumption of Step 1 (both terms of \eqref{eq:zf-K} satisfy it again). In the same way, with $\mathsf M^a_B=\mathsf M_B(\{a\},0,\varnothing,1)$, we get $|w_a(B)|\le\mathsf M^a_B$, the case $B=\{a\}$ being the bound on $|T_X-1|$.

\emph{Step 3: summation.} Put $c=\e^5$ and suppose that
\begin{equation}\label{eq:zf-cond}
 c\,\big(\e^3\Phi(1)\,C_2\tilde u^{-1}\Lambda+\e\,\beta j\,\Phi(0)\big)\le1 .
\end{equation}
Then, with $L=\sum_{v\in X}(n_v+1)\lambda_v$,
\[
 \sum_{B\supset X}c^{|B\setminus X|}\,\mathsf M_B(X,n,F,\lambda)\le\beta^{|F|}\prod_{v\in X}\Phi(n_v)\,\e^{L}.
\]
We argue by induction on $|C\setminus X|$. The term $B=X$ is $\beta^{|F|}\prod\Phi(n_v)$. In the other terms, insert the recursion, exchange the sums over $v$ and $B$, and apply the induction hypothesis to $X\cup\{v\}$. Note that $\Phi(m+1)\le(m+1)C_2\tilde u^{-1}\Phi(m)$. In the first term the value of $L$ for the new data is $s\sum_{w\in X}(n_w+1)\lambda_w+s\lambda_u+2\le sL+3$, in the second it is at most $sL+1$. Summing over $v$ with $\sum_v\Sigma^{\mathcal T}_{uv}\le\Lambda$ and $\sum_vA_{uv}=j$, we find that the sum over $B\ne X$ is at most
\[
 \beta^{|F|}\prod_{w\in X}\Phi(n_w)\sum_{u\in X}\lambda_u\,c\,\Big((n_u+1)C_2\tilde u^{-1}\Phi(1)\Lambda\,\e^3+\beta j\Phi(0)\,\e\Big)\int_0^1\e^{sL}\dif s .
\]
By \eqref{eq:zf-cond} the sum over $u$ is at most $\sum_u\lambda_u(n_u+1)=L$, and $1+L\int_0^1\e^{sL}\dif s=\e^L$.

\emph{Conclusion.} Since $\Phi(1)=M_1C_2\tilde u^2$, $\Phi(0)=M_1\tilde u^3$, $\beta j\le1$ and $\Lambda\ge1$, the left side of \eqref{eq:zf-cond} is at most $cM_1(\e^3C_2^2+\e)\,\tilde u\Lambda$. Let $C'_1=\max\big(1,cM_1(\e^3C_2^2+\e),\e^6M_1\big)$, so that \eqref{eq:zf-cond} holds. Put $|w(B)|_{\mathrm{maj}}=\min_{a\in B}\mathsf M^a_B$. It is at least $\sup|w(B)|$ by Step 2 and the independence of $w_a(B)$ of $a$. Step 3 with $X=\{x\}$, $L=1$, gives $\sum_{B\ni x}c^{|B|-1}\mathsf M^x_B\le\e\,\Phi(0)$, hence $\sum_{B\ni x}|w(B)|_{\mathrm{maj}}\e^{5|B|}\le\e^6M_1\tilde u^3\le C'_1\tilde u^3$, which is \eqref{eq:zf-maj}.

For \eqref{eq:s33} take $\mathcal T=\{|t|\le j^\tau\}$, $\bar h=j^{-\rho/3}$, $\tilde u=3j^{-\rho/3}$ (so that $\sqrt\delta+\bar h\le\tilde u$, as $\sqrt\delta\le2j^{(\tau-\rho)/2}\le2j^{-\rho/3}$) and $\Lambda=2j^{\rho/1000}$: by Lemma~\ref{st:VII.0}(a), $\|\Sigma^{\mathcal T}\|_{\infty\to\infty}\le j^{\rho/1000}$, and $j\alpha_R\tilde u^{-6}=\e3^{-6}j^{-1+2\tau+4\chi+2\rho}\le1$ by \eqref{eq:chi}. Then $C'_1\tilde u\Lambda\le1$ and $C'_1\tilde u^3\le\frac1{10}$ for $j\ge j_0$.
\end{proof}

\begin{corollary}\label{st:I.14}
Let $(P_v)$ be a site family, and let $C'_1$ be the constant of Lemma~\ref{st:I.8} for $C_{\mathrm{ins}}=2C_d$. Fix $c_1\in(0,\frac14]$, depending only on $\rho,c_\star,C_\star$, such that $4\e C'_1c_1\Lambda_1\le\frac1{20}$, where $\Lambda_1=2^{k_0+1}C_\Sigma+1$.
\begin{enumerate}
\item[(i)] For $J=\varnothing$, the weights of Lemma~\ref{st:I.7} satisfy the hypothesis of \textup{(G5)} with $\Theta=\{|t|<j^\tau,\ \|h\|_\infty<j^{-\rho/3}\}$ and, for each fixed $t$ with $|t|\le j^\tau$, with $\Theta=\{\|h\|_\infty<j^{-\rho/3}\}$.
\item[(ii)] For each fixed $t$ with $|t|\le1$, the same holds with $\Theta=\{\|h\|_\infty<c_1\}$, for $J=\varnothing$, and also for insertions satisfying \eqref{eq:zf-insertion} with $C_{\mathrm{ins}}\le2C_d$, with $\Theta=\{\|h\|_\infty<c_1,\ |z_v|<8c_1^3\ (v\in J)\}$.
\end{enumerate}
In all these cases $\Xi_z(h)\ne0$, $\log\Xi_z(h)$ is given by the cluster sum \eqref{eq:zf-cluster}, each term depending on $h,z$ only through the coordinates in its support, and \eqref{eq:zf-clusterbound} holds. The logarithm in \textup{(i)} vanishes at $(t,h)=(0,0)$.
\end{corollary}

\begin{proof}
By Lemma~\ref{st:I.7} the weights depend on $h,z$ only through the coordinates in $B$, and holomorphically. (i) is \eqref{eq:s33}. For (ii) apply Lemma~\ref{st:I.8} with $\mathcal T=\{|t|\le1\}$, $\bar h=c_1$, $\tilde u=2c_1$ and $\Lambda=\Lambda_1$: for $j\ge j_0$, $\sqrt\delta+c_1\le2c_1$ and $j\alpha_R\tilde u^{-6}\le1$, and $\|\Sigma^{\mathcal T}\|_{\infty\to\infty}\le2^{k_0+1}C_\Sigma$ by Lemma~\ref{st:VII.0}(b); the constant $C'_1$, which is nondecreasing in $C_{\mathrm{ins}}$, serves in both cases. Finally $C'_1\tilde u\Lambda_1=2C'_1c_1\Lambda_1\le\frac1{10}$, so the right side of \eqref{eq:zf-maj} is at most $\frac1{10}$. At $t=0$ and $h=0$, $\Sigma=0$ and $R_{uv}=0$; for $|B|\ge2$ every term of \eqref{eq:zf-K}, iterated, carries a factor $Q_{uv}$, a multiple of $\Sigma_{uv}$, or a factor $R_{uv}$, so $w(B)=0$, and $w(\{v\})=g_v(0)=0$. So all the terms of \eqref{eq:zf-cluster} vanish there.
\end{proof}

\begin{theorem}[zero-free disc]\label{thm:zf-disc}
Let $P$ be a measure such that the constant family $P_v=P$ is a site family, and let $m$ be its mean. Then $\Wh_C(t;P)\ne0$ for $|t|\le j^\tau$, and the logarithm of $\Wh_C(t;P)$ which vanishes at $t=0$ is holomorphic for $|t|<j^\tau$ and bounded there by $CN$.
\end{theorem}

\begin{proof}
By Lemma~\ref{st:VII.0}(c), $\|\Sigma m\ind_C\|_\infty\le\frac12j^{-\rho/3}$ for $|t|\le j^\tau$, so $\Xi(\Sigma m\ind_C)\ne0$ and $L_\Xi(t)=\log\Xi(\Sigma m\ind_C)$ is holomorphic in $|t|<j^\tau$, vanishes at $t=0$, and $|L_\Xi|\le N/10$, by Corollary~\ref{st:I.14}(i) and (G5). By \eqref{eq:s30}, $\Wh_C(t;P)=\e^{L(t)}$ with
\[
 L(t)=\frac12\sum_{k\ge1}\frac1k\tr(\Omega V)^k+\frac{m^2}2\ind_C^\T\Sigma\ind_C+L_\Xi(t).
\]
As $|\tr(\Omega V)^k|\le|C|\,\|\Omega V\|^k$ and $\|\Omega V\|\le\frac12$, the first term is at most $N$; the second one is at most $2|C|\,\|\Sigma\|\le N$. So $L$ is holomorphic, $L(0)=0$ and $|L|\le CN$.
\end{proof}

\subsection{Coefficients and small translations}\label{ssec:zf-coeff}
In this subsection we compare two site families, and translations $h$ at $t=1$.

\begin{lemma}[the factor without translation]\label{st:VII.2}
Let $(P_v)$ and $(P'_v)$ be two site families on $C$, with means $m_v,m'_v$, variances $V_v,V'_v$ and functions $U_v,U'_v$, and let $d_v\in[0,1]$ be such that, for a constant $C_5$,
\begin{equation}\label{eq:s35}
 |V_v-V'_v|\le C_5d_v,\qquad\bigl|P_v[\xi^l\partial_w^rU_v(0,\xi)]-P'_v[\xi^l\partial_w^rU'_v(0,\xi)]\bigr|\le C_5d_v
\end{equation}
for $0\le l\le L_0$ and $0\le r\le2L_0+1$.
For $|t|<j^\tau$ let $F(t)=\frac12\sum_{k\ge1}\frac1k\tr(t\Bm_CV)^k+\log\Xi(0)$, where $\log\Xi(0)$ is the logarithm of Corollary~\ref{st:I.14}\textup{(i)}, and let $F'(t)$ be defined in the same way for $(P'_v)$. Then
\begin{equation}\label{eq:Fcompare}
 |F(1)-F'(1)|\le C\Bigl(\frac1j\sum_{v\in C}d_v+N^{-5}\Bigr).
\end{equation}
Moreover, for every site family, at $t=1$ and for every $v\in C$,
\begin{equation}\label{eq:s37}
 \bigl|\partial_{h_v}\log\Xi(h)\big|_{h=0}\bigr|\le\frac Cj .
\end{equation}
The constants depend also on $L_0$ and $C_5$.
\end{lemma}

In \eqref{eq:Fcompare} only the value $h=0$ occurs, so that the conditions on $r_v$ and on $|[N]\setminus C|$ in \eqref{eq:zf-standing} are not used.

\begin{proof}
(i) \emph{Reduction to a fixed order.} The function $F$ is holomorphic for $|t|<j^\tau$, $F(0)=0$ and $|F(t)|\le2N$, by Corollary~\ref{st:I.14} and $|\tr(t\Bm_CV)^k|\le|C|(K_0j^{\tau-\rho})^k$. Cauchy's inequalities give $|[t^k]F|\le2Nj^{-\tau k}$, so
\[
 \Bigl|F(1)-\sum_{k\le L_0}[t^k]F\Bigr|\le4Nj^{-\tau(L_0+1)}\le4j^{201-2000}\le N^{-5},
\]
because $N\le j^{201}$; the same holds for $F'$. Similarly, $G_v(t)=\partial_{h_v}\log\Xi(h)|_{h=0}$ is holomorphic in $|t|<j^\tau$, and $|G_v(t)|\le Nj^{\rho/3}$ by Cauchy's inequality in $h_v$ on circles of radius close to $j^{-\rho/3}$; its Taylor polynomial of order $L_0$ approximates $G_v(1)$ within $N^{-5}$. It therefore suffices to show, for $1\le k\le L_0$,
\begin{equation}\label{eq:zf-coef}
 \bigl|[t^k]F-[t^k]F'\bigr|\le\frac Cj\sum_{v\in C}d_v,\qquad\bigl|[t^k]G_v\bigr|\le\frac Cj .
\end{equation}

(ii) \emph{Formal expansion.} All functions involved are analytic near $t=0$, so their Taylor coefficients are obtained by formal expansion. We use \emph{link variables}: for every unordered pair $\{u,w\}\subset C$ ($u=w$ allowed) a variable $x_{uw}$, standing for $t(\Bm_C)_{uw}$; and for every edge $uw\in G[C]$ and every $l\ge2$ a variable $y^{(l)}_{uw}$, standing for $\kappa_l(t/j)^l$, so that $R_{uw}=\sum_{l\ge2}y^{(l)}_{uw}\xi_u^l\xi_w^l$ ($\kappa_l$ as in the proof of Lemma~\ref{st:VII.0}). The variables $y^{(l)}$ with $l>L_0$ do not contribute to the coefficients of order at most $L_0$ in $t$ and are set to $0$; thus there are finitely many variables, and all the functions below are holomorphic in them near $0$ by (G2), the actual functions of $t$ being obtained by substituting $x_{uw}=t(\Bm_C)_{uw}$ and $y^{(l)}_{uw}=\kappa_l(t/j)^l$. Then $\Sigma_{uw}$ is the sum over the walks $u=w_0,w_1,\dots,w_k=w$ ($k\ge1$) in $C$ of $\prod_{i<k}x_{w_iw_{i+1}}\prod_{0<i<k}V_{w_i}$, and $\frac12\sum_k\frac1k\tr(\Omega V)^k$ is the sum over the closed walks $(w_0,\dots,w_k=w_0)$ of $\frac1{2k}\prod_{i<k}x_{w_iw_{i+1}}\prod_{i=1}^kV_{w_i}$. Let $\varepsilon$ be a further variable and consider $Z=\Xi(\varepsilon\mathbf e_v)$, $\mathbf e_v$ the unit vector at $v$; then $\log\Xi(0)$ is $\log Z$ at $\varepsilon=0$, and $G_v$ is the coefficient of $\varepsilon$ in $\log Z$. Expand $\prod(1+R_{uw})$ in the variables $y$; expand $U_u(w_u+\varepsilon\delta_{uv},\xi_u)$ by Taylor's formula at $w_u=0$; apply Wick's formula \eqref{eq:zf-wick} to the powers of the $w_u$ (which is allowed by (G2)), expand each $\Sigma_{uw}$ into walks, and integrate the $\xi_u$. Then $Z$ is a formal power series in the variables $x,y,\varepsilon$, whose coefficients are finite sums of products of rational constants, of factors $V_w$ (one for each interior visit of a walk at $w$), and of \emph{local factors}
\[
 \phi_u(l,r)=P_u\big[\xi^l\partial_w^rU_u(0,\xi)\big],
\]
one at each vertex $u$, where $l$ is the sum of the orders of the variables $y$ at $u$ and $r$ is the number of ends of walks at $u$, plus the power of $\varepsilon$ if $u=v$.

(iii) \emph{Connected supports.} The \emph{support graph} of a monomial is the multigraph on $C$ with one edge $uw$ for each factor $x_{uw}$ (a loop if $u=w$) and $l$ parallel edges $uw$ for each factor $y^{(l)}_{uw}$. Suppose that all variables are set to $0$ except those carried by two sets $E_1,E_2$ of pairs with disjoint vertex sets $W_1,W_2$, and $\varepsilon$. Then $\Sigma$ is block diagonal (a walk cannot leave $W_i$), and every vertex $u\notin W_1\cup W_2$ carries the factor $P_u[U_u(0,\cdot)]=1$, or $P_v[U_v(\varepsilon,\cdot)]=1+g_v(\varepsilon)=1+O(\varepsilon^3)$ if $u=v$. Hence $Z$ factorises as $Z_1Z_2$ (times $1+O(\varepsilon^3)$), and $\log Z$ restricted to these variables has no monomial containing variables of both $E_1$ and $E_2$, and no monomial linear in $\varepsilon$ unless $v\in W_1\cup W_2$. Since the coefficient of a monomial of $\log Z$ depends only on the restriction of $Z$ to the variables occurring in it, every monomial of $\log Z$ with nonzero coefficient has a connected support graph, which contains $v$ if the monomial is linear in $\varepsilon$. The closed walks of the determinant term have connected support graphs as well.

(iv) \emph{Degrees.} In every monomial of $Z$, and in every closed walk, each vertex of the support graph has degree at least $2$ (loops counted twice, parallel edges with multiplicity), and so does $v$ in the monomials linear in $\varepsilon$. Indeed, an interior visit of a walk contributes $2$ to the degree, and a variable $y^{(l)}$ contributes $l\ge2$ at both ends. A vertex $u$ which is neither visited in the interior of a walk nor an end of a variable $y$ has $l=0$ and local factor $\phi_u(0,r)=P_u[\partial^r_wU_u(0,\cdot)]$; since $\partial_wU_u(0,\xi)=\xi-m_u$ and $\partial^2_wU_u(0,\xi)=(\xi-m_u)^2-V_u$ have integral $0$, the term vanishes unless $r=0$ or $r\ge3$. If $r=0$ and $u$ is not marked by $\varepsilon$, $u$ is not in the support; otherwise $u$ is the end of at least $3$ walks, or, if $u=v$ is marked, of at least $2$. These vanishing identities hold for every site family, so we discard the vanishing terms once and for all. Degrees add when monomials are multiplied, and the coefficient of a monomial of $\log Z$ is a finite combination of products of coefficients of monomials of $Z$ whose product is the given monomial. So every monomial of $F$ or of $G_v$ with nonzero coefficient has a connected support graph in which every vertex has degree at least $2$, and which contains $v$ in the case of $G_v$.

(v) \emph{Summation.} A monomial of order $k$ in $t$ has exactly $k$ edges in its support graph. If $k\le L_0$ and the support graph is connected with all degrees at least $2$, it has $n\le k$ vertices; up to the names of the vertices there are at most $C(L_0)$ such shapes, and the orders $l\le L_0$, $r\le2L_0+1$ occur in the local factors. The coefficient of each monomial is a combination, with at most $C(L_0)$ terms and coefficients bounded by $C(L_0)$, of products of at most $C(L_0)$ factors $V_w$ and local factors; we have $|V_w|\le K_0$, and $|\phi_u(l,r)|\le\int|\xi|^l\,|\partial_w^rU_u(0,\xi)|\,|\dif P_u|\le C(L_0)$, because $\partial_w^rU_u(0,\xi)$ is a polynomial of degree $r$ in $\xi-m_u$ with coefficients bounded in terms of $K_0$, and because of the exponential moments \eqref{eq:s29}. \emph{This is the place where \cite{BD} used that $|\xi|$ is bounded in terms of $a$.} At $t=1$ the variables take the values $|x_{uw}|=|(\Bm_C)_{uw}|\le A_{uw}/j+1/N$ and $|y^{(l)}_{uw}|\le j^{-l}$, the latter only for $uw\in G$. Fix a shape, one of its vertices and a spanning tree of the shape; place the chosen vertex at a given $u\in C$ and sum over the images of the other vertices along the tree, from the root outwards, dropping injectivity. An edge of the tree costs at most $\max_{u'}\sum_w(A_{u'w}/j+1/N)\le2$ if it comes from a variable $x$, and at most $\max_{u'}\sum_wA_{u'w}/j\le1$ if it is one of the parallel edges of a variable $y$; every edge outside the tree costs at most $2/j$. As $k\ge n$, there is at least one edge outside the tree. Hence the sum, over the monomials of order $k\le L_0$ whose support contains a given vertex $u$, of the modulus of the coefficient times the modulus of the value, is at most $C/j$. For $G_v$ take $u=v$: this is the second bound in \eqref{eq:zf-coef}. For $F-F'$, the monomials and the rational constants are the same for the two families, and only the local factors and the factors $V_w$ differ. Telescoping vertex by vertex, $|\prod_i\alpha_i-\prod_i\beta_i|\le\sum_i|\alpha_i-\beta_i|\prod_{i'\ne i}\max(|\alpha_{i'}|,|\beta_{i'}|)$, and at a vertex $u$ the factors of the two families differ by at most $C_5d_u$, by \eqref{eq:s35}. Summing first over the monomials whose support contains $u$ and then over $u$ gives the first bound in \eqref{eq:zf-coef}.
\end{proof}

\begin{lemma}[small translations]\label{st:VII.3}
Let $(P_v)$ be a site family. At $t=1$, for $\|h\|_\infty\le c_1/2$,
\begin{equation}\label{eq:s38}
 \bigl|\log\Xi(h)-\log\Xi(0)\bigr|\le C\Bigl(\frac{\|h\|_1}j+\|h\|_2^2\Bigr).
\end{equation}
\end{lemma}

\begin{proof}
By Corollary~\ref{st:I.14}(ii) with $J=\varnothing$, on $\{\|h\|_\infty<c_1\}$ we have $\log\Xi(h)=\sum_X\Phi_X(h)$, where $\Phi_X$ is the sum of the terms of \eqref{eq:zf-cluster} with support $X$; $\Phi_X$ depends only on $(h_u)_{u\in X}$, and $|\Phi_X|\le|\Phi_X|_{\mathrm{maj}}$, the sum of the corresponding majorants, with $\sum_{X\ni x}|\Phi_X|_{\mathrm{maj}}\e^{2|X|}\le\frac1{10}$ by \eqref{eq:zf-clusterbound}. Let $\|h\|_\infty\le c_1/2$ and $u,w\in C$. Cauchy's inequality on the polydisc of radius $c_1/3$ around $h$ in the coordinates $h_u,h_w$ gives $|\partial_u\partial_w\Phi_X(h)|\le18c_1^{-2}|\Phi_X|_{\mathrm{maj}}$, and $\partial_u\partial_w\Phi_X=0$ unless $u,w\in X$. Hence the Hessian $H(h)$ of $\log\Xi$ satisfies
\[
 \sum_{w}|H_{uw}(h)|\le18c_1^{-2}\sum_{X\ni u}|X|\,|\Phi_X|_{\mathrm{maj}}\le18c_1^{-2}\sum_{X\ni u}\e^{2|X|}|\Phi_X|_{\mathrm{maj}}\le2c_1^{-2}.
\]
Taylor's formula along the segment $[0,h]$, \eqref{eq:s37} and $|h^\T Hh|\le\max_u\sum_w|H_{uw}|\cdot\|h\|_2^2$, valid for symmetric $H$ since $|h_uh_w|\le\frac12(|h_u|^2+|h_w|^2)$, give \eqref{eq:s38}.
\end{proof}

\section{Perturbed site measures}\label{sec:perturbed}

This section contains the two estimates by which the local analysis is extended to unbounded demands. The first one compares, near the saddle point, a product of measures $\Psi_vP$ with the homogeneous product: a small perturbation at a site costs little, and an arbitrary perturbation costs a constant factor. The second one concerns real $x$ away from $0$. We keep the setting of Section~\ref{ss:zf-setting}; $\Sigma$, $\Xi$ are taken at $t=1$, and $K$ is the matrix of \eqref{eq:s32}. Put
\begin{equation}\label{eq:Kprime}
 K'=K+K^2 .
\end{equation}
It is symmetric with nonnegative entries, $\|K'\|\le\|K'\|_{\infty\to\infty}\le C$ and $K'_{uv}\le C/j$, because $(K^2)_{uv}\le\max_wK_{uw}\sum_wK_{wv}$.

\subsection{Near the saddle point}\label{ss:near}

\begin{proposition}\label{prop:compare}
Assume \eqref{eq:zf-standing}, and let $S=[N]\setminus C$. Let $P$ be a complex measure of mass $1$ carried by $\{|\xi|\le j^\chi\}$, with $\int\e^{|\xi|^2/50}|\dif P|\le C_\star$ and with a mean $m$, $|m|\le1$. There are $c_2\in(0,\frac12]$ and $C$, depending only on $\rho$, $\chi$, $L_0$ and $C_\star$, with the following property. Let $C=C_{\mathrm m}\sqcup J$ be a partition, and let $\Psi_v$, $v\in C$, be bounded measurable functions with
\begin{equation}\label{eq:perturb}
 \int|\Psi_v-1|\,\e^{|\xi|^2/50}\,|\dif P|\le d_v\le c_2\quad(v\in C_{\mathrm m}),\qquad \int|\Psi_v|\,\e^{|\xi|^2/50}\,|\dif P|\le A_v\quad(v\in J),
\end{equation}
where $A_v>0$. Put $d_v=0$ for $v\in J$, $d=(d_v)_{v\in C}$ and $\mu_v=P[\Psi_v]$. Then
\begin{multline}\label{eq:compare}
 |\Wh_C(1;\Psi_vP)|\le|\Wh_C(1;P)|\prod_{v\in C_{\mathrm m}}|\mu_v|\prod_{v\in J}(CA_v)\\
 \times\exp\Bigl(C\Bigl[\frac{\|d\|_1+|S|}j+|m|\bigl(|S|+\|d\|_1\bigr)+d^\T K'd\Bigr]+CN^{-5}\Bigr).
\end{multline}
\end{proposition}

\begin{proof}
(i) \emph{A site family.} For $v\in C_{\mathrm m}$, $|\mu_v-1|\le d_v\le\frac12$; put $P_v=\Psi_vP/\mu_v$. For $v\in J$ put $P_v=P$. All the $P_v$ have mass $1$. Let $m_v$ and $V_v$ be their means and variances. For $v\in C_{\mathrm m}$, $m_v-m=\mu_v^{-1}P[(\Psi_v-1)(\xi-m)]$, so $|m_v-m|\le Cd_v$, and $|m_v|\le2$ if $c_2$ is small. Since $|\xi-m_v|^2\le2|\xi|^2+8$, \eqref{eq:s29} holds with $c_\star=\frac1{200}$ and a constant $C_\star'$ which depends only on $C_\star$. So $(P_v)$ and the constant family $P$ are site families with the same constants. The moments $P_v[\xi^k]$, for $k$ bounded, differ from $P[\xi^k]$ by at most $C_kd_v$; as $V_v$ and $P_v[\xi^l\partial_w^rU_v(0,\xi)]$ are polynomials in $m_v$ and in finitely many moments, \eqref{eq:s35} holds for the families $(P_v)$ and $P$.

(ii) \emph{Insertions.} Apply Proposition~\ref{st:I.11} with the family $(P_v)$ and the measures $Q_v=P_v$ for $v\in C_{\mathrm m}$, $Q_v=\Psi_vP$ for $v\in J$. As $\Psi_vP=\mu_vP_v$ on $C_{\mathrm m}$,
\begin{equation}\label{eq:insert}
 \Wh_C(1;\Psi_vP)=\prod_{v\in C_{\mathrm m}}\mu_v\cdot\det(I-\Omega V)^{-1/2}\,\e^{\mathbf m^\T\Sigma\mathbf m/2}\;\Xi(h;Q_v),\qquad h=\Sigma\mathbf m,\quad\mathbf m=(m_v)_{v\in C}.
\end{equation}
For $v\in J$ let $K_v=U_v$ and $\nu_v=\Psi_vP/(2A_v)$. As $m_v=m$ and $|\xi-m|^2\le2|\xi|^2+2$, $\int\e^{c_\star|\xi-m_v|^2}|\dif\nu_v|\le1$. The proof of the first bound in \eqref{eq:zf-derivatives} only uses a bound of this integral and $|V_v|\le K_0$; so \eqref{eq:zf-insertion} holds with $C_{\mathrm{ins}}=C_d$ (and a finite $C_K$). In the notation \eqref{eq:zf-Xiz}, $\Xi_z(h)$ is affine in each $z_v$, its value at $z=0$ is $\Xi(h)$, and the coefficient of $\prod_{v\in J}z_v$ is $\Xi(h;Q_v)\prod_{v\in J}(2A_v)^{-1}$, because at every $v\in J$ the kernel $U_vP_v$ is replaced by $U_v\nu_v$.

Suppose that $\|h\|_\infty<c_1$. By Corollary~\ref{st:I.14}(ii), $\log\Xi_z(h)$ and $\log\Xi(h)$ are cluster sums for $|z_v|<8c_1^3$. The weights $w(B)$ with $B\cap J=\varnothing$ do not involve $z$, so the terms whose support does not meet $J$ are the same in both sums; by \eqref{eq:zf-clusterbound}, applied at each point of $J$, the other terms have total modulus at most $|J|/10$ in each sum. Hence $|\Xi_z(h)|\le|\Xi(h)|\e^{|J|/5}$, and Cauchy's inequality on the polydisc $|z_v|\le4c_1^3$ gives
\begin{equation}\label{eq:insertbound}
 |\Xi(h;Q_v)|\le|\Xi(h)|\prod_{v\in J}\frac{\e^{1/5}}{4c_1^3}\,2A_v .
\end{equation}

(iii) \emph{$h$ is small.} Write $\mathbf m=m\ind_C+\kappa$, where $|\kappa_v|\le Cd_v$. By Lemma~\ref{st:VII.0}(b),(c), $\|h\|_\infty\le\|\Sigma\ind_C\|_\infty+\|\Sigma\|_{\infty\to\infty}Cc_2\le Cj^{-\rho/2}+Cc_2\le\frac{c_1}2$, if $c_2$ is small in terms of $c_1$ and $j\ge j_0$. This fixes $c_2$.

(iv) \emph{Comparison of the two families.} Let $\Sigma_P$, $\Xi_P$, $F_P$ belong to the constant family $P$, and $h_P=m\Sigma_P\ind_C$; by Lemma~\ref{st:VII.0}(c), $\|h_P\|_\infty\le\frac{c_1}2$. By \eqref{eq:insert}, \eqref{eq:insertbound} and \eqref{eq:s30} for $P$,
\begin{multline}\label{eq:fourterms}
 \log\frac{|\Wh_C(1;\Psi_vP)|}{|\Wh_C(1;P)|}\le\sum_{C_{\mathrm m}}\log|\mu_v|+\sum_J\log(CA_v)+|F(1)-F_P(1)|+\tfrac12\bigl|\mathbf m^\T\Sigma\mathbf m-m^2\ind_C^\T\Sigma_P\ind_C\bigr|\\
 +\bigl|\log\Xi(h)-\log\Xi(0)\bigr|+\bigl|\log\Xi_P(h_P)-\log\Xi_P(0)\bigr| ,
\end{multline}
with $F,F_P$ as in Lemma~\ref{st:VII.2}. The third term is at most $C(\|d\|_1/j+N^{-5})$ by that lemma. For the fourth one, Lemma~\ref{st:VII.0} gives $|\ind_C^\T\Sigma\ind_C|\le\|\Sigma\ind_C\|_1\le C|S|$, and the same for $\Sigma_P$; $|\ind_C^\T\Sigma\kappa|\le\|\Sigma\ind_C\|_\infty\|\kappa\|_1\le C\|d\|_1$; and $|\kappa^\T\Sigma\kappa|\le C\,d^\T Kd$. So it is at most $C(|m|^2|S|+|m|\,\|d\|_1+d^\T Kd)$. For the fifth one use Lemma~\ref{st:VII.3}: $\|h\|_1\le|m|\,\|\Sigma\ind_C\|_1+\|\Sigma\|_{1\to1}\|\kappa\|_1\le C(|S|+\|d\|_1)$, and
\[
 \|h\|_2^2\le2|m|^2\|\Sigma\ind_C\|_\infty\|\Sigma\ind_C\|_1+2\|\Sigma\kappa\|_2^2\le C|m|^2|S|+C\,d^\T K^2d .
\]
The last term of \eqref{eq:fourterms} is bounded in the same way, with $d=0$. Since $|m|^2\le|m|$, adding up gives \eqref{eq:compare}.
\end{proof}

We apply this to the tilted measures $\Pm_x$ of Lemma~\ref{lem:tilt}. In the applications the perturbations are measured with respect to $\Pm$ and with the weight $\e^{|\xi|^2/40}$. For $|x|\le x_0\le\frac12$, $|\e^{x\xi}/\psi(x)|\,\e^{|\xi|^2/50}\le2\,\e^{|\xi|/2+|\xi|^2/50}\le C_9\,\e^{|\xi|^2/40}$ with an absolute $C_9\ge1$. Put $c_3=c_2/C_9$. We say that $(C_{\mathrm m},J,d,(A_v))$ are \emph{data} for the functions $(\Psi_v)_{v\in C}$ if $C=C_{\mathrm m}\sqcup J$, $d_v=0$ on $J$, and
\begin{equation}\label{eq:data}
 \int|\Psi_v-1|\,\e^{|\xi|^2/40}|\dif\Pm|\le d_v\le c_3\quad(v\in C_{\mathrm m}),\qquad\int|\Psi_v|\,\e^{|\xi|^2/40}|\dif\Pm|\le A_v\quad(v\in J).
\end{equation}

\begin{corollary}\label{cor:centre}
Assume \eqref{eq:zf-standing}, let $\Pm$ be the reference measure, carried by $\{|\xi|\le j^\chi\}$, and let $(C_{\mathrm m},J,d,(A_v))$ be data for $(\Psi_v)$. For real $x$ with $|x|\le x_0$, with $\mu_v(x)=\Pm_x[\Psi_v]$ and $m(x)$ as in \eqref{eq:mean},
\begin{multline*}
 |\Wc_C(x;\Psi_v\Pm)|\le|\Wc_C(x;\Pm)|\prod_{C_{\mathrm m}}|\mu_v(x)|\prod_J(CA_v)\\
 \times\exp\Bigl(C\Bigl[\frac{\|d\|_1+|S|}j+|m(x)|\bigl(|S|+\|d\|_1\bigr)+d^\T K'd\Bigr]+CN^{-5}\Bigr).
\end{multline*}
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:collective}, $\Wc_C(x;\Psi_v\Pm)=\psi(x)^{|C|}\Wh_C(1;\Psi_v\Pm_x)$, and the same holds with $\Psi_v=1$. Apply Proposition~\ref{prop:compare} to $P=\Pm_x$, with $C_9d_v$ and $C_9A_v$ in the place of $d_v$ and $A_v$. By Lemma~\ref{lem:tilt} its hypotheses hold with absolute constants.
\end{proof}

\subsection{Away from the saddle point}\label{ss:far}

\begin{lemma}\label{lem:far}
There is an absolute constant $C_0^*\ge1$ such that, for all $c_0\in(0,x_0]$ and $C_0\ge C_0^*$, there are $\kappa_0>0$ and $C$, depending only on $c_0$ and $C_0$, with the following property. Let $C\subset[N]$ with $|C|\ge0.9N$ and $\|\Bm_C\|\le j^{-\rho}$, let $\Pm$ be the reference measure, carried by $\{|\xi|\le R_0\}$ with $R_0^4\le j^{1/2}$, let $d_v\in[0,1]$, and let $C=C_{\mathrm m}\sqcup J$ and $(\Psi_v)$ satisfy the two bounds \eqref{eq:data}, without the condition $d_v\le c_3$. Let $x$ be real, and assume one of the following:
\begin{enumerate}
\item[(a)] $c_0\le|x|\le C_0$, $a\ge A(c_0,C_0)$ and, if $\Pm=\LR$, $R\ge A(c_0,C_0)$;
\item[(b)] $|x|\ge C_0$, $\Pm=\LR$ and $R^2\le\sigma^2/2500$.
\end{enumerate}
Then, for $N\ge N_0$,
\begin{equation}\label{eq:far}
 \e^{-Nx^2/2}\,|\Wc_C(x;\Psi_v\Pm)|\le\e^{-\kappa_0N(1+x^2)}\prod_{v\in C_{\mathrm m}}\e^{Cd_v^2}\prod_{v\in J}(CA_v).
\end{equation}
\end{lemma}

\begin{proof}
Since $|C|\le N$, $\e^{-Nx^2/2}\le\prod_{v\in C}\e^{-x^2/2}$. By Lemma~\ref{lem:collective},
\[
 \Wc_C(x;\Psi_v\Pm)=\bigotimes_{v\in C}\Psi_v\Pm\Bigl[\e^{x\sum\xi_v}\,\e^{\xi^\T\Bm_C\xi/2}\prod_{e\in E(G[C])}(1+\gamma_e)\Bigr],\qquad 1+\gamma_{uv}=\Bigl(1+\frac{\xi_u\xi_v}j\Bigr)\e^{-\xi_u\xi_v/j}.
\]
As $R_0^2\le j$, $|\gamma_e|\le\bar\gamma:=CR_0^4/j^2$, and $\bar\gamma\,|E(G[C])|\le CNR_0^4/j\le CNj^{-1/2}$.

Put $\varkappa=j^{-\rho}$, and let $\eta=\eta'+\mathrm i\eta''$, where $\eta',\eta''$ are independent centred real Gaussian vectors on $\R^C$ with covariances $\frac12(2\varkappa I+\Bm_C)$ and $\frac12(2\varkappa I-\Bm_C)$, which are positive semidefinite and of norm at most $\frac32\varkappa$. Then $\E\e^{\eta^\T\zeta}=\e^{\zeta^\T\Bm_C\zeta/2}$ for every $\zeta\in\C^C$. Insert this, exchange the integrations (the supports are bounded), and expand $\prod_e(1+\gamma_e)=\sum_{E'}\prod_{e\in E'}\gamma_e$ over the sets $E'$ of edges. Fix $\eta$ and $E'$. A site $v$ which is not an end of an edge of $E'$ contributes the factor
\[
 \mathsf q_v=\e^{-x^2/2}\,\bigl|\Pm[\Psi_v\,\e^{(x+\eta_v)\xi}]\bigr| ,
\]
and the other sites, at most $2|E'|$ in number, contribute at most $\bar{\mathsf q}_v=\e^{-x^2/2}\int|\Psi_v|\,|\e^{x\xi}|\,\e^{|\eta_v||\xi|}|\dif\Pm|$.

\emph{Case (a).} By Lemma~\ref{lem:site}(f), $\e^{-x^2/2}|\Pm[\e^{x\xi}]|\le\e^{-c_0^2}+\delta\le1-3\kappa$ with $\kappa=\frac14(1-\e^{-c_0^2})$, if $\delta\le\kappa$; this determines $A(c_0,C_0)$. As $\e^{(C_0+|\eta_v|)|\xi|}\le C\e^{|\xi|^2/80}\e^{C|\eta_v|^2}$ (with $C$ depending on $C_0$), for $v\in C_{\mathrm m}$
\[
 \mathsf q_v\le1-3\kappa+\int\e^{C_0|\xi|}\bigl(|\Psi_v-1|\,\e^{|\eta_v||\xi|}+|\e^{\eta_v\xi}-1|\bigr)|\dif\Pm|\le1-3\kappa+Cy_v\,\e^{C|\eta_v|^2},\qquad y_v=d_v+|\eta_v| .
\]
Since $Cy_v\le\kappa+\frac{C^2y_v^2}{4\kappa}$ and $1-2\kappa\ge\frac12$, $\mathsf q_v\le(1-2\kappa)\e^{C'(d_v^2+|\eta_v|^2)}$. For $v\in J$, $\mathsf q_v\le CA_v\e^{C|\eta_v|^2}=(1-2\kappa)\cdot C'A_v\,\e^{C|\eta_v|^2}$. The ends of the edges of $E'$ satisfy the same bounds up to a constant factor, because $\bar{\mathsf q}_v\le C\e^{C|\eta_v|^2}$ on $C_{\mathrm m}$ (as $d_v\le1$) and $\bar{\mathsf q}_v\le CA_v\e^{C|\eta_v|^2}$ on $J$. So the sum over $E'$ is at most
\[
 (1-2\kappa)^{|C|}\prod_{C_{\mathrm m}}\e^{Cd_v^2}\prod_J(CA_v)\cdot\e^{C|\eta|^2}\prod_e(1+C\bar\gamma),
\]
and the last product is at most $\e^{CNj^{-1/2}}$. Finally $\E\e^{C|\eta|^2}\le(1-3C\varkappa)^{-N}\le\e^{C'Nj^{-\rho}}$. As $(1-2\kappa)^{0.9N}\le\e^{-1.8\kappa N}$, the claim holds for $N\ge N_0$ with any $\kappa_0\le\kappa/(1+C_0^2)$.

\emph{Case (b).} By Lemma~\ref{lem:site}(a), $|\e^{x\xi}|=\e^{x\Re\xi}\le\e^{|x||\xi|^2/(2\sigma)}$. If $|x|\le\sigma/50$, the exponent is at most $|\xi|^2/100$. If $|x|>\sigma/50$, it is at most $\frac{|x|R^2}{2\sigma}\le\frac{|x|\sigma}{5000}\le\frac{x^2}{100}$. So in both cases
\[
 \bar{\mathsf q}_v\le\e^{-x^2/2+x^2/100}\int|\Psi_v|\,\e^{|\xi|^2/100+|\eta_v||\xi|}|\dif\Pm|\le CA_v\,\e^{-x^2/3+C|\eta_v|^2},
\]
where we put $A_v=1$ on $C_{\mathrm m}$, and $C$ is absolute. If $C_0^*$ is large enough, $C\e^{-x^2/3}\le\e^{-x^2/4}$ for $|x|\ge C_0\ge C_0^*$. This bound holds at all the sites, ends of edges of $E'$ included. So the sum over $E'$ is at most $\e^{-0.9Nx^2/4}\prod_JA_v\,\e^{C|\eta|^2}\e^{CNj^{-1/2}}$, and we conclude as in case (a), since $x^2\ge1$, decreasing $\kappa_0$ if necessary.
\end{proof}

In regime (III) we take $C_0=C_0^*$, which is determined by case (b); in regime (II) $C_0\ge C_0^*$ is determined by Lemma~\ref{lem:IIfar} below, and only case (a) is used. Then $\kappa_0$ and $A(c_0,C_0)$ are chosen, as announced in Section~\ref{ss:constants}.

\section{The local polynomial and the central integral}\label{sec:poly}

This section follows \BD{Section~8}, where $a$ was bounded and the reference measure was $\Lm$. We have to check that all the constants are absolute, to admit the truncated measure $\LR$, whose mean is not exactly $0$, and to be careful with $m_3$, which is not $\frac2{\sqrt a}+O(\frac1j)$ uniformly in $a$. The lemmas on counts of patterns and trees, which do not involve the measure, are quoted.

Let $\Pm$ be the reference measure of regime (II) or (III), $\psi$, $\Pm_x$, $x_0$ as in Lemma~\ref{lem:tilt}, and $\rho,\tau,L_0,\Jf$ the constants of the regime; $m_k=\Lm[\xi^k]$ and $m_k^\circ=\Pm[\xi^k]$. We use the moments of order at most $2L_0+10$, and $j\ge4L_0+20$. The constants $C$ depend only on the regime, never on $a$. By Lemma~\ref{lem:site}(e) and~\eqref{eq:Rchoice},
\begin{equation}\label{eq:coef-moments}
 1+m_2=-\frac1{j-1},\quad m_3=O(1),\quad m_3^2=\frac4a+O\Bigl(\frac1j\Bigr),\quad m_4=3-\frac6a+O\Bigl(\frac1j\Bigr),
\end{equation}
and $|m_k^\circ-m_k|\le CN^{-100}$.
For $|x|\le2x_0$ put $m_q(x)=\Pm_x[\xi^q]$. These functions are holomorphic on $|x|<2x_0$, real for real $x$, and $|m_q(x)|\le C_q$ by the exponential moments of Lemma~\ref{lem:tilt}.

\subsection{Definition}\label{ssec:coef-poly}
Let $C\subset[N]$ and $|x|\le2x_0$. The function $t\mapsto\Wh_C(t;\Pm_x)$ is entire and equal to $1$ at $t=0$, so $\log\Wh_C(t;\Pm_x)$ is a well-defined power series in $t$; we write $[t^n]$ for the coefficient of $t^n$. Put
\begin{equation}\label{eq:coef-SC}
 \Sp_C(x)=|C|\log\psi(x)+\sum_{n=1}^{L_0}[t^n]\log\Wh_C(t;\Pm_x),\qquad\Sp(x)=\Sp_{[N]}(x),\qquad\Sp_r=\Sp^{(r)}(0).
\end{equation}
Each coefficient $[t^n]\log\Wh_C(t;\Pm_x)$ is a polynomial with real coefficients, depending on $G[C]$, in finitely many moments $m_q(x)$. So $\Sp_C$ is holomorphic on $|x|<2x_0$ and real for real $x$. It is defined for every $G$ and $C$, whatever the norm of $\Bm_C$.

\begin{lemma}\label{st:XVII.2}
Let $C$ satisfy \eqref{eq:zf-standing}. For real $x$ with $|x|\le x_0$, $\Wc_C(x;\Pm)=\e^{\Sp_C(x)}\bigl(1+O(N^{-5})\bigr)$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:tilt}, the constant family $P_v=\Pm_x$ is a site family in the sense of Section~\ref{ss:zf-setting}, with absolute constants. By Theorem~\ref{thm:zf-disc}, $\Wh_C(t;\Pm_x)=\e^{L_x(t)}$ with $L_x$ holomorphic on $|t|<j^\tau$, $L_x(0)=0$ and $|L_x|\le CN$. The Taylor coefficients of $L_x$ are the $[t^n]\log\Wh_C(t;\Pm_x)$, and Cauchy's inequalities give $|[t^n]L_x|\le CNj^{-\tau n}$. Hence
\[
 \Bigl|L_x(1)-\sum_{n=1}^{L_0}[t^n]L_x\Bigr|\le2CNj^{-\tau(L_0+1)}\le2Cj^{201-2000}\le N^{-5}.
\]
By Lemma~\ref{lem:collective}, $\Wc_C(x;\Pm)=\psi(x)^{|C|}\Wh_C(1;\Pm_x)=\e^{\Sp_C(x)+\delta}$ with $|\delta|\le N^{-5}$.
\end{proof}

\subsection{Forms}\label{ssec:coef-forms}
\emph{Functionals.} Let $\mathsf M$ be a linear functional on the polynomials in $\xi$ (of degree at most $j/2$) with $\mathsf M[1]=1$. Two cases occur: $\mathsf M=\Pm$, and $\mathsf M=\Lm$; in the second case, if $p$ is close to $\frac12$, exponential moments do not exist, and the following expansions are formal power series, whose coefficients are polynomials in finitely many moments. $\mathsf M^{\otimes N}$ acts on polynomials in $\xi_1,\dots,\xi_N$.

\emph{Two expansions.} For a formal variable $t$ put
\begin{equation}\label{eq:s41}
 F_t(\xi)=\prod_{i<l}\Big(1+\frac{tA_{il}}j\,\xi_i\xi_l\Big)\prod_{i<l}\e^{-t\xi_i\xi_l/N}\prod_i\e^{-t\xi_i^2/(2N)} .
\end{equation}
Since $(\sum_i\xi_i)^2=2\sum_{i<l}\xi_i\xi_l+\sum_i\xi_i^2$, $\e^{t\xi^\T\Bm_{[N]}\xi/2}\prod_{uv\in G}(1+y_{uv})\e^{-y_{uv}}=F_t(\xi)$. Hence $\Wh_{[N]}(t;\Pm_x)=\Pm_x^{\otimes N}[F_t]$, and
\begin{equation}\label{eq:coef-S}
 \Sp(x)=N\log\psi(x)+\sum_{n=1}^{L_0}[t^n]\log\Pm_x^{\otimes N}[F_t]=\sum_{n=0}^{L_0}[t^n]\log\Pm^{\otimes N}\Big[\e^{x\sum_i\xi_i}F_t\Big].
\end{equation}
To keep track of supports we give each factor of \eqref{eq:s41} its own variable in place of $t$: an \emph{adjacency variable} $\chi^{\rm a}_{il}$ for each edge $il$ of $G$, a \emph{constant variable} $\chi^{\rm c}_{il}$ for each pair $i<l$, and a \emph{loop variable} $\chi^\circ_i$ for each vertex $i$. Let $F(\chi)$ be \eqref{eq:s41} after this substitution, and let $x_1,\dots,x_N$ be \emph{mark variables}. Consider the formal power series
\[
 \Phi(x_1,\dots,x_N;\chi)=\log\mathsf M^{\otimes N}\Big[\e^{\sum_ix_i\xi_i}F(\chi)\Big],\qquad \Phi_x(\chi)=\log\mathsf M_x^{\otimes N}[F(\chi)],\qquad\mathsf M_x[f]=\frac{\mathsf M[\e^{x\xi}f]}{\mathsf M[\e^{x\xi}]};
\]
for $\mathsf M=\Pm$ they converge near the origin, and $\mathsf M_x=\Pm_x$ for $|x|\le2x_0$; for $\mathsf M=\Lm$, $x$ is a formal variable too. We call these expansions the \emph{marked expansion} and the \emph{link expansion}, and write $[M]\Phi$ for the coefficient of a monomial $M$. The link variables of $M$, counted with multiplicity, are its \emph{links} (adjacency links, constant links, loops), and its mark variables are its \emph{marks}. Setting all link variables equal to $t$ and all $x_i$ equal to $x$ in \eqref{eq:coef-S}, and using that the $r$-th derivative at $0$ of $x\mapsto f(x,\dots,x)$ is $r!$ times the sum of the Taylor coefficients of $f$ of total degree $r$, we get
\begin{equation}\label{eq:coef-Sr}
 \Sp_r=r!\sum_M[M]\Phi\qquad\text{and}\qquad \Sp(x)=N\log\psi(x)+\sum_{M'}[M']\Phi_x\qquad(\mathsf M=\Pm),
\end{equation}
where $M$ runs over the monomials with $r$ marks and at most $L_0$ links, and $M'$ over the monomials in the link variables with between $1$ and $L_0$ links. For every functional $\mathsf M$ we \emph{define} $\Sp_r(\mathsf M)=r!\sum_M[M]\Phi$, the sum over the same monomials; so $\Sp_r=\Sp_r(\Pm)$. We have $\Phi(x,\dots,x;\chi)=N\log\mathsf M[\e^{x\xi}]+\Phi_x(\chi)$; comparing coefficients, for every monomial $M'\ne1$ in the link variables and every $r\ge0$,
\begin{equation}\label{eq:coef-rel}
 \frac{\dif^r}{\dif x^r}[M']\Phi_x\Big|_{x=0}=r!\sum_{|\beta|=r}[M'x^\beta]\Phi ,
\end{equation}
where $x^\beta=\prod_ix_i^{\beta_i}$.

\medskip\noindent\emph{Supports and forms.} The \emph{support} of a monomial is the multigraph whose vertices are the vertices touched by its variables ($x_i$ and $\chi^\circ_i$ touch $i$; $\chi^{\rm a}_{il}$ and $\chi^{\rm c}_{il}$ touch $i$ and $l$) and whose links are its links. A \emph{form} is an isomorphism class of a connected pattern in the sense of Section~\ref{ss:patterns}, all of whose loops are constant links, together with a number of marks at each vertex. A monomial with connected support has a form, and for a form $F$ we use the notation $v,e=m+l,u,\iota,z$ of Section~\ref{ss:patterns}; $r$ is its number of marks, and $T_F$, $t_F$ are those of the underlying pattern. The \emph{surplus} of a form or monomial is $2e+r-2v$.

\begin{lemma}\label{lem:coef-forms}
\textup{(a)} In both expansions, only monomials with connected support have a non-zero coefficient.

\textup{(b)} For every form $F$ there is a number $\gamma_F$, a polynomial with rational coefficients depending only on $F$ in the moments of $\mathsf M$ of order at most $2e+r$, such that the monomials of form $F$ satisfy $r!\sum_M[M]\Phi=\gamma_FN^zT_F$. For every form $F$ without marks there is a function $\gamma_F(x)$, a polynomial of the same kind in the moments $m_q(x)$, $q\le2e$, such that $\sum_M[M]\Phi_x=\gamma_F(x)N^zT_F$; it is analytic on $|x|<2x_0$, bounded by $C_F$ on $|x|\le2x_0$, and real for real $x$ (for $\mathsf M=\Pm$). Consequently, with finite sums,
\[
 \Sp_r(\mathsf M)=\sum_{F:\ r\text{ marks},\ e\le L_0}\gamma_FN^zT_F,\qquad \Sp(x)=N\log\psi(x)+\sum_{F:\ \text{no mark},\ 1\le e\le L_0}\gamma_F(x)N^zT_F .
\]
\end{lemma}

\begin{proof}
(a) The coefficient of $M$ does not change if all variables not occurring in $M$ are set to $0$. If the support of $M$ is the union of two non-empty parts $V_1,V_2$ with no common vertex and no link between them, the integrand then becomes the product of a function of $(\xi_v)_{v\in V_1}$ and a function of $(\xi_v)_{v\in V_2}$ (the other vertices carry the constant $1$ and integrate to $1$). The functional $\mathsf M^{\otimes N}$ factorises, so its logarithm is the sum of a series in the variables touching $V_1$ and a series in those touching $V_2$, without mixed monomials.

(b) After setting the other variables to $0$, the coefficient of a monomial $M$ of form $F$ is obtained by expanding $\prod_{v}\e^{x_v\xi_v}$ and the factors of \eqref{eq:s41} attached to the support, integrating vertex by vertex, and taking the logarithm. Each adjacency link carries the weight $1/j$, each constant link $-1/N$, each loop $-1/(2N)$, and the exponentials contribute factorials. Hence $[M]\Phi=j^{-m}N^{-l}\kappa_F$, where $\kappa_F$ depends only on $F$ and is a polynomial with rational coefficients in the moments of $\mathsf M$ of order at most $2e+r$, the total number of powers of $\xi$ carried by $M$. The graph $G$ enters only through the existence of the adjacency variables. The monomials of form $F$ correspond to the injective maps $\phi:V(F)\to[N]$ sending every adjacency link of $F$ onto an edge of $G$, each monomial to $|\mathrm{Aut}(F)|$ maps. Summing gives $\frac{r!\kappa_F}{|\mathrm{Aut}(F)|}j^{-m}N^{-l}\sum_\phi\prod A_{\phi(a)\phi(b)}=\gamma_FN^zT_F$ with $\gamma_F=r!\kappa_F/|\mathrm{Aut}(F)|$, by \eqref{eq:s11a}. The same computation under $\mathsf M_x$ gives $\gamma_F(x)$, with the stated properties by the bounds on $m_q(x)$. A connected support with $e$ links has at most $e+1$ vertices, so there are finitely many forms with at most $L_0$ links and $r$ marks; the formulas for $\Sp_r$ and $\Sp(x)$ follow from \eqref{eq:coef-Sr} and (a).
\end{proof}

\medskip\noindent\emph{Factors.} Let $E(x_1,\dots,x_N;\chi)=\mathsf M^{\otimes N}[\e^{\sum_ix_i\xi_i}F(\chi)]$. Expanding $\log E=\sum_{k\ge1}\frac{(-1)^{k-1}}k(E-1)^k$,
\begin{equation}\label{eq:coef-factors}
 [M]\Phi=\sum_{k\ge1}\frac{(-1)^{k-1}}k\sum_{M=M_1\cdots M_k}\ \prod_{i=1}^k[M_i]E ,
\end{equation}
where the inner sum runs over the ordered factorisations of $M$ into non-constant monomials, the \emph{factors}. For each factor, $[M_i]E$ is a product of weights and factorials times $\prod_v\mathsf M[\xi^{q_v(M_i)}]$, where $q_v(M_i)$ is the number of powers of $\xi_v$ carried by $M_i$: one for each link of $M_i$ with an end at $v$ that is not a loop, two for each loop at $v$, one for each mark at $v$. A vertex $v$ \emph{lies in} $M_i$ if $q_v(M_i)\ge1$, and $f_v$ is the number of factors in which $v$ lies.

\begin{lemma}\label{lem:coef-rules}
Let $\mathsf M[\xi]=0$ (for instance $\mathsf M=\Lm$). Let $M$ be a monomial of the marked expansion with connected support, $v$ vertices, $e$ links and $r$ marks.

\textup{(R1)} In every non-zero term of \eqref{eq:coef-factors}, every vertex of a factor carries at least two powers of $\xi$ in that factor, and $2e+r-2v\ge2\sum_v(f_v-1)\ge0$. In particular $[M]\Phi=0$ if the surplus is negative, and if the surplus is $0$ or $1$, every non-zero term has a single factor $M_1=M$.

\textup{(R2)} If an adjacency variable occurs in $M$ with power at least $2$, then $[M]\Phi=0$ unless the surplus is at least $4$.

\textup{(R3)} If $r\le2$, $e\ge v$ and $[M]\Phi\ne0$, then $u+l\ge v$.
\end{lemma}

\begin{proof}
(R1) A factor with $q_v(M_i)=1$ contains the factor $\mathsf M[\xi]=0$. The $2e+r$ powers of $\xi$ carried by $M$ are distributed among the factors, and a vertex lying in $f_v$ factors uses at least $2f_v$ of them; hence $2e+r\ge2\sum_vf_v$. If the surplus is at most $1$, then $f_v=1$ for every $v$. Several factors would then have pairwise disjoint sets of vertices, and since every link lies in one factor, the support would be disconnected.

(R2) $F(\chi)$ is affine in each adjacency variable, so a factor contains each adjacency variable at most once. If $\chi^{\rm a}_{il}$ occurs at least twice in $M$, it occurs in two factors, both containing $i$ and $l$; thus $f_i,f_l\ge2$ and the surplus is at least $4$ by (R1).

(R3) Merge the repeated occurrences of each adjacency link; the resulting connected multigraph $H'$ on the $v$ vertices has $u+l$ links. If $H'$ contains a cycle (a loop and a double link count as cycles), then $u+l\ge v$. Otherwise $H'$ is a tree, $u+l=v-1<e$, and some adjacency link occurs at least twice in $M$, hence in two distinct factors of a non-zero term. The links of a factor form a subforest of $H'$ (a factor contains each adjacency at most once, and $H'$ has no multiple links). A leaf of the forest of a factor carries one power of $\xi$ from the links of that factor, so by (R1) it carries a mark in that factor; a non-empty forest has at least two leaves. Two factors containing a link therefore use at least four marks, which contradicts $r\le2$.
\end{proof}

For $\mathsf M=\Lm$ and a form with $r\le2$ and $\gamma_F\ne0$, the underlying pattern belongs to the family $\Jf$ of Section~\ref{ss:patterns}: if $e\ge v$ this is (R3), and if $e=v-1$ the support is a tree, its links are distinct, and $u+l+z=v$.

\begin{lemma}[{\BD{Lemma~8.4}}]\label{st:VIII.1}
\textup{(a)} Let $F$ be a connected pattern. For every $j$-regular $G$, $0\le N^zT_F\le Nj^{-(e-v+1)}$. If moreover a vertex $y\in V(F)$ and a set $U\subset[N]$ are given, the part of the sum \eqref{eq:s11a} over the maps $\phi$ with $\phi(y)\in U$, multiplied by $N^z$, is at most $|U|j^{-(e-v+1)}$.

\textup{(b)} If $F$ is admissible without adjacency loop, then $0\le t_F\le2^uj^{-(e+z-v)}$.
\end{lemma}

\begin{lemma}[{\BD{Lemma~8.5}}]\label{lem:coef-trees}
Let $\widetilde\Bm=\Bm_{[N]}+N^{-1}I$, that is, $\widetilde\Bm_{il}=A_{il}/j-1/N$ for $i\ne l$ and $\widetilde\Bm_{ii}=0$. For every tree $T$ with $v\ge2$ vertices, $\bigl|\sum_{\phi}\prod_{yy'\in E(T)}\widetilde\Bm_{\phi(y)\phi(y')}-N^{2-v}\bigr|\le v^22^v\frac Nj$, the sum running over the injective maps $\phi:V(T)\to[N]$.
\end{lemma}

Both are proved by summing along a spanning tree; $a$ does not occur in them. From Lemma~\ref{st:VIII.1}(a) we shall use: \emph{the monomials of form $F$ whose support meets a set $U$ contribute at most $C_F|U|j^{-(e-v+1)}$} (the coefficient $\gamma_F$, or $\gamma_F(x)$, being bounded).

\begin{lemma}\label{lem:transfer}
For $0\le r\le10$, $|\Sp_r-\Sp_r(\Lm)|\le N^{-50}$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:coef-forms}(b), $\Sp_r(\mathsf M)$ is a finite sum, with a number of terms depending on $L_0$, of terms $\gamma_FN^zT_F$, where $0\le N^zT_F\le N$ and $\gamma_F$ is a fixed polynomial in the moments of $\mathsf M$ of order at most $2L_0+10$. The moments of $\Pm$ and $\Lm$ are bounded and differ by at most $CN^{-100}$, by \eqref{eq:coef-moments}.
\end{proof}

\subsection{The coefficients}\label{ssec:coef-values}

\begin{proposition}\label{prop:coef-40}
For every $j$-regular graph $G$ on $[N]$,
\begin{equation}\label{eq:s40}
\begin{aligned}
 \Sp_0&=\frac14+\frac1N\Bigl(-\frac14+\frac2{3a}\Bigr)+O\bigl(\Dev+j^{-2}\bigr), & \Sp_1&=O\bigl(\Dev+j^{-1}\bigr),\\
 \frac{\Sp_2}N&=-1-\frac2{aN}+O\bigl(\Dev+j^{-2}\bigr), & \frac{\Sp_3}N&=m_3+O\bigl(j^{-1}\bigr),\qquad \frac{\Sp_4}N=-\frac6a+O\bigl(j^{-1}\bigr),
\end{aligned}
\end{equation}
where the constants in the $O(\cdot)$ are absolute.
\end{proposition}

By Lemma~\ref{lem:transfer} it suffices to prove the first three formulas for $\Sp_r(\Lm)$. In the proof of these formulas, which occupies the rest of this subsection up to Proposition~\ref{st:VIII.4}, $\mathsf M=\Lm$, and we write $\Sp_r$ for $\Sp_r(\Lm)$.

\begin{proposition}\label{st:VIII.2}
The forms with $r=0$ and $e\ge v+2$ contribute $O(\Dev+j^{-2})$ to $\Sp_0$.
\end{proposition}

\begin{proof}
There are finitely many such forms with at most $L_0$ links. Each has $\gamma_F$ bounded, and its pattern is admissible by (R3), hence belongs to $\Jf$. So $\gamma_FT_F=\gamma_Ft_F+O(|T_F-t_F|)$, and $t_F\le2^uj^{-2}$ by Lemma~\ref{st:VIII.1}(b).
\end{proof}

\medskip\noindent\emph{The substituted model.} Let
\[
 F^{\rm sub}(\chi)=\prod_{i<l}\Big(1+\chi^{\rm a}_{il}\frac{\xi_i\xi_l}N\Big)\e^{-\chi^{\rm c}_{il}\xi_i\xi_l/N}\prod_i\e^{-\chi^\circ_i\xi_i^2/(2N)},
\]
with an adjacency variable on every pair; this is $F(\chi)$ with every $A_{il}/j$ replaced by $1/N$. The \emph{contribution} of a form in this model is defined as in Lemma~\ref{lem:coef-forms}(b), from the marked expansion of $\log\mathsf M^{\otimes N}[\e^{\sum_ix_i\xi_i}F^{\rm sub}(\chi)]$. When the two variables of a pair are merged, the factor of that pair becomes $(1+y)\e^{-y}$, with
\begin{equation}\label{eq:s40b}
 (1+y)\e^{-y}=1-\frac{y^2}2+\frac{y^3}3+O(y^4).
\end{equation}

\begin{lemma}\label{st:XIX.1}
Let $\mathcal F$ be a set of forms with $r\le2$, $v\le e\le L_0$, surplus at most $2$ and $\gamma_F\ne0$. For $F\in\mathcal F$ we have $m=u$ and $N^zt_F=(N)_vN^{-e}(1+\eta_F)$ with $|\eta_F|\le C_F/j$. Consequently
\[
 \sum_{F\in\mathcal F}\gamma_FN^zT_F=\sum_{F\in\mathcal F}\gamma_F(N)_vN^{-e}+O\Big(\Dev+\frac1j\sum_{F\in\mathcal F}|\gamma_F|(N)_vN^{-e}\Big),
\]
and $\sum_{F\in\mathcal F}\gamma_F(N)_vN^{-e}$ is the total contribution of the forms of $\mathcal F$ in the substituted model.
\end{lemma}

\begin{proof}
By (R2), no adjacency link is repeated, so $m=u$; and $z=0$ as $e\ge v$. By \eqref{eq:s11b}, with $\pi/j=1/D$,
\[
 t_F=\frac{(N)_v\pi^u}{j^uN^l}\Big(1-\iota\Big(\frac1j-\frac1D\Big)\Big)=(N)_vN^{-e}\Big(\frac ND\Big)^u\Big(1-\iota\Big(\frac1j-\frac1D\Big)\Big),
\]
and $(N/D)^u=1+O(1/N)$, $\iota\le C_F$. The patterns of $\mathcal F$ lie in $\Jf$ by (R3), so $|T_F-t_F|\le\Dev$; this gives the displayed formula. In the substituted model the coefficient of a monomial of form $F$ is $\kappa_FN^{-m}N^{-l}$, with the same $\kappa_F$ as in the proof of Lemma~\ref{lem:coef-forms}(b), since the local computation is the same with the weight $1/N$ in place of $1/j$. Every injective map $V(F)\to[N]$ now gives a monomial, so the contribution of $F$ is $\gamma_F(N)_vN^{-e}$.
\end{proof}

In the substituted model, (R1) and (R2) hold with the same proofs; so the forms with $r\le2$, $e\ge v$ and surplus at most $2$ that have a non-zero coefficient have no repeated adjacency link, in either model.

\begin{lemma}\label{st:XIX.2}
In $F^{\rm sub}$ set $\chi^{\rm a}_{il}=\chi^{\rm c}_{il}=\chi_{il}$ for every pair; then, with $y_{il}=\xi_i\xi_l/N$,
\[
 F^{\rm sub}=\prod_{i<l}(1+\chi_{il}y_{il})\e^{-\chi_{il}y_{il}}\prod_i\e^{-\chi^\circ_i\xi_i^2/(2N)} .
\]
For every functional $\mathsf M$, every monomial in which some $\chi_{il}$ occurs with power exactly $1$ has coefficient $0$ in $\log\mathsf M^{\otimes N}[F^{\rm sub}]$. Hence a monomial with non-zero coefficient and connected support on $v$ vertices has at least $2(v-1)$ pair links. The monomials with $e=v$ and non-zero coefficient are the $\chi^\circ_i$ and the $\chi_{il}^2$. Those with $e=v+1$ are the $(\chi^\circ_i)^2$, $\chi_{il}^3$, $\chi_{il}^2\chi^\circ_i$ and $\chi_{ic}^2\chi_{cl}^2$ \textup{(}$i,c,l$ distinct\textup{)}.
\end{lemma}

\begin{proof}
$\partial_\chi[(1+\chi y)\e^{-\chi y}]=-\chi y^2\e^{-\chi y}$ vanishes at $\chi=0$, identically in the other variables. So $\partial_{\chi_{il}}\mathsf M^{\otimes N}[F^{\rm sub}]$ and $\partial_{\chi_{il}}\log\mathsf M^{\otimes N}[F^{\rm sub}]$ vanish at $\chi_{il}=0$ identically in the other variables, which is the first claim. A connected support on $v$ vertices contains at least $v-1$ pairs, each with power at least $2$. If $e=v$, then $2(v-1)\le v$, so $v\le2$. If $e=v+1$, then $v\le3$: for $v=1$ only $(\chi^\circ_i)^2$; for $v=2$, $\chi_{il}^3$ or $\chi_{il}^2\chi^\circ_i$; for $v=3$, two pairs with power $2$ sharing a vertex (a triangle would need $6$ links).
\end{proof}

Merging $\chi^{\rm a}_{il}$ and $\chi^{\rm c}_{il}$ adds up the coefficients of monomials with the same vertices, the same number of links and the same marks. So by Lemma~\ref{st:XIX.1}, the total contribution of a family of surplus-$2$ forms in the original model is, up to the error of Lemma~\ref{st:XIX.1}, the sum of the coefficients of the corresponding monomials of Lemma~\ref{st:XIX.2}.

\medskip\noindent\emph{Local values.} Write $\E$ for $\Lm^{\otimes N}$. The coefficients of $\log\E[F^{\rm sub}]$, computed from \eqref{eq:s40b} and $\log(1+X)=X-X^2/2+\dots$, are:
\begin{equation}\label{eq:coef-local}
\begin{aligned}
 &(\chi^\circ_i)^2:\ \frac{m_4}{8N^2}-\frac12\Big(\frac{m_2}{2N}\Big)^2=\frac{m_4-m_2^2}{8N^2},\qquad
 \chi_{il}^3:\ \frac13\E[y_{il}^3]=\frac{m_3^2}{3N^3},\\
 &\chi_{il}^2\chi^\circ_i:\ \E\Big[\frac{y_{il}^2}2\cdot\frac{\xi_i^2}{2N}\Big]-\E\Big[\frac{y_{il}^2}2\Big]\E\Big[\frac{\xi_i^2}{2N}\Big]=\frac{m_2(m_4-m_2^2)}{4N^3},\\
 &\chi_{ic}^2\chi_{cl}^2:\ \frac14\big(\E[y_{ic}^2y_{cl}^2]-\E[y_{ic}^2]\E[y_{cl}^2]\big)=\frac{m_2^2(m_4-m_2^2)}{4N^4}.
\end{aligned}
\end{equation}
For the last two, $\log\E[F^{\rm sub}]$ restricted to the variables of the support is $\log(1+X)$, where $X$ has no term of degree $1$ in any pair variable $\chi_{il}$; the coefficient of $\chi^2\chi'$ (or $\chi^2\chi'^2$) is the coefficient in $X$ minus the product of the coefficients of $\chi^2$ and $\chi'$ (or $\chi'^2$). Under the formal tilt $\Lm_x$, with second moment $m_2(x)$, the same computation gives the coefficients $-m_2(x)/(2N)$ of $\chi^\circ_i$ and $-m_2(x)^2/(2N^2)$ of $\chi_{il}^2$.

\begin{proposition}\label{st:XIX.3}
$\Sp_0(\Lm)=\frac14+\frac1N\bigl(-\frac14+\frac2{3a}\bigr)+O(\Dev+j^{-2})$.
\end{proposition}

\begin{proof}
Here $r=0$. The term without link is $N\log\Lm[1]=0$, and forms with $e\le v-1$ vanish by (R1).

\emph{Forms with $e=v$} (surplus $0$). By (R1) each non-zero term has a single factor in which every vertex carries exactly two powers, so the support is a connected $2$-regular multigraph: a loop, a double link, or a cycle of length $d\ge3$. We compute exactly in the original model. A loop gives $N\cdot\Lm[-\xi^2/(2N)]=-m_2/2$. On a pair $\{i,l\}$, the monomials $\chi^{\rm a}_{il}\chi^{\rm c}_{il}$ and $(\chi^{\rm c}_{il})^2$ have the coefficients $-\frac{A_{il}}{jN}m_2^2$ and $\frac1{2N^2}m_2^2$; there is no $(\chi^{\rm a}_{il})^2$ by (R2). Since $\sum_{i<l}A_{il}=Nj/2$, the double links give
\[
 m_2^2\sum_{i<l}\Big(\frac1{2N^2}-\frac{A_{il}}{jN}\Big)=m_2^2\Big(\frac{N-1}{4N}-\frac12\Big)=m_2^2\Big(-\frac14-\frac1{4N}\Big).
\]
A cycle of length $d\ge3$ is a monomial in which every variable has power $1$; its coefficient is the product of the link weights times $m_2^d$. Each cycle corresponds to $2d$ injective sequences $(i_1,\dots,i_d)$, and summing over the two types of each link gives the weight $\widetilde\Bm_{il}$ of Lemma~\ref{lem:coef-trees}. The cycles of length $d$ therefore contribute
\[
 \frac{m_2^d}{2d}\sum_{(i_1,\dots,i_d)}\prod_{k=1}^d\widetilde\Bm_{i_ki_{k+1}}=\frac{m_2^d}{2d}\sum_{\mathbf x\in\{0,1\}^d}\Big(\prod_{k=1}^d(-1)^{1-x_k}\Big)T_{F_{\mathbf x}}\qquad(i_{d+1}=i_1),
\]
where $F_{\mathbf x}$ is the $d$-cycle whose $k$-th link is an adjacency link if $x_k=1$ and a constant link if $x_k=0$. These patterns are admissible ($u+l=d=v$). Replacing each $T_{F_{\mathbf x}}$ by $t_{F_{\mathbf x}}$ costs $O(\Dev)$. By \eqref{eq:s11b}, with $|\mathbf x|=u$,
\[
 t_{F_{\mathbf x}}=\frac{(N)_d}{N^d}\Big(1+\frac1D\Big)^{|\mathbf x|}\Big(1-\iota(\mathbf x)\Big(\frac1j-\frac1D\Big)\Big),\qquad \iota(\mathbf x)=\sum_{k=1}^dx_kx_{k+1}\quad(x_{d+1}=x_1),
\]
because two adjacency links of a cycle of length $d\ge3$ share a vertex exactly when they are consecutive. On $\{0,1\}^d$, $(1+\frac1D)^{|\mathbf x|}=\sum_{k=0}^d e_k(\mathbf x)D^{-k}$ with $e_k$ the elementary symmetric polynomials, so $t_{F_{\mathbf x}}$ is a polynomial in $\mathbf x$; reducing with $x_k^2=x_k$, it is multilinear. The alternating sum $\sum_{\mathbf x}\prod_k(-1)^{1-x_k}P(\mathbf x)$ kills every multilinear monomial that misses some $x_k$ (sum over $x_k$ first) and equals the coefficient of $x_1\cdots x_d$. This coefficient comes from $e_dD^{-d}$ and from the products $e_k(\mathbf x)x_kx_{k+1}$ with $k\ge d-2$:
\begin{equation}\label{eq:coef-altsum}
 \frac{(N)_d}{N^d}\Big[D^{-d}-d\Big(\frac1j-\frac1D\Big)\big(D^{-(d-2)}+2D^{-(d-1)}+D^{-d}\big)\Big]=O\Big(\frac1{Nj}\Big)\qquad(d\ge3).
\end{equation}
As $d\le L_0$, the cycles contribute $O(\Dev+1/(Nj))=O(\Dev+j^{-2})$. With $m_2=-1-\eps$, $\eps=\frac1{j-1}$,
\[
 -\frac{m_2}2-\frac{m_2^2}4=\frac{(1+\eps)(1-\eps)}4=\frac14-\frac{\eps^2}4,\qquad -\frac{m_2^2}{4N}=-\frac1{4N}+O\Big(\frac1{jN}\Big).
\]
So the forms with $e=v$ give $\frac14-\frac1{4N}+O(\Dev+j^{-2})$: the terms of order $1/j$ of the loop and of the double links cancel exactly.

\emph{Forms with $e=v+1$} (surplus $2$). By Lemma~\ref{st:XIX.1} (with $(N)_vN^{-e}\le1/N$), their total is that of the substituted model up to $O(\Dev+1/(jN))$. By Lemma~\ref{st:XIX.2} and \eqref{eq:coef-local}, counting the supports ($N$ loops; $\binom N2$ pairs; $N(N-1)$ ordered pairs (vertex of the loop, other vertex); $N\binom{N-1}2$ choices of a centre and an unordered pair), this total is
\begin{align*}
 &\frac{N(m_4-m_2^2)}{8N^2}+\binom N2\frac{m_3^2}{3N^3}+N(N-1)\frac{m_2(m_4-m_2^2)}{4N^3}+N\binom{N-1}2\frac{m_2^2(m_4-m_2^2)}{4N^4}\\
 &\qquad=\frac1N\Big[\frac{(1+m_2)^2}8(m_4-m_2^2)+\frac{m_3^2}6\Big]+O\Big(\frac1{N^2}\Big).
\end{align*}
By \eqref{eq:coef-moments}, $(1+m_2)^2=O(j^{-2})$, $m_4-m_2^2=O(1)$ and $m_3^2=\frac4a+O(\frac1j)$, so this is $\frac1N\big(\frac2{3a}+O(\frac1j)\big)$.

\emph{Forms with $e\ge v+2$}: $O(\Dev+j^{-2})$ by Proposition~\ref{st:VIII.2}. Adding up, and using $\frac1{jN}+\frac1{N^2}\le\frac2{j^2}$, gives the claim.
\end{proof}

\begin{proposition}\label{st:VIII.3}
$\Sp_1(\Lm)=O(\Dev+j^{-1})$.
\end{proposition}

\begin{proof}
The term without link is $N\Lm[\xi]=0$. For $r=1$ the surplus $2e+1-2v$ is non-negative only if $e\ge v$.

\emph{Forms with $e\ge v+1$.} Their patterns lie in $\Jf$ by (R3), so $\gamma_FT_F=\gamma_Ft_F+O(\Dev)$, and $t_F\le2^uj^{-1}$ by Lemma~\ref{st:VIII.1}(b).

\emph{Forms with $e=v$} (surplus $1$). By (R1) and (R2) there is a single factor and no repeated adjacency link; one vertex carries three powers of $\xi$ and every other vertex two (the marked vertex in case (A) below, the vertex where the path meets the cycle in case (B)). In the support (a loop counting $2$ in the degree) the degrees add up to $2v$. Either (A) the support is a cycle (loop, double link or cycle of length $d\ge3$) with the mark at one of its vertices; or (B) it is a \emph{tadpole}: a cycle with a pendant path of length at least $1$, whose end vertex $v_0$ (a leaf) carries the mark.

\emph{Case (A), $d\ge3$.} As in the proof of Proposition~\ref{st:XIX.3} (each marked cycle now corresponds to two injective sequences starting at the marked vertex), the contribution is
\[
 \frac{m_3m_2^{d-1}}2\sum_{\mathbf x\in\{0,1\}^d}\Big(\prod_{k=1}^d(-1)^{1-x_k}\Big)T_{F_{\mathbf x}}=O\Big(\Dev+\frac1{Nj}\Big)
\]
by \eqref{eq:coef-altsum}.

\emph{Case (A), $d\le2$.} A loop with a mark at its vertex has the coefficient $-m_3/(2N)$, so the loops give $-m_3/2$. A double link on $\{i,l\}$ with a mark at $i$ has the coefficient $m_2m_3\big(\frac1{2N^2}-\frac{A_{il}}{jN}\big)$; summing over the pairs and the two possible marked ends gives $2m_2m_3\big(-\frac14-\frac1{4N}\big)$. The total is
\[
 -\frac{m_3}2(1+m_2)-\frac{m_2m_3}{2N}=\frac{m_3}{2(j-1)}+O\Big(\frac1N\Big)=O\Big(\frac1j\Big),
\]
since $1+m_2=-\frac1{j-1}$ and $m_3=O(1)$.

\emph{Case (B).} A tadpole monomial is determined by the monomial $M'$ obtained by deleting the leaf $v_0$, its mark and its link, together with the neighbour $v_1\in V(M')$ of $v_0$, the vertex $v_0\notin V(M')$ and the type of the deleted link. Its coefficient is $c(M',v_1)\,m_2\,w$, where $w\in\{A_{v_1v_0}/j,\,-1/N\}$ is the weight of the deleted link, $m_2=\Lm[\xi_{v_0}^2]$ comes from the leaf, and $c(M',v_1)$, the coefficient of $M'$ with one extra power of $\xi$ at $v_1$, does not depend on $v_0$ or on the type. Summing over the types and over $v_0\notin V(M')$ gives, as $\widetilde\Bm\ind=N^{-1}\ind$,
\[
 c(M',v_1)\,m_2\sum_{v_0\notin V(M')}\widetilde\Bm_{v_1v_0}=c(M',v_1)\,m_2\Big(\frac1N-\sum_{y\in V(M')\setminus\{v_1\}}\widetilde\Bm_{v_1y}\Big).
\]
We sum over the finitely many shapes of $(M',v_1)$ and over their placements. The support of $M'$ is connected and unicyclic, with $e'=v'$. By Lemma~\ref{st:VIII.1}(a) the term $\frac1N$ gives $\frac{|m_2|}N\cdot C\,Nj^{-1}=O(1/j)$. For the second term fix a shape and a vertex $y\neq v_1$ of it. Summing $c(M',v_1)\widetilde\Bm_{v_1y}$ over the placements gives a bounded multiple of $T_{F''_{\rm a}}-T_{F''_{\rm c}}$, where $F''_{\rm a}$ (resp.\ $F''_{\rm c}$) is the pattern of $M'$ with an adjacency (resp.\ constant) link added between $v_1$ and $y$. These patterns have $v''=v'$ vertices and $e''=v'+1\le L_0$ links. The pattern of $M'$ has no repeated adjacency link (if $c(M',v_1)\ne0$, the tadpole has a nonzero coefficient and (R2) applies to it; otherwise the term vanishes), so $u'+l'=e'=v'$; the added link either adds a new adjacency pair or a constant link, or repeats an adjacency pair, so $u''+l''\ge v''$ in all cases. Thus $F''_{\rm a},F''_{\rm c}\in\Jf$, and $T_{F''}=t_{F''}+O(\Dev)=O(\Dev+1/j)$ by Lemma~\ref{st:VIII.1}(b) (here $e''+z''-v''=1$). Hence case (B) contributes $O(\Dev+1/j)$, and the proposition follows.
\end{proof}

\begin{proposition}\label{st:XIX.4}
$\frac1N\Sp_2(\Lm)=-1-\frac2{aN}+O(\Dev+j^{-2})$.
\end{proposition}

\begin{proof}
Here $r=2$ and the surplus is $2e+2-2v$.

\emph{Trees} ($e=v-1$, surplus $0$). By (R1) there is a single factor in which each vertex carries exactly two powers; a leaf carries one power from its link, hence a mark. So the support is a single vertex with two marks, or a path of length $d\ge1$ with one mark at each end. The vertices give $Nm_2$, twice the coefficient of $x^2$ in $N\log\Lm[\e^{x\xi}]$. A path $(i_0,\dots,i_d)$ marked at both ends is a monomial with all powers $1$ and coefficient $m_2^{d+1}$ times the link weights; the factor $2!$ in \eqref{eq:coef-Sr} and the two orientations of each path combine into a sum over injective sequences. Summing over the types of the links, the paths of length $d$ contribute $m_2^{d+1}\sum_{(i_0,\dots,i_d)}\prod_{k=1}^d\widetilde\Bm_{i_{k-1}i_k}$ to $\Sp_2$. For $d=1$, $\sum_{i\ne l}\widetilde\Bm_{il}=N\cdot\frac1N=1$. For $d=2$, using $\sum_l\widetilde\Bm_{il}=\frac1N$ and $\sum_{l}\widetilde\Bm_{il}^2=\frac1j-\frac2N+\frac{N-1}{N^2}$,
\[
 \frac1N\sum_{(i_0,i_1,i_2)}\widetilde\Bm_{i_0i_1}\widetilde\Bm_{i_1i_2}=\frac1{N^2}-\Big(\frac1j-\frac2N+\frac{N-1}{N^2}\Big)=-\frac1j+\frac1N+\frac2{N^2},
\]
exactly. For $3\le d\le L_0$, $\frac1N\sum_{(i_0,\dots,i_d)}\prod_k\widetilde\Bm_{i_{k-1}i_k}=\sum_{\mathbf x\in\{0,1\}^d}\prod_k(-1)^{1-x_k}\,T_{F_{\mathbf x}}$, where $F_{\mathbf x}$ is now the typed path ($z=1$, $u+l+z=v$, admissible). By \eqref{eq:s11b}, $t_{F_{\mathbf x}}=\frac{(N)_{d+1}}{N^{d+1}}(1+\frac1D)^{|\mathbf x|}\big(1-\iota(\mathbf x)(\frac1j-\frac1D)\big)$ with $\iota(\mathbf x)=\sum_{k<d}x_kx_{k+1}$. The alternating sum is computed as in \eqref{eq:coef-altsum}, with $d-1$ in place of $d$ in front of the bracket, and is $O(1/(Nj))$; so these paths contribute $O(\Dev+1/(Nj))$ to $\Sp_2/N$. With $m_2=-1-\eps$, $\eps=\frac1{j-1}$, the trees give to $\Sp_2/N$
\[
 m_2+\frac{m_2^2}N+m_2^3\Big(-\frac1j+\frac1N+\frac2{N^2}\Big)+O\Big(\Dev+\frac1{Nj}\Big)
 =-1-\eps+\frac1j+O\Big(\Dev+\frac1{j^2}\Big)=-1+O\big(\Dev+j^{-2}\big),
\]
using $\frac{m_2^2(1+m_2)}N=O(\frac1{jN})$, $-\frac{m_2^3}j=\frac1j+O(\frac1{j^2})$ and $\eps-\frac1j=\frac1{j(j-1)}$.

\emph{Forms with $e=v$} (surplus $2$). By Lemma~\ref{st:XIX.1} (with $(N)_vN^{-e}\le1$), their total in $\Sp_2$ is that of the substituted model up to $O(\Dev+1/j)$. By \eqref{eq:coef-rel} applied in the substituted model, this total is the second derivative at $x=0$ of the sum of the coefficients of the monomials with $e=v$ of $\log\Lm_x^{\otimes N}[F^{\rm sub}]$, $\Lm_x$ being the formal tilt; marks do not change $v$ or $e$. By Lemma~\ref{st:XIX.2} and the local values under $\Lm_x$, this sum is
\[
 N\Big(-\frac{m_2(x)}{2N}\Big)+\binom N2\Big(-\frac{m_2(x)^2}{2N^2}\Big)=-\frac{m_2(x)}2-\frac{N-1}{4N}\,m_2(x)^2 .
\]
With the formal series $\ell=\log\Lm[\e^{x\xi}]$ we have $m_2(x)=\ell''+\ell'^2$, and since $\ell'(0)=0$: $m_2(0)=m_2$, $m_2'(0)=\ell'''(0)=m_3$, $m_2''(0)=\ell''''(0)+2\ell''(0)^2=(m_4-3m_2^2)+2m_2^2=m_4-m_2^2$. The second derivative at $0$ is therefore
\[
 -\frac{m_4-m_2^2}2-\frac{N-1}{2N}\big(m_3^2+m_2(m_4-m_2^2)\big)=-\frac{(1+m_2)(m_4-m_2^2)}2-\frac{m_3^2}2+O\Big(\frac1N\Big)=-\frac2a+O\Big(\frac1j\Big),
\]
by \eqref{eq:coef-moments}. After division by $N$ these forms give $-\frac2{aN}+O(\Dev+j^{-2})$.

\emph{Forms with $e\ge v+1$}: by Lemma~\ref{st:VIII.1}(a) each is $O(Nj^{-2})$, hence $O(j^{-2})$ in $\Sp_2/N$.
\end{proof}

\begin{proposition}\label{st:VIII.4}
For the reference measure $\Pm$, $\frac{\Sp_3}N=m_3+O(j^{-1})$ and $\frac{\Sp_4}N=m_4-3m_2^2+O(j^{-1})=-\frac6a+O(j^{-1})$.
\end{proposition}

\begin{proof}
We use the link expansion for $\mathsf M=\Pm$: by Lemma~\ref{lem:coef-forms}(b), $\Sp^{(r)}(0)=N(\log\psi)^{(r)}(0)+\sum_F\gamma_F^{(r)}(0)N^zT_F$, the sum over the forms without marks with $1\le e\le L_0$. Each $\gamma_F$ is holomorphic and bounded on $|x|<2x_0$, so $|\gamma_F^{(r)}(0)|\le C_F$ by Cauchy's inequalities. The forms with $e\ge v$ contribute $O(N/j)$ by Lemma~\ref{st:VIII.1}(a). Let now the support be a tree $T$ with $v\ge2$ vertices. Each link variable occurs with power $1$; the coefficient of such a monomial in $\Phi_x$ is the joint cumulant, under $\Pm_x^{\otimes N}$, of the terms linear in the variables, $w_k\xi_{y_k}\xi_{y'_k}$ with $w_k\in\{A_{y_ky'_k}/j,-1/N\}$, that is, $\prod_kw_k\cdot\cum_x(T)$, where $\cum_x(T)$ is the joint cumulant of the products $\xi_{y_k}\xi_{y'_k}$ along the links of $T$ and depends only on the shape of $T$ and on the moments of $\Pm_x$. Summing over the types of the links replaces $w_k$ by $\widetilde\Bm_{y_ky'_k}$, and summing over the placements gives $\frac{\cum_x(T)}{|\mathrm{Aut}(T)|}\sum_\phi\prod_{yy'\in E(T)}\widetilde\Bm_{\phi(y)\phi(y')}$, where the sum is $O(1+N/j)$ by Lemma~\ref{lem:coef-trees}. The $r$-th derivative of $\cum_x(T)$ at $0$ is bounded, so the trees contribute $O(N/j)$. Finally $(\log\psi)^{(r)}(0)$ is the $r$-th cumulant of $\Pm$, which is $m_3+O(N^{-100})$ for $r=3$ and $m_4-3m_2^2+O(N^{-100})$ for $r=4$. Conclude with \eqref{eq:coef-moments} and $m_2^2=1+O(1/j)$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:coef-40}]
Combine Lemma~\ref{lem:transfer} with Propositions~\ref{st:XIX.3}, \ref{st:VIII.3} and~\ref{st:XIX.4}, and Proposition~\ref{st:VIII.4}.
\end{proof}

\subsection{Removing vertices, and general bounds}\label{ssec:coef-bounds}
From now on $\Sp$, $\Sp_C$ and $\Sp_r$ are again those of the reference measure $\Pm$, as in \eqref{eq:coef-SC}.

\begin{proposition}\label{st:VIII.5}
For every $C\subset[N]$ and every complex $x$ with $|x|\le x_0$,
\begin{equation}\label{eq:s42}
 |\Sp_C(x)-\Sp(x)|\le C\,\bigl|[N]\setminus C\bigr|\,\bigl(j^{-1}+|x|^2\bigr).
\end{equation}
\end{proposition}

\begin{proof}
Let $n=|[N]\setminus C|$; if $n=0$ there is nothing to prove. Setting to $0$ the variables that touch $[N]\setminus C$ turns $F(\chi)$ into the integrand of $\Wh_C(\,\cdot\,;\Pm_x)$ written with the same variables, and the vertices outside $C$ integrate to $1$. So a monomial whose support lies in $C$ has the same coefficient in $\log\Wh_C$ and in $\Phi_x$, and $f=\Sp_C-\Sp$ equals $-n\log\psi(x)$ minus the sum of the coefficients in $\Phi_x$ of the monomials with $1\le e\le L_0$ whose support meets $[N]\setminus C$. On $|x|\le2x_0$, $|\log\psi|\le1$, and by the remark after Lemma~\ref{lem:coef-trees} each form contributes at most $C_Fn$, since $e\ge v-1$; so $|f|\le C_2n$ there.

Now let $r\in\{0,1\}$. By \eqref{eq:coef-rel}, $f^{(r)}(0)$ is $-n(\log\psi)^{(r)}(0)$ minus $r!$ times the sum of the coefficients, in the marked expansion for $\mathsf M=\Pm$, of the monomials with $r$ marks, $1\le e\le L_0$ links and support meeting $[N]\setminus C$. Here $\log\psi(0)=0$ and $(\log\psi)'(0)=m_1^\circ=O(N^{-100})$. \emph{If the mean of $\Pm$ were $0$,} (R1) would show that only forms with $e\ge v$ contribute, hence at most $Cn/j$. In regime (III) the mean is not exactly $0$, and we argue as in Lemma~\ref{lem:transfer}: replacing the moments of $\Pm$ by those of $\Lm$ changes each coefficient $\gamma_F$ by at most $C_FN^{-100}$, and for a form with $e=v-1$ and $r\le1$ the coefficient computed with $\Lm$ is $0$ by (R1). So these forms contribute at most $Cn N^{-100}$. Altogether $|f(0)|+|f'(0)|\le Cn/j$. By Cauchy's inequalities on discs of radius $x_0$, $|f''|\le2C_2n/x_0^2$ on $|x|\le x_0$, and Taylor's formula gives \eqref{eq:s42}.
\end{proof}

\begin{lemma}\label{st:XVI.1}
For every $j$-regular $G$: $|\Sp(x)|\le CN$ for $|x|\le2x_0$; $|\Sp(0)|+|\Sp'(0)|\le CN/j$; and $\Sp''(0)=-N+O(N/j)$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:coef-forms}(b), $\Sp(x)=N\log\psi(x)+\sum_F\gamma_F(x)N^zT_F$ is a finite sum, with $|\log\psi|\le1$, $|\gamma_F(x)|\le C_F$ and $N^zT_F\le N$. By Lemma~\ref{lem:transfer} the other claims may be proved for $\Sp_r(\Lm)$. The forms contributing to $\Sp_0(\Lm)$ and $\Sp_1(\Lm)$ have $e\ge v$ by (R1), hence contribute $O(N/j)$, and the terms without link are $0$. For $\Sp_2(\Lm)$, the term without link is $Nm_2=-N-\frac N{j-1}$, and the forms with $e\ge v$ contribute $O(N/j)$. The forms with $e=v-1$ are, by (R1), the paths marked at both ends, and contribute $m_2^{d+1}\sum_\phi\prod_{k=1}^d\widetilde\Bm_{\phi(k-1)\phi(k)}$ for each length $1\le d\le L_0$, as in the proof of Proposition~\ref{st:XIX.4}; this is $O(1+N/j)$ by Lemma~\ref{lem:coef-trees}.
\end{proof}

\subsection{The central integral}\label{ssec:coef-central}
Let
\begin{equation}\label{eq:I0}
 \varphi(x)=-\frac{Nx^2}2+\Sp(x),\qquad I_0=\sqrt{\frac N{2\pi}}\int_{-c_0}^{c_0}\e^{\varphi(x)}\dif x .
\end{equation}
Both are real for real $x$, and $I_0>0$; $G$ is any $j$-regular graph on $[N]$.

\begin{lemma}\label{lem:central}
There is $c_0\in(0,x_0]$, depending only on the regime, such that for $N\ge N_0$ and every $j$-regular $G$:
\begin{enumerate}
\item[(a)] $-3N\le\varphi''(x)\le-N$ for $|x|\le c_0$;
\item[(b)] $\varphi$ has a unique maximum on $[-c_0,c_0]$, at a point $x^*$ with $|x^*|\le C/j$, and $I_0\ge c'\e^{\varphi(x^*)}$ with an absolute $c'>0$;
\item[(c)] $I_0\ge\exp(-C(N/j+1))$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By Lemma~\ref{st:XVI.1} and Cauchy's inequalities, $|\Sp^{(3)}|\le CN$ on $|x|\le x_0$, so $\varphi''(x)=-2N+O(N/j+N|x|)$. (b) As $|\varphi'(0)|=|\Sp_1|\le CN/j$ and $\varphi''\le-N$, $\varphi'$ vanishes at a unique point $x^*$, with $|x^*|\le C/j$. Since $\varphi''\ge-3N$, $\varphi(x)\ge\varphi(x^*)-\frac32N(x-x^*)^2$, and the integral of the right side over $|x-x^*|\le N^{-1/2}$, an interval contained in $[-c_0,c_0]$, gives the lower bound. (c) $\varphi(x^*)\ge\varphi(0)=\Sp_0\ge-CN/j$.
\end{proof}

\begin{proposition}\label{st:XVI.2}
In both regimes, for every $j$-regular $G$,
\begin{equation}\label{eq:s43}
 \log\frac{2I_0}c=\frac{u(a)}N+O\bigl(\Dev+j^{-3/2}\bigr),\qquad u(a)=-\frac14+\frac1{12a},
\end{equation}
where the constant in the $O(\cdot)$ depends only on the regime.
\end{proposition}

\begin{proof}
\emph{Preliminaries.} (i) By Lemma~\ref{st:XVI.1} and Cauchy's inequalities, $|\Sp^{(5)}|\le CN$ on $|x|\le x_0$. (ii) By Proposition~\ref{prop:patterns}, $\Dev\le CN/j$ deterministically. (iii) By Proposition~\ref{prop:coef-40}, $\Sp_1=O(\Dev+1/j)$; with (ii), $\frac{\Sp_1^2}N\le C\frac{\Dev^2+j^{-2}}N\le C\big(\frac{\Dev}j+\frac1{j^2N}\big)=O(\Dev+j^{-3})$. (iv) By Lemma~\ref{lem:central}(a), for $|x|\le c_0$
\[
 \Sp_0+\Sp_1x-\frac{3Nx^2}2\le\varphi(x)\le \Sp_0+\Sp_1x-\frac{Nx^2}2 .
\]
On the half-window of length $N^{-1/2}$ on the side where $\Sp_1x\ge0$ we get $\varphi\ge \Sp_0-\frac32$; hence $I_0\ge(2\pi)^{-1/2}\e^{\Sp_0-3/2}$. Recall $\log\frac2c=\frac12\log2-\frac14$.

\emph{Case $|\Sp_1|>\sqrt N$.} Then $\Dev\ge c'\sqrt N$ by the second line of \eqref{eq:s40}, for $N\ge N_0$. By (iv), $\varphi\le \Sp_0+\Sp_1^2/(2N)$ on $[-c_0,c_0]$, so $\log I_0\le \Sp_0+\frac{\Sp_1^2}{2N}+\frac12\log N$; and $\log I_0\ge \Sp_0-C$. With (iii) and $|\Sp_0-\frac14|\le C(1+\Dev)$,
\[
 \Big|\log\frac{2I_0}c-\frac{u(a)}N\Big|\le C(1+\Dev)+\frac12\log N\le C'\Dev .
\]

\emph{Case $|\Sp_1|\le\sqrt N$. The tail.} For $N^{-9/20}\le|x|\le c_0$ we have $|\Sp_1x|\le\sqrt N|x|\le Nx^2/4$ (for $N\ge N_0$), so $\varphi(x)\le \Sp_0-Nx^2/4\le \Sp_0-N^{1/10}/4$. With the lower bound in (iv), the tail is a relative error $O(\sqrt N\e^{-N^{1/10}/4})=O(\e^{-N^{1/20}})$.

\emph{The window.} For $|x|\le N^{-9/20}$ put $w=\sqrt Nx$, so $|w|\le N^{1/20}$. By Taylor's formula and (i),
\[
 \varphi=\Sp_0+\beta w-gw^2+Q_3+Q_4+O\big(|w|^5N^{-3/2}\big),
\]
where
\[
 \beta=\frac{\Sp_1}{\sqrt N},\qquad g=\frac{N-\Sp_2}{2N},\qquad Q_3=\frac{\Sp_3}{6N}\frac{w^3}{\sqrt N},\qquad Q_4=\frac{\Sp_4}{24N}\frac{w^4}N ,
\]
with $|\beta|\le1$, $g=1+O(1/j)$ (Lemma~\ref{st:XVI.1}), $Q_3=O(|w|^3N^{-1/2})$ and $Q_4=O(w^4N^{-1})$. Since the exponent $Q_3+Q_4+O(|w|^5N^{-3/2})$ is $O(N^{-7/20})$ on the window,
\[
 \e^{\varphi-\Sp_0-\beta w+gw^2}=1+Q_3+Q_4+\tfrac12Q_3^2+O\big((1+|w|)^9N^{-3/2}\big).
\]
We integrate against $\e^{\beta w-gw^2}$, keeping the linear term exactly: $\int_\R\e^{\beta w-gw^2}\dif w=\sqrt{\pi/g}\,\e^{\beta^2/(4g)}$, and the normalised density is Gaussian with mean $\beta/(2g)$ and variance $1/(2g)$. Its mass outside the window, even with a polynomial weight of degree at most $9$, is $O(\e^{-N^{1/10}/4})$, so the integrals may be extended to $\R$. Its moments satisfy $\E w^3=O(|\beta|)$, $\E w^4=\frac3{4g^2}+O(|\beta|)$, $\E w^6=\frac{15}{8g^3}+O(|\beta|)$ and $\E(1+|w|)^9=O(1)$. As $\dif x=N^{-1/2}\dif w$, $I_0=(2\pi)^{-1/2}\int\e^\varphi\dif w$, and $|\beta|/\sqrt N=|\Sp_1|/N$, we obtain
\begin{equation}\label{eq:coef-laplace}
 \log I_0=\Sp_0-\tfrac12\log2-\tfrac12\log g+\frac{\Sp_1^2}{4gN}+\frac1N\Big[\frac{15}{16}\Big(\frac{\Sp_3}{6N}\Big)^2+\frac34\cdot\frac{\Sp_4}{24N}\Big]\Big(1+O\Big(\frac1j\Big)\Big)+O\Big(\frac{|\Sp_1|}N\Big)+O(N^{-3/2}).
\end{equation}

\emph{Values.} Since $1+\Sp_2/N=O(1/j)$ by Lemma~\ref{st:XVI.1}, $-\frac12\log g=\frac14\big(1+\frac{\Sp_2}N\big)+O(j^{-2})=-\frac1{2aN}+O(\Dev+j^{-2})$ by \eqref{eq:s40}. By (iii), $\frac{\Sp_1^2}{4gN}$ and $\frac{|\Sp_1|}N$ are $O(\Dev+j^{-2})$. By \eqref{eq:s40} and $m_3=O(1)$, $\bigl(\frac{\Sp_3}{6N}\bigr)^2=\frac{m_3^2}{36}+O(\frac1j)=\frac1{9a}+O(\frac1j)$ by \eqref{eq:coef-moments} (only the square of $\Sp_3$ occurs), and $\frac{\Sp_4}{24N}=-\frac1{4a}+O(\frac1j)$. So the bracket in \eqref{eq:coef-laplace} is, up to $O(\frac1j)$,
\[
 \frac{15}{16}\cdot\frac1{9a}+\frac34\Big(-\frac1{4a}\Big)=\frac5{48a}-\frac3{16a}.
\]
Insert the value of $\Sp_0$ and use $\log\frac{2I_0}c=\log I_0+\frac12\log2-\frac14$; the errors $O(\frac1{jN})$, $O(\frac1{N^2})$ and $O(N^{-3/2})$ are $O(j^{-3/2})$ as $j\le N$. We get $N\log\frac{2I_0}c$ up to $O(N(\Dev+j^{-3/2}))$:
\[
 -\frac14+\frac1a\Big(\frac23-\frac12+\frac5{48}-\frac3{16}\Big)=-\frac14+\frac1a\cdot\frac{32-24+5-9}{48}=-\frac14+\frac1{12a}=u(a),
\]
which is \eqref{eq:s43}.
\end{proof}

The quantity $\Dev$ is not bounded deterministically: for a disjoint union of cliques the count of a cycle is of order $N/j$. This is why two cases are needed in the proof.

\section{Reduction to one peak}\label{sec:peak}

In this section and the next two, $G$ is a $j$-regular graph on $[N]$ for which the cleaning of Proposition~\ref{prop:cleaning}, with the constant $\rho$ of the regime, does not fail; $S$ is the set removed, $n_S=|S|<Nj^{-60\rho}$, $C=[N]\setminus S$, $r_v=|N_G(v)\cap S|$ and $w_v=r_v/j$ for $v\in C$, so that \eqref{eq:s21} and \eqref{eq:wsum} hold, and $l=(l_v)_{v\in C}$ satisfies \eqref{eq:demands} and
\begin{equation}\label{eq:demandsum}
 \sum_{v\in C}l_v\le an_S .
\end{equation}
We write $\Tor(l)$ for $\Tor_C(l)$. If $S=\varnothing$, then $l=0$ and $\Tor(0)=cZ_a(G)/B(j,a)$.

The field $\xi$ is small near $z=1$, but the integrand of \eqref{eq:torus} is as large near $(-1,\dots,-1)$ as near $(1,\dots,1)$. We separate the two peaks. Let
\begin{equation}\label{eq:Rbar}
\begin{aligned}
 &\text{regime (II):} & \bar R&=\sqrt a/10, & \bar M&=N/100;\\
 &\text{regime (III):} & \bar R&=R=j^{31\rho}, & \bar M&=Nj^{-60\rho},
\end{aligned}
\end{equation}
and, for a point $(z_v)$ of the torus,
\[
 T_\pm=\{v\in C:\ |\xi(\pm z_v)|>\bar R\},\qquad E_\pm=\{|T_\pm|\le\bar M\}.
\]
For a measurable set $E$ of the torus let $\Tor(l;E)$ be the integral \eqref{eq:torus} restricted to $E$.

\begin{lemma}\label{lem:peak}
For $N\ge N_0$ (and, in regime (II), $a\ge a_1$ with $a_1$ large enough, which is assumed),
\[
 \Tor(l)=2\,\Tor(l;E_+)+\mathcal R,\qquad|\mathcal R|\le\e^{-N}.
\]
\end{lemma}

\begin{proof}
\emph{Symmetry.} The map $z_v\mapsto-z_v$, for all $v$, preserves $\prod(q+pz_uz_v)$, and it preserves $\prod_vz_v^{l_v-a}$ because $\sum_v(a-l_v)$ is even. It exchanges $E_+$ and $E_-$. These sets are disjoint: otherwise, as $2\bar M<|C|$, there would be a point and a site $v$ with $|\xi(z_v)|,|\xi(-z_v)|\le\bar R$, and then $|z_v-1|,|z_v+1|\le\bar R/\sigma<1$ since $|\al|\le1$, which is impossible. So $\Tor(l)=2\Tor(l;E_+)+\mathcal R$ with $\mathcal R=\Tor(l;(E_+\cup E_-)^c)$.

\emph{Energy.} By Lemma~\ref{lem:site}(a), applied to $z_uz_v$, $|q+pz_uz_v|\le\exp(-pq(1-\cos(\phi_u+\phi_v)))$. Put $c_v=\cos\phi_v$, $\varsigma_v=\sin\phi_v$, let $\mathsf d_v=j-r_v$ be the degree of $v$ in $G[C]$, and
\[
 \bar c=\frac{\sum_v\mathsf d_vc_v}{\sum_v\mathsf d_v}\in[-1,1],\qquad\dot c_v=c_v-\bar c .
\]
The number of edges of $G[C]$ is $\frac12\sum\mathsf d_v=\frac12\sum\mathsf d_v(c_v^2+\varsigma_v^2)$, $\cos(\phi_u+\phi_v)=c_uc_v-\varsigma_u\varsigma_v$, and, since $A_{C,C}\ind=\mathsf d$ and $\sum\mathsf d_v\dot c_v=0$, $c^\T A_{C,C}c=\bar c^2\sum\mathsf d_v+\dot c^\T A_{C,C}\dot c$. Hence
\begin{equation}\label{eq:energy}
 \sum_{uv\in G[C]}\bigl(1-\cos(\phi_u+\phi_v)\bigr)=\frac12\sum_v\mathsf d_v(\dot c_v^2+\varsigma_v^2)-\frac12\,\dot c^\T A_{C,C}\dot c+\frac12\,\varsigma^\T A_{C,C}\varsigma .
\end{equation}
Here $\mathsf d_v\ge j(1-j^{-6\rho})$. As $A_{C,C}=j\Bm_C+\frac jN\ind\ind^\T$, $\varsigma^\T A_{C,C}\varsigma\ge-j^{1-\rho}|\varsigma|^2$, and $\dot c^\T A_{C,C}\dot c\le j^{1-\rho}|\dot c|^2+\frac jN(\sum_v\dot c_v)^2$. Since $\sum_v(j-r_v)\dot c_v=0$, $\sum_v\dot c_v=\sum_vw_v\dot c_v$, so that $(\sum\dot c_v)^2\le\sum w_v^2\,|\dot c|^2\le n_S|\dot c|^2$, and $\frac jNn_S\le j^{1-60\rho}$. Therefore \eqref{eq:energy} is at least
\[
 \frac j2(1-3j^{-\rho})\sum_{v\in C}(\dot c_v^2+\varsigma_v^2)=\frac j2(1-3j^{-\rho})\sum_{v\in C}\bigl(1-2\bar cc_v+\bar c^2\bigr).
\]

\emph{Reduction to products.} Put $a'=aq(1-3j^{-\rho})\ge\frac{\sigma^2}2$; recall $jpq=aq$. The modulus of the integrand of \eqref{eq:torus} is at most $(2\pi\theta_0)^{-|C|}\exp(-\frac{a'}2\sum_v(1-2\bar cc_v+\bar c^2))$. If $|\mu-\bar c|\le\frac1{aN}$, replacing $\bar c$ by $\mu\in[-1,1]$ changes the exponent by at most $\frac{a'}2\cdot N\cdot\frac4{aN}\le2$. So the modulus of the integrand is at most $\e^2$ times the sum, over at most $3aN$ values of $\mu$ in $[-1,1]$, of
\[
 \prod_{v\in C}\frac1{2\pi\theta_0}\exp\Bigl(-\frac{a'}2\bigl[(1-\mu)^2+2\mu(1-\cos\phi_v)\bigr]\Bigr).
\]
Let $0\le\mu\le1$. We claim that the integral over $\phi$ of one factor is at most $C$, and that its integral over $\{|\xi(\e^{\mathrm i\phi})|>\bar R\}$ is at most $C\e^{-\bar R^2/24}$. By Lemma~\ref{lem:site}(b), $(2\pi\theta_0)^{-1}\le\sigma$. If $\mu\ge\frac12$, the exponent is at most $-\frac{a'}2(1-\cos\phi)\le-\frac\rz3$ for $j\ge j_0$, and if $|\xi|>\bar R$ then $\rz\ge\bar R^2/4$ by Lemma~\ref{lem:site}(c), so $\e^{-\rz/3}\le\e^{-\bar R^2/24}\e^{-\rz/6}$; use Lemma~\ref{lem:site}(b). If $\mu\le\frac12$, the exponent is at most $-\frac{a'}8\le-\frac a{36}$ for $j\ge j_0$, and $2\pi\sigma\e^{-a/36}\le C\e^{-a/72}\le C\e^{-\bar R^2/24}$, since $\bar R^2\le a/100$ in both regimes.

\emph{Conclusion.} Outside $E_+\cup E_-$ both $|T_+|>\bar M$ and $|T_-|>\bar M$. For the values $\mu\ge0$ use $|T_+|>\bar M$: with $\vartheta=\bar R^2/24$,
\[
 \ind_{\{|T_+|>\bar M\}}\le\e^{-\vartheta\bar M}\prod_{v\in C}\bigl(1+\e^\vartheta\ind_{\{v\in T_+\}}\bigr),
\]
and the integral of each factor becomes at most $C+\e^\vartheta C\e^{-\vartheta}=2C$. For $\mu<0$, the substitution $\phi\mapsto\phi+\pi$ reduces to $-\mu>0$ and exchanges $T_+$ and $T_-$. Altogether
\[
 |\mathcal R|\le3\e^2aN\,(2C)^N\,\e^{-\bar R^2\bar M/24},
\]
with an absolute constant $C$. In regime (II), $\bar R^2\bar M/24=aN/240000$, and the bound is at most $\e^{-N}$ if $a\ge a_1$ with $a_1$ large. In regime (III), $\bar R^2\bar M/24=Nj^{2\rho}/24$, and the bound is at most $\e^{-N}$ for $j\ge j_0$.
\end{proof}

\section{Moderate demands}\label{sec:moderate}

This section treats regime (II): $a_1<a\le j^\zeta$, with $\zeta=\rho/100$ and $\rho=\rho_1=\frac1{600}$. The reference measure is $\Pm=\Lm$, carried by $\{|\xi|\le4\sqrt a\}\subset\{|\xi|\le j^\chi\}$ with $\chi=\zeta$, and $S,C,r_v,w_v,l$ are as in Section~\ref{sec:peak}. We shall use that
\begin{equation}\label{eq:aw}
 aw_v\le j^{\zeta-6\rho}\quad(v\in C),\qquad\sqrt a\le j^{\rho/200}.
\end{equation}

\subsection{The perturbations}\label{ss:IIdata}
By Lemma~\ref{lem:formula}(b), $\Tor(l)=\bigotimes_{v\in C}(g_v\Lm)[\prod_{uv\in G[C]}(1+\xi_u\xi_v/j)]$ with $g_v=z_v^{l_v}\al_v^{-r_v}$.

\begin{lemma}\label{lem:IIdata}
\textup{(a)} $|g_v|\le2$, and $\int|g_v-1|\,\e^{|\xi|^2/40}|\dif\Lm|\le\delta_v:=C_6\,\dfrac{l_v+aw_v}{\sqrt a}$.

\textup{(b)} Let $J=\{v\in C:\delta_v>c_3\}$, $d_v=\delta_v$ for $v\in C\setminus J$, $d_v=0$ for $v\in J$, and $A_v=C$. These are data for $(g_v)$ in the sense of \eqref{eq:data}. We have $\sum_vd_v\le C\sqrt an_S$, $|J|\le C\sqrt an_S$, and $l_v\ge3$ for $v\in J$ if $a_1$ is large enough.

\textup{(c)} For $|x|\le c_0$ and $v\in C\setminus J$, $\mu_v(x)=\Lm_x[g_v]$ satisfies $|\mu_v(x)|\le\exp(2l_vw_v+C|x|d_v)$.
\end{lemma}

\begin{proof}
(a) On the circle $|p(z-1)|\le2p\le\frac12$, so $|\log\al(z)|=|\log(1+p(z-1))|\le2p|z-1|\le2p|\phi|$. Since $pr_v=aw_v$ is small by \eqref{eq:aw}, $|g_v|\le\e^{4aw_v}\le2$ and $|\al^{-r_v}-1|\le Caw_v|\phi|$; and $|z^{l_v}-1|\le l_v|\phi|$. As $|\xi|\ge\sigma|z-1|\ge\frac{2\sigma}\pi|\phi|$, $|g_v-1|\le C(l_v+aw_v)|\xi|/\sqrt a$, and \eqref{eq:expmoment} gives the claim.

(b) The data conditions follow from (a) and \eqref{eq:expmoment}. By \eqref{eq:demandsum} and \eqref{eq:wsum}, $\sum_v\delta_v\le2C_6\sqrt an_S$, and $|J|\le c_3^{-1}\sum_v\delta_v$. If $v\in J$, then $l_v>c_3\sqrt a/C_6-aw_v\ge c_3\sqrt a/(2C_6)$, which is larger than $2$ if $a_1$ is large.

(c) Let $\theta_v=\PP(\Bin(j-r_v,p)=a-l_v)$. Extracting a coefficient, $\Lm[g_v]=\theta_v/\theta_0$. We claim that
\begin{equation}\label{eq:thetaratio}
 \frac{\theta_v}{\theta_0}\le(1-w_v)^{-l_v}\le\e^{2l_vw_v}\qquad(0\le l_v\le\min(a,r_v)).
\end{equation}
Expanding the binomial coefficients, $\frac{\theta_v}{\theta_0}=\frac{(a)_{l_v}(j-a)_{r_v-l_v}}{(j)_{r_v}}p^{-l_v}q^{-(r_v-l_v)}$. Here $(a)_{l_v}p^{-l_v}\le j^{l_v}$, and $(j-a)_{r_v-l_v}q^{-(r_v-l_v)}\le j^{r_v-l_v}\prod_{i<r_v-l_v}(1-\frac i{j-a})_+\le j^{r_v-l_v}\prod_{i<r_v-l_v}(1-\frac ij)$, while $(j)_{r_v}=j^{r_v}\prod_{i<r_v}(1-\frac ij)$. So the ratio is at most $\prod_{i=r_v-l_v}^{r_v-1}(1-\frac ij)^{-1}\le(1-w_v)^{-l_v}$, and $w_v\le\frac12$. Next, since $\Lm_x$ and $\Lm$ have mass $1$, $\mu_v(x)-\mu_v(0)=\Lm\bigl[(g_v-1)(\e^{x\xi}/\psi(x)-1)\bigr]$, which has modulus at most $C|x|d_v$ by (a), because $|\e^{x\xi}/\psi(x)-1|\le C|x|\e^{|\xi|}\cdot(1+|\xi|)$. Hence $|\mu_v(x)|\le\e^{2l_vw_v}+C|x|d_v\le\e^{2l_vw_v+C|x|d_v}$.
\end{proof}

\subsection{The central part}\label{ss:IIcentre}
\begin{proposition}\label{prop:IIcentre}
Put $Z_0=\sqrt{\frac N{2\pi}}\int_{-c_0}^{c_0}\e^{-Nx^2/2}\,\Wc_C(x;g_v\Lm)\dif x$. Then
\[
 |Z_0|\le I_0\,C^{|J|}\exp\Bigl(C\Bigl[n_Sj^{-11\rho}+d^\T K'd+\sum_vl_vw_v+N^{-4}\Bigr]\Bigr),
\]
and, if $S=\varnothing$, $Z_0=I_0(1+O(N^{-5}))$.
\end{proposition}

\begin{proof}
The set $C$ satisfies \eqref{eq:zf-standing}, by \eqref{eq:s21} and $n_S<Nj^{-60\rho}$. By Corollary~\ref{cor:centre}, Lemma~\ref{lem:IIdata}, $|m(x)|\le C|x|+CN^{-100}$, Lemma~\ref{st:XVII.2} and \eqref{eq:s42}, for $|x|\le c_0$
\[
 |\Wc_C(x;g_v\Lm)|\le\e^{\Sp(x)}\,C^{|J|}\exp\Bigl(C\Bigl[n_S\sqrt a\Bigl(\frac1j+|x|\Bigr)+d^\T K'd+\sum_vl_vw_v\Bigr]+CN^{-4}\Bigr).
\]
We have used $\|d\|_1\le C\sqrt an_S$, $n_S(j^{-1}+x^2)\le n_S\sqrt a(j^{-1}+|x|)$ and $n_S\le N$. So it remains to show that
\begin{equation}\label{eq:XVI3}
 \sqrt{\frac N{2\pi}}\int_{-c_0}^{c_0}\e^{\varphi(x)+C'n_S\sqrt a(j^{-1}+|x|)}\dif x\le I_0\exp\bigl(Cn_Sj^{-11\rho}+CN^{-5}\bigr).
\end{equation}
On $|x|\le j^{-12\rho}$ the added exponent is at most $Cn_Sj^{\rho/200-12\rho}\le Cn_Sj^{-11\rho}$. Let $j^{-12\rho}<|x|\le c_0$. As $n_S\sqrt a\le Nj^{-60\rho+\rho/200}$, the added exponent is at most $\frac{Nx^2}8$; by Lemma~\ref{st:XVI.1}, $|\varphi'(0)x|\le CN|x|/j\le\frac{Nx^2}8$; and $\varphi''\le-N$. So the exponent is at most $\varphi(0)-\frac{Nx^2}4\le\varphi(0)-\frac14Nj^{-24\rho}$. Since $I_0\ge c'\e^{\varphi(0)}$ by Lemma~\ref{lem:central}(b), this part is at most $N^{-5}I_0$.

If $S=\varnothing$, then $g_v=1$, $C=[N]$, and Lemma~\ref{st:XVII.2} gives $\Wc_{[N]}(x;\Lm)=\e^{\Sp(x)}(1+O(N^{-5}))$; integrate the positive function $\e^{\varphi}$.
\end{proof}

\subsection{The far part}\label{ss:IIfar}
\begin{lemma}\label{lem:IIfar}
If $C_0$, and then $a_1$, are large enough, $|\Tor(l;E_+)-Z_0|\le\e^{-c'N}$ with $c'>0$ depending on $c_0$ and $C_0$ only.
\end{lemma}

\begin{proof}
For a set $E$ of the torus write $\Wc_C(x;E)$ for \eqref{eq:Wdef}, with $Q_v=g_v\Lm$ and the indicator of $E$ inserted. By \eqref{eq:gaussx}, $\Tor(l;E_+)=\sqrt{N/(2\pi)}\int_\R\e^{-Nx^2/2}\Wc_C(x;E_+)\dif x$. Hence $\Tor(l;E_+)-Z_0$ is the sum of the integrals of $\sqrt{N/(2\pi)}\e^{-Nx^2/2}$ times
\[
 \text{(1)}\ \ \Wc_C(x),\ \ c_0\le|x|\le C_0;\qquad\text{(2)}\ \ -\Wc_C(x;E_+^c),\ \ |x|\le C_0;\qquad\text{(3)}\ \ \Wc_C(x;E_+),\ \ |x|>C_0 .
\]

(1) Apply Lemma~\ref{lem:far}(a) with $R_0=4\sqrt a$; then $R_0^4=256a^2\le j^{1/2}$. Its condition $a\ge A(c_0,C_0)$ holds if $a_1$ is large. The additional factor is at most $\exp(C\|d\|_1+C|J|)\le\exp(C\sqrt an_S)\le\e^{\kappa_0N/2}$, because $\sqrt an_S\le Nj^{-59\rho}$. So this part is at most $\e^{-\kappa_0N/3}$.

For (2) and (3) we use absolute values. For complex $y$, $|(1+y)\e^{-y}|\le\e^{|y|^2/2}$, since $\log|1+y|-\Re y=\frac12\log|1+y|^2-\Re y\le\frac12|y|^2$. So, $\|\Bm_C\|$ being at most $j^{-\rho}$ and $|\xi_v|\le4\sqrt a$,
\begin{equation}\label{eq:absolute}
 \Bigl|\e^{\xi^\T\Bm_C\xi/2}\prod_{uv\in G[C]}(1+y_{uv})\e^{-y_{uv}}\Bigr|\le\exp\Bigl(\frac{j^{-\rho}}2|\xi|^2+\sum_{uv\in G[C]}\frac{|\xi_u|^2|\xi_v|^2}{2j^2}\Bigr)\le\exp\bigl(j^{-\rho/2}|\xi|^2\bigr),
\end{equation}
where $|\xi|^2=\sum_v|\xi_v|^2$, because the last sum is at most $\frac{16a}{2j^2}\cdot\frac j2|\xi|^2$.

(2) For $|x|\le C_0$ the integral of the modulus at one site is at most $2\int\e^{C_0|\xi|+j^{-\rho/2}|\xi|^2}|\dif\Lm|\le C$, and over $\{|\xi|>\bar R\}$, $\bar R^2=a/100$, at most $C\e^{-a/4000}$, by \eqref{eq:expmoment}. Here $C$ depends on $C_0$. On $E_+^c$ more than $N/100$ sites satisfy $|\xi_v|>\bar R$. Summing over the set of these sites, $|\Wc_C(x;E_+^c)|\le2^NC^N\e^{-aN/(4\cdot10^5)}\le\e^{-N}$ if $a_1$ is large in terms of $C_0$.

(3) Let $|x|>C_0$. By Lemma~\ref{lem:site}(a), $|\e^{x\xi}|\le\e^{|x||\xi|^2/(2\sigma)}$, and $\frac{|\xi|^2}2=\rz|\al|^{-2}\le\rz(1+\frac{8a}j)$, since $|\al|^2=1-\frac{2\rz}j\ge1-\frac{4a}j$. So the modulus of the integrand at a site, including $\e^{-x^2/2}$, the density of $\Lm$ and \eqref{eq:absolute}, is at most $2\sigma\e^{H}$ with
\[
 H=-\frac{x^2}2-\rz+\frac{|x|\rz}\sigma+j^{-\rho/3}\Bigl(\rz+\frac{|x|\rz}\sigma\Bigr),\qquad0\le\rz\le2\sigma^2 .
\]
The last term is at most $j^{-\rho/3}(2\sigma^2+2|x|\sigma)\le j^{-\rho/3}(3a+x^2)\le3+j^{-\rho/3}x^2$, as $a\le j^{\rho/100}$.

\emph{A bound valid at every site}: the integral over $\phi$ is at most $C\e^{j^{-\rho/3}x^2}$. Indeed $H_0=-\frac{x^2}2+\rz(\frac{|x|}\sigma-1)$ is affine in $\rz$, with the values $-\frac{x^2}2$ at $\rz=0$ and $-\frac12(|x|-2\sigma)^2$ at $\rz=2\sigma^2$. If $|x|\le\frac\sigma2$, $H_0\le-\frac\rz2$. If $|x|\ge\frac{3\sigma}2$, $H_0\le-\frac12(2\sigma^2-\rz)$, and $2\sigma^2-\rz=aq(1+\cos\phi)$. If $\frac\sigma2\le|x|\le\frac{3\sigma}2$, $H_0\le-\frac{\sigma^2}8$. In the three cases $\int\sigma\e^{H_0}\dif\phi\le C$, by Lemma~\ref{lem:site}(b).

\emph{A better bound if $|\xi|\le\bar R$}: then $\rz\le|\xi|^2/2\le\frac a{200}$. If $|x|\le\frac\sigma2$, $\frac{|x|\rz}\sigma\le\frac\rz2$. If $|x|>\frac\sigma2$, then $\frac\rz\sigma\le\frac a{200\sigma}\le\frac\sigma{100}\le\frac{|x|}{50}$. So $H\le-\frac{x^2}2+\frac{x^2}{50}-\frac\rz2+3+j^{-\rho/3}x^2\le-\frac{x^2}3-\frac\rz2+3$, and the integral over this part of the circle is at most $C\e^{-x^2/3}$.

On $E_+$ at least $|C|-\frac N{100}\ge0.98N$ sites satisfy $|\xi_v|\le\bar R$. Summing over the set $T_+$, and using $\e^{-Nx^2/2}\le\prod_{v\in C}\e^{-x^2/2}$,
\[
 \e^{-Nx^2/2}|\Wc_C(x;E_+)|\le2^NC^N\,\e^{Nj^{-\rho/3}x^2}\,\e^{-0.98Nx^2/3}\le\e^{-Nx^2/8}\qquad(|x|\ge C_0),
\]
if $C_0$ is large; the constant $C$ here is absolute. The integral over $|x|>C_0$ is at most $\e^{-N/9}$.
\end{proof}

By Lemma~\ref{lem:central}(c), $I_0\ge\exp(-C(N/j+1))$, so $\e^{-c'N}+\e^{-N}\le N^{-5}I_0$. With Lemma~\ref{lem:peak}, Proposition~\ref{prop:IIcentre} and $\Tor(l)\ge0$, we obtain:

\begin{proposition}\label{prop:IImain}
In regime (II),
\[
 \Tor(l)\le2I_0\,C^{|J|}\exp\Bigl(C\Bigl[n_Sj^{-11\rho}+d^\T K'd+\sum_vl_vw_v+N^{-4}\Bigr]\Bigr),
\]
and, if $S=\varnothing$, $cZ_a(G)/B(j,a)=2I_0(1+O(N^{-4}))$.
\end{proposition}

\subsection{Reinsertion of the removed vertices}\label{ss:IIreinsert}
Here we follow \BD{Section~9.3}, where $a$ was bounded; we have to follow the powers of $a$, and there is one more factor, $C^{|J|}$.

Give every vertex of $S$ a set of $a$ numbered \emph{half-edges}, $an_S$ in all. A \emph{relaxed configuration} assigns to each half-edge of $S$ either a partner, which is a half-edge at a vertex of $S$ adjacent to its own (the partner relation being a partial matching), or a target, which is a neighbour in $C$ of its own vertex. Let $\mathcal M$ be the positive measure on the relaxed configurations which gives the weight $1/(aj)$ to each matched pair and $1/j$ to each target, multiplicatively; for a configuration, $l_v$ is the number of half-edges with target $v$. Let $e(S)$ be the number of edges of $G[S]$. In this subsection all the constants $C$ are absolute or depend on the constants of regime (II) fixed before.

\begin{lemma}\label{st:IX.1}
For every outcome without failure,
\begin{equation}\label{eq:IX1}
 \frac{cZ_a(G)}{B(j,a)}\le2I_0\,\e^{ae(S)/j+Ca^2n_S/j+C(n_Sj^{-11\rho}+N^{-4})}\int_{\{l\le a\}}\e^{\mathcal Q(l)}\prod_{v\in C}\bigl(1+C(l_v)_3\bigr)\dif\mathcal M(l),
\end{equation}
where $(y)_3=y(y-1)(y-2)$, $\{l\le a\}$ means that $l_v\le a$ for all $v\in C$, and
\begin{equation}\label{eq:s52}
 \mathcal Q(l)=C\Bigl[\sum_{v\in C}l_vw_v+\frac{(l+aw)^\T K'(l+aw)}a\Bigr].
\end{equation}
For every $j$-regular graph $G$, every $1\le a\le j/2$ and $S=[N]$,
\begin{equation}\label{eq:IX1b}
 \frac{cZ_a(G)}{B(j,a)}\le\e^{aN/2+Ca^2N/j}\,\mathcal M(\text{all configurations}).
\end{equation}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:formula}(a),(c), $cZ_a(G)/B(j,a)=\theta_0^{-N}\mathcal P$, where $\mathcal P$ is the probability that, when each edge of $G$ is kept independently with probability $p$, every vertex lies in exactly $a$ kept edges. Condition on the set $\varsigma$ of kept edges among the $jn_S-e(S)$ edges which meet $S$. On the event in question, $\varsigma$ gives degree $a$ to every vertex of $S$; let $k$ be the number of its edges inside $S$ and $l_v$ the number of its edges to $v\in C$. Then $2k+\sum_vl_v=an_S$ and $l_v\le\min(a,r_v)$. The set $\varsigma$ has probability $p^{an_S-k}q^{jn_S-e(S)-an_S+k}$, and, given $\varsigma$, the remaining requirement has probability $\theta_0^{|C|}\Tor(l)$ by Lemma~\ref{lem:formula}(a). The vector $l$ satisfies \eqref{eq:demands} and \eqref{eq:demandsum}, since $\sum_{v\in C}(a-l_v)=aN-2an_S+2k$ is even. Dividing by $\theta_0^N$ and using $\theta_0^{n_S}=\binom ja^{n_S}p^{an_S}q^{(j-a)n_S}$,
\[
 \frac{cZ_a(G)}{B(j,a)}=\sum_\varsigma\binom ja^{-n_S}q^{-e(S)}\Bigl(\frac qp\Bigr)^k\Tor(l).
\]
Number the half-edges: each $\varsigma$ has $(a!)^{n_S}$ numbered versions, given by bijections between the $a$ half-edges of each $u\in S$ and the $a$ edges of $\varsigma$ at $u$; in a numbered version, the edges of $\varsigma$ inside $S$ match half-edges at adjacent vertices, and the edges from $u\in S$ to $v\in C$ give half-edges of $u$ the target $v$. As $\binom ja(a!)=(j)_a$ and $\frac qp=\frac{qj}a$, the weight of each numbered version is
\[
 \frac{q^{-e(S)}}{(j)_a^{n_S}}\Bigl(\frac qp\Bigr)^k=\frac{j^{an_S}q^{-e(S)}}{(j)_a^{n_S}}\Bigl(\frac q{aj}\Bigr)^k\Bigl(\frac1j\Bigr)^{\sum_vl_v},
\]
times $\Tor(l)$. Here $j^a/(j)_a=\prod_{i<a}(1-\frac ij)^{-1}\le\e^{a^2/j}$, as $i/j\le\frac12$ and $-\log(1-y)\le2y$ on $[0,\frac12]$; and $q^{-e(S)}\le\e^{ae(S)/j+a^2n_S/(2j)}$, as $-\log(1-p)\le p+p^2$ and $e(S)\le jn_S/2$. Bound $q\le1$ in $(\frac q{aj})^k$: every numbered version is a relaxed configuration with the same weight under $\mathcal M$, and distinct numbered versions are distinct configurations. For $S=[N]$ we have $C=\varnothing$, $\Tor=1$ and $e(S)=Nj/2$, which gives \eqref{eq:IX1b}. In regime (II), insert Proposition~\ref{prop:IImain}. With $d_v\le C_6(l_v+aw_v)/\sqrt a$ and the nonnegativity of $K'$, $C(d^\T K'd+\sum l_vw_v)\le\mathcal Q(l)$ for a suitable constant in \eqref{eq:s52}; and since $l_v\ge3$ on $J$, $C^{|J|}\le\prod_v(1+C(l_v)_3)$. Adding the nonnegative weights of the other relaxed configurations with $l\le a$ gives \eqref{eq:IX1}.
\end{proof}

\begin{lemma}\label{st:IX.2}
Let $1\le a\le j/2$ and let $S\subset[N]$ be any set. Let $\mathsf M$ be the symmetric $a{n_S}\times a{n_S}$ matrix indexed by the half-edges of $S$, with $\mathsf M_{ik}=1/(aj)$ if $i$ and $k$ belong to two adjacent vertices of $S$ and $\mathsf M_{ik}=0$ otherwise, and let $\varpi=\ind-\mathsf M\ind$. Then $\mathcal M(\text{all configurations})\le\mathcal H$, and for $m$ distinct half-edges of $S$, each with a prescribed target in $C$, the $\mathcal M$-mass of the configurations which give these half-edges their targets is at most
\begin{equation}\label{eq:s54}
 \mathcal H\Big(\frac\e j\Big)^m,\qquad \mathcal H=\exp\Big(-\frac{a\,e(S)}j+C\,a{n_S}\,\frac{\log(2j)}{\sqrt{aj}}\Big),
\end{equation}
where $C$ is absolute.
\end{lemma}

\begin{proof}
(i) The entries of $\mathsf M$ are nonnegative and the row of a half-edge at $u\in S$ has sum $a\deg_{G[S]}(u)/(aj)\le1$; hence $\|\mathsf M\|\le1$. Each row has at most $aj$ nonzero entries, so $\tr\mathsf M^2\le a{n_S}\cdot aj\cdot(aj)^{-2}=n_S/j$. The external mass of a half-edge $i$ at $u$, that is, the total weight of its possible targets, is $(j-\deg_{G[S]}(u))/j=\varpi_i\ge0$.

(ii) \emph{Gaussian representation.} Write $\mathsf M=O\,\mathrm{diag}(\nu_k)\,O^\T$ with $O$ real orthogonal, put $\mathsf R=O\,\mathrm{diag}(\iota_k|\nu_k|^{1/2})$ with $\iota_k=1$ if $\nu_k\ge0$ and $\iota_k=i$ if $\nu_k<0$, and let $f=\mathsf Rg$, where $g$ is a standard Gaussian vector in $\R^{a{n_S}}$. Then $\mathsf R\mathsf R^\T=\mathsf M$ (transpose, not adjoint), so by Wick's formula for $g$ and multilinearity, $\E\prod_{i\in T}f_i=\sum_\pi\prod_{\{i,k\}\in\pi}\mathsf M_{ik}$ for every set $T$ of half-edges, the sum running over the perfect matchings $\pi$ of $T$. Moreover $\sum_i|f_i|^2=g^\T\mathsf R^*\mathsf Rg=\sum_k|\nu_k|g_k^2$.

(iii) \emph{The identity.} A relaxed configuration is a partial matching $\pi$ of the half-edges (pairs at nonadjacent vertices having weight $\mathsf M_{ik}=0$) together with a target for every unmatched half-edge. Summing over the targets and using (ii),
\[
 \mathcal M(\text{all})=\sum_\pi\prod_{\{i,k\}\in\pi}\mathsf M_{ik}\prod_{i\notin\pi}\varpi_i=\E\prod_i(\varpi_i+f_i).
\]
Put $y=\mathsf R^\T\ind\in\C^{a{n_S}}$, so that $\mathsf M\ind=\mathsf Ry$ and $\varpi_i+f_i=1+(\mathsf R(g-y))_i$. By the translation formula $\E P(g-y)=\E[P(g)\e^{-y^\T g-y^\T y/2}]$, valid for real $y$ and, by analytic continuation, for complex $y$ if $P$ is a polynomial, $\E\prod_i(1+(\mathsf R(g-y))_i)=\E\big[\prod_i(1+f_i)\e^{-y^\T g-y^\T y/2}\big]$. Since $y^\T g=\ind^\T f$ and $y^\T y=\ind^\T\mathsf M\ind$,
\begin{equation}\label{eq:s53}
 \E\prod_i(\varpi_i+f_i)=\e^{-\ind^\T\mathsf M\ind/2}\,\E\prod_i(1+f_i)\e^{-f_i},\qquad \frac12\ind^\T\mathsf M\ind=\frac12\cdot\frac{2e(S)\,a^2}{aj}=\frac{a\,e(S)}j .
\end{equation}

(iv) \emph{The bound.} For $0<\gamma<\frac12$ and $z\in\C$, $|(1+z)\e^{-z}|\le\exp((1-\gamma)|z|^2/2+C\gamma)$. Indeed $\log|(1+z)\e^{-z}|=\frac12\log|1+z|^2-\Re z\le\frac12|z|^2$ by $\log y\le y-1$, which gives the claim on $|z|\le R$ if $C\ge R^2/2$; and for $|z|\ge R$, $R$ a large absolute constant, $\log(1+|z|)+|z|\le|z|^2/4\le(1-\gamma)|z|^2/2$. Take $\gamma=(aj)^{-1/2}$. By (ii) and $\E\e^{\mu g_1^2/2}=(1-\mu)^{-1/2}$ for real $\mu<1$,
\[
 \Big|\E\prod_i(1+f_i)\e^{-f_i}\Big|\le\e^{C\gamma a{n_S}}\prod_k\big(1-(1-\gamma)|\nu_k|\big)^{-1/2}.
\]
As $y\mapsto-\log(1-(1-\gamma)y)$ is convex on $[0,1]$, vanishes at $0$ and equals $\log(1/\gamma)$ at $1$, and $|\nu_k|\le1$, the logarithm of the product is at most $\frac12\log\frac1\gamma\sum_k|\nu_k|\le\frac12\log\frac1\gamma\sqrt{a{n_S}\tr\mathsf M^2}\le\frac12\log(aj)^{1/2}\cdot\frac{a{n_S}}{\sqrt{aj}}\le\frac{a{n_S}\log(2j)}{2\sqrt{aj}}$ by Cauchy--Schwarz. Also $C\gamma a{n_S}\le Ca{n_S}\log(2j)/\sqrt{aj}$. With (iii), $\mathcal M(\text{all})\le\mathcal H$.

(v) \emph{Prescriptions.} The configurations which give $m$ distinct half-edges their prescribed targets are obtained by choosing a relaxed configuration on the other half-edges, with the matrix $\mathsf M'$ (the principal submatrix of $\mathsf M$) and the external masses $\varpi_i$; the $m$ prescribed targets contribute $j^{-m}$. Increasing the external masses to $\varpi'=\ind-\mathsf M'\ind\ge\varpi$ only increases the (nonnegative) sum. Steps (iii)--(iv) apply to $\mathsf M'$, since $\|\mathsf M'\|\le1$, $\tr\mathsf M'^2\le\tr\mathsf M^2$ and the dimension is at most $a{n_S}$; and $\ind^\T\mathsf M'\ind\ge\ind^\T\mathsf M\ind-2m$, because the $m$ removed rows and columns have sums at most $1$. This gives the bound $j^{-m}\e^m\mathcal H$.
\end{proof}

\begin{lemma}\label{st:IX.3}
In regime (II), for every outcome without failure,
\[
 \int_{\{l\le a\}}\e^{\mathcal Q(l)}\prod_{v\in C}\bigl(1+C(l_v)_3\bigr)\dif\mathcal M(l)\le\mathcal H\exp\Bigl(C\Bigl[a\sum_{v\in C}w_v^2+\frac{n_S}j+a^3j^{-12\rho}n_S\Bigr]\Bigr).
\]
\end{lemma}

\begin{proof}
(i) \emph{Factorial moments.} For a vector $\mathbf n=(n_v)$ of nonnegative integers, $\int\prod_v(l_v)_{n_v}\dif\mathcal M$ is the sum, over the families consisting of an ordered list of $n_v$ distinct half-edges for each $v$, of the $\mathcal M$-mass of the configurations in which every half-edge of the list of $v$ has target $v$. Each entry of the list of $v$ is a half-edge of one of the $r_v$ neighbours of $v$ in $S$, so it has at most $ar_v$ possible values; a family in which a half-edge appears twice has mass $0$, and the others have mass at most $\mathcal H(\e/j)^{\sum n_v}$ by Lemma~\ref{st:IX.2}. Hence $\int\prod_v(l_v)_{n_v}\dif\mathcal M\le\mathcal H\prod_v(\e aw_v)^{n_v}$.

(ii) \emph{Capped Poisson variables.} Let $P_v$ $(v\in C)$ be independent Poisson variables with means $\vartheta_v=2\e aw_v$, and $\bar P_v=\min(P_v,a)$. By \eqref{eq:aw}, $\vartheta_v\le\log2$. For $1\le n\le a$, $\E(\bar P_v)_n\ge n!\,\PP(P_v=n)=\e^{-\vartheta_v}\vartheta_v^n\ge(\e aw_v)^n$.

(iii) \emph{Domination.} Let $\mathcal F(l)=\e^{\mathcal Q(l)}\prod_v(1+C(l_v)_3)$. Since $\mathcal Q$ is a polynomial with nonnegative coefficients, $\e^{\mathcal Q}$ is a series in the monomials $\prod_vl_v^{k_v}$ with nonnegative coefficients. By $y\,(y)_i=(y)_{i+1}+i(y)_i$, the product of $(y)_i$ and of a power of $y$ is a combination of falling factorials with nonnegative coefficients. So $\mathcal F(l)=\sum_{\mathbf n}c_{\mathbf n}\prod_v(l_v)_{n_v}$ with $c_{\mathbf n}\ge0$, for all integer vectors $l\ge0$. On $\{l\le a\}$, and for $l=\bar P$, the terms with some $n_v>a$ vanish. By (i), (ii) and independence,
\[
 \int_{\{l\le a\}}\mathcal F\dif\mathcal M\le\mathcal H\sum_{\mathbf n\le a}c_{\mathbf n}\prod_v(\e aw_v)^{n_v}\le\mathcal H\sum_{\mathbf n\le a}c_{\mathbf n}\,\E\prod_v(\bar P_v)_{n_v}=\mathcal H\,\E\mathcal F(\bar P).
\]

(iv) \emph{The cubic factors.} By the Cauchy--Schwarz inequality, $\E\mathcal F(\bar P)\le(\E\e^{2\mathcal Q(\bar P)})^{1/2}\prod_v\bigl(\E(1+C(P_v)_3)^2\bigr)^{1/2}$. As $(y)_3^2$ is a combination of $(y)_3,\dots,(y)_6$ with bounded coefficients, $\E(P_v)_i=\vartheta_v^i$ and $\vartheta_v\le1$, each factor of the product is at most $\e^{C\vartheta_v^3}$, and by \eqref{eq:wsum} and $w_v\le j^{-6\rho}$, $\sum_v(aw_v)^3\le a^3j^{-12\rho}n_S$.

(v) \emph{The quadratic part.} Replace $\mathcal Q$ by $2\mathcal Q$, which only changes the constant in \eqref{eq:s52}, and write $\mathcal Q$ again. Let $\E_s$ be the expectation when the means are $s\vartheta_v$, $s\in[0,1]$, and $\phi(s)=\log\E_s\e^{\mathcal Q(\bar P)}$. Then $\phi(0)=\mathcal Q(0)=Ca\,w^\T K'w\le Ca\sum_vw_v^2$. With $\mathbf e_v$ the unit vector at $v$,
\[
 \nabla_v\mathcal Q(l):=\mathcal Q(l+\mathbf e_v)-\mathcal Q(l)=C\Bigl[w_v+2(K'w)_v+\frac{2(K'l)_v+K'_{vv}}a\Bigr],
\]
which is at most an absolute constant $C'$ if $0\le l\le a$, because $w_v\le1$ and $K'$ has bounded row sums. Adding $1$ to $P_v$ changes $\mathcal Q(\bar P)$ by an amount in $[0,\nabla_v\mathcal Q(\bar P)]$. For independent Poisson variables, $\frac{\dif}{\dif s}\E_sh(P)=\sum_v\vartheta_v\E_s[h(P+\mathbf e_v)-h(P)]$ and $\E_s[P_uh(P)]=s\vartheta_u\E_sh(P+\mathbf e_u)$. With $\e^y-1\le\e^{C'}y$ for $0\le y\le C'$, and with $\tilde\E_s$ the expectation under the law of $P$ tilted by $\e^{\mathcal Q(\bar P)}$, the first identity gives $\phi'(s)\le\e^{C'}\sum_v\vartheta_v\tilde\E_s\nabla_v\mathcal Q(\bar P)$, and the second one $\tilde\E_s\bar P_u\le\tilde\E_sP_u\le\e^{C'}\vartheta_u$. Therefore
\[
 \phi'(s)\le C\Bigl(\sum_v\vartheta_vw_v+\vartheta^\T K'w+\frac{\vartheta^\T K'\vartheta}a+\sum_v\frac{\vartheta_vK'_{vv}}a\Bigr)\le C\Bigl(a\sum_vw_v^2+\frac{n_S}j\Bigr),
\]
using $\vartheta=2\e aw$, $\|K'\|\le C$, $K'_{vv}\le C/j$ and $\sum_vw_v\le n_S$. Integrate over $s\in[0,1]$.
\end{proof}

\begin{proposition}\label{st:IX.4}
\textup{(a)} In regime (II), for every outcome without failure,
\begin{equation}\label{eq:s50}
 \frac{cZ_a(G)}{B(j,a)}\le2I_0\exp\Bigl(C\Bigl[N^{-4}+n_S\bigl(j^{-11\rho}+a^3j^{-12\rho}\bigr)+a\sum_{v\in C}w_v^2+\sqrt a\,n_S\,\frac{\log(2j)}{\sqrt j}\Bigr]\Bigr).
\end{equation}
\textup{(b)} For every $j$-regular graph $G$ on $[N]$ and $1\le a\le j/2$,
\begin{equation}\label{eq:s56}
 \frac{cZ_a(G)}{B(j,a)}\le\exp\Bigl(C\Bigl(\frac{Na^2}j+N\sqrt{\frac aj}\,\log(2j)\Bigr)\Bigr).
\end{equation}
\end{proposition}

\begin{proof}
(a) Combine \eqref{eq:IX1} with Lemma~\ref{st:IX.3}: the factor $\e^{ae(S)/j}$ cancels with the factor $\e^{-ae(S)/j}$ of $\mathcal H$, and $\frac{a^2}j+\frac1j\le2j^{-11\rho}$ in regime (II). (b) Combine \eqref{eq:IX1b} with Lemma~\ref{st:IX.2} for $S=[N]$, where $e(S)=Nj/2$.
\end{proof}

\subsection{Proof of the local estimate for moderate demands}\label{ss:IIproof}
Let $\varepsilon_1=\frac14\min(\rho,\omega)$ with $\rho=\rho_1$, $\omega=\omega_1$, and $\lambda=j^{1+\varepsilon_1}$. We show that in regime (II)
\begin{equation}\label{eq:IIresult}
 \E_{\mu_j}|X-1|\le C\,j^{-1-\omega},\qquad\E_{\mu_j}X^\lambda\le1+C\lambda\,j^{-1-\omega}.
\end{equation}
Let $G$ have the law $\mu_j$, let $\mathcal G$ be the event that the cleaning does not fail and $S=\varnothing$, and $Y=C_Y(\Dev+j^{-3/2})$ with a large constant $C_Y$.

\emph{(i) No removal.} On $\mathcal G$, Proposition~\ref{prop:IImain} and \eqref{eq:s43} give
\[
 X=\frac{2I_0}{c}\,\e^{-u(a)/N}\bigl(1+O(N^{-4})\bigr)=\e^{O(\Dev+j^{-3/2})},\qquad\text{so}\quad|\log X|\le Y .
\]

\emph{(ii) Moments of $Y$.} By Proposition~\ref{prop:patterns} with $\Gamma=2C_Y$ and $\omega<\frac12$, $\E\e^{2j^{1+\omega}Y}\le C$. Let $0\le\lambda'\le j^{1+\omega}$. Since $\e^{\lambda'Y}-1\le\lambda'Y\e^{\lambda'Y}$ and $Y\le j^{-1-\omega}\e^{j^{1+\omega}Y}$,
\begin{equation}\label{eq:s62}
 \E\bigl(\e^{\lambda'Y}-1\bigr)\le\lambda'j^{-1-\omega}\,\E\e^{2j^{1+\omega}Y}\le C\lambda'j^{-1-\omega}.
\end{equation}
This applies to $\lambda'=\lambda$ and $\lambda'=2\lambda$. In the same way $\E[|X-1|;\mathcal G]\le\E[Y\e^Y]\le Cj^{-1-\omega}$.

\emph{(iii) No failure and $n_S>0$.} By \eqref{eq:s50} and \eqref{eq:s43},
\[
 \log X\le Y+C\Bigl[n_S\bigl(j^{-11\rho}+a^3j^{-12\rho}\bigr)+a\sum_vw_v^2+\sqrt a\,n_S\frac{\log(2j)}{\sqrt j}\Bigr].
\]
We claim that the bracket, multiplied by $\lambda$, is at most $Cj^{-3\rho}\mathsf L_S$, where $\mathsf L_S=n_Sj^{1-6\rho}+R_S$. Indeed, as $a\le j^{\rho/100}$ and $\varepsilon_1\le\rho/4$, $\lambda n_S(j^{-11\rho}+a^3j^{-12\rho})\le2n_Sj^{1-6\rho}\,j^{\varepsilon_1-5\rho}$; by \eqref{eq:wsum}, $\lambda a\sum w_v^2\le a\,n_Sj^{1-6\rho}\,j^{\varepsilon_1-6\rho}+aR_Sj^{\varepsilon_1-6\rho}$; and $\lambda\sqrt a\,n_Sj^{-1/2}\log(2j)=n_Sj^{1-6\rho}\cdot\sqrt a\,j^{\varepsilon_1+6\rho-1/2}\log(2j)$, where $6\rho=\frac1{100}$. So for $j\ge j_0$, $\log X\le Y+\frac{\mathsf L_S}{2\lambda}$ on this event, and by the Cauchy--Schwarz inequality, \eqref{eq:s62} and \eqref{eq:s22},
\[
 \E\bigl[X^\lambda;\,G\notin\Bad,\,n_S>0\bigr]\le\bigl(\E\e^{2\lambda Y}\bigr)^{1/2}\bigl(\E[\e^{\mathsf L_S};\,G\notin\Bad,\,n_S>0]\bigr)^{1/2}\le C\e^{-j^{1-7\rho}/2}.
\]

\emph{(iv) Failure.} By \eqref{eq:s56}, 
\[
 \lambda\log^+X\le C\lambda\bigl(1+Na^2j^{-1}+N\sqrt a\,j^{-1/2}\log(2j)\bigr)\le CNj^{1/2+2\varepsilon_1+\rho}\log(2j)\le\tfrac12Nj^{1-70\rho},
\]
since $j\le N$ and $70\rho<0.12$. With \eqref{eq:Pfail}, $\E[X^\lambda;\Bad]\le\exp(-\frac12Nj^{1-70\rho})\le N^{-10}$.

\emph{(v) Conclusion.} Adding up, $\E X^\lambda\le\E\e^{\lambda Y}+C\e^{-j^{1-7\rho}/2}+N^{-10}\le1+C\lambda j^{-1-\omega}$, because $\lambda j^{-1-\omega}\ge j^{-1}\ge N^{-1}$. For the first moment, $|X-1|\le2+X^\lambda$, and $\PP(\mathcal G^c)\le\PP(\Bad)+\E[\e^{\mathsf L_S};G\notin\Bad,n_S>0]\le2\e^{-j^{1-7\rho}}$. So $\E|X-1|\le Cj^{-1-\omega}$. This proves \eqref{eq:IIresult}.

The bounds \eqref{eq:IIresult} imply \eqref{eq:LU} in regime (II) for every $\varepsilon\le\varepsilon_1$: first, $j^{-1-\omega}\le\frac aj\,j^{-\varepsilon}$; second, $\lambda'=j^{1+\varepsilon}/a\le\lambda$, and $s\mapsto\frac1s\log\E X^s$ is nondecreasing on $(0,\infty)$ by Jensen's inequality, so that $\frac1{\lambda'}\log\E X^{\lambda'}\le\frac1\lambda\log\E X^\lambda\le Cj^{-1-\omega}$.

\section{Large demands}\label{sec:large}

This section treats regime (III): $j^\zeta<a\le j/2$, with $\rho=\rho_2=\zeta/100$. The reference measure is $\Pm=\LR$ with $R=j^{31\rho}$, as in \eqref{eq:Rchoice}, so $\chi=31\rho$, and \eqref{eq:chi} holds since $2\tau+126\rho<1$. $G$, $S$, $C$, $r_v,w_v,l$ are as in Section~\ref{sec:peak}, and $\bar R=R$, $\bar M=Nj^{-60\rho}$. Recall $\sigma^2=aq\ge a/2$, so that $R^2/\sigma^2\le2j^{-38\rho}$.

By Lemma~\ref{lem:peak} we have to bound
\begin{equation}\label{eq:JT}
 \Tor(l;E_+)=\sum_{T\subset C,\ |T|\le\bar M}\Tor_T,\qquad \Tor_T=\Tor\bigl(l;\{T_+=T\}\bigr);
\end{equation}
on $\{T_+=T\}$, $|\xi_v|>R$ for $v\in T$ and $|\xi_v|\le R$ for $v\in C\setminus T$.

\subsection{Closure of a set of sites with large fields}\label{ss:closure}
Fix $T\subset C$ with $|T|\le\bar M$. Starting from $S'=T$, add to $S'$, as long as possible, a vertex of $C\setminus S'$ which has more than $j^{1-\rho/2}$ neighbours in $S'$. Let $S'$ be the final set, $C'=C\setminus S'$, $\mathcal U=S'\setminus T$, and for $u\in S'$ write $\rz_u=\rz(z_u)$; put
\[
 \Sig=\sum_{u\in T}\rz_u .
\]

\begin{lemma}\label{lem:closure}
For $j\ge j_0$:
\begin{enumerate}
\item[(a)] $|S'|\le(1+2j^{-\rho/2})|T|\le2\bar M$, and $|\mathcal U|\le2j^{-\rho/2}|T|$;
\item[(b)] $C'$ satisfies \eqref{eq:zf-standing}, and $|C'|\ge0.9N$; every $v\in C'$ has at most $j^{1-\rho/2}$ neighbours in $S'$;
\item[(c)] $\|A_{C',S'}\|\le2j^{1-\rho}$ and $\|A_{S',S'}\|\le2j^{1-\rho}$;
\item[(d)] on $\{T_+=T\}$, $|T|R^2\le4\Sig$, and $\sum_{u\in\mathcal U}|\xi_u|^2+R|\mathcal U|+|S'|\le j^{-\rho/3}\Sig$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) At every stage the number of edges of $G[S']$ is at least $j^{1-\rho/2}(|S'|-|T|)$. It is also at most
\[
 \tfrac12\ind^\T A_{S',S'}\ind\le\tfrac12\Bigl(j^{1-\rho}|S'|+\frac jN|S'|^2\Bigr)\le j^{1-\rho}|S'|\qquad\text{if }|S'|\le2\bar M,
\]
by \eqref{eq:s21}, since then $|S'|/N\le2j^{-60\rho}\le j^{-\rho}$. So $|S'|-|T|\le j^{-\rho/2}|S'|$, that is, $|S'|\le(1-j^{-\rho/2})^{-1}|T|<2\bar M-1$, as long as $|S'|\le2\bar M$; since $S'$ grows by one vertex at a time, the bound $2\bar M$ is never exceeded. (If $T=\varnothing$, $S'=\varnothing$.)

(b) The norm of $\Bm_{C'}$ is at most that of $\Bm_C$. A vertex $v\in C'$ has at most $j^{1-\rho/2}$ neighbours in $S'$, by the definition of $S'$, and $r_v\le j^{1-6\rho}$ neighbours in $S$; the sum is at most $2j^{1-\rho/2}$. Finally $|[N]\setminus C'|\le n_S+|S'|\le3\bar M$.

(c) For $U,V\subset C$, $A_{U,V}=j(\Bm_C)_{U,V}+\frac jN\ind_U\ind_V^\T$ has norm at most $j^{1-\rho}+\frac jN\sqrt{|U||V|}$, and $\sqrt{N\cdot2\bar M}/N=\sqrt2\,j^{-30\rho}\le j^{-\rho}$.

(d) On $T$, $\rz_u\ge R^2/4$ by Lemma~\ref{lem:site}(c). On $\mathcal U$, $|\xi_u|\le R$; so the sum is at most $2R^2|\mathcal U|+2|T|\le4j^{-\rho/2}R^2|T|+2|T|\le(16j^{-\rho/2}+8R^{-2})\Sig$.
\end{proof}

\subsection{Factorisation}\label{ss:factor}
Put $\beta_u=\frac\sigma j(z_u-1)=\sqrt{pq/j}\,(z_u-1)$, so that $|\beta_u|\le j^{-1/2}$. By \eqref{eq:key} and $\al_u\xi_u=\sigma(z_u-1)$, for $u\in S'$ and $v\in C'$,
\begin{equation}\label{eq:halfkey}
 q+pz_uz_v=\al_v\bigl(\al_u+\beta_u\xi_v\bigr).
\end{equation}
In \eqref{eq:torus}, use \eqref{eq:halfkey} for the edges between $S'$ and $C'$ and \eqref{eq:key} for the edges of $G[C']$. Every $v\in C'$ receives the factor $\al_v^{j-r_v}$, one factor for each of its edges in $G[C]$. Hence, as the restriction to $\{|\xi_v|\le R\}$ turns $\Lm$ into $\Lm[\ind_{|\xi|\le R}]\,\LR$,
\begin{multline}\label{eq:JTbound}
 |\Tor_T|\le\bigl|\Lm[\ind_{|\xi|\le R}]\bigr|^{|C'|}\int_{\{z_{S'}\}}\prod_{u\in S'}\frac{\dif\phi_u}{2\pi\theta_0}\prod_{uu'\in G[S']}|q+pz_uz_{u'}|\\
 \times\Bigl|\bigotimes_{v\in C'}\bigl(f_vg_v\LR\bigr)\Bigl[\prod_{vv'\in G[C']}\Bigl(1+\frac{\xi_v\xi_{v'}}j\Bigr)\Bigr]\Bigr|,\qquad f_v=\prod_{u\in N_G(v)\cap S'}(\al_u+\beta_u\xi_v),
\end{multline}
where the integral is over the points $z_{S'}=(z_u)_{u\in S'}$ with $|\xi_u|>R$ on $T$ and $|\xi_u|\le R$ on $\mathcal U$. (The factors $z_u^{l_u-a}$, $u\in S'$, have modulus $1$.) By Lemma~\ref{lem:site}(c) and \eqref{eq:Rchoice} the first factor is $1+O(N^{-10})$; the same computation shows that for $T=\varnothing$ there is equality without absolute values.

From now on $z_{S'}$ is fixed in this domain. The constant $\eta_0\in(0,\frac1{10})$ of (C5) will be chosen below; \emph{constants $C$ do not depend on $\eta_0$}, while the thresholds $j_0$ may depend on it. Let
\[
 \XX=\{u\in T:\ |\al_u|<\eta_0\}\quad\text{(\emph{extreme} sites)},\qquad S'_{\mathrm m}=S'\setminus\XX\quad\text{(\emph{moderate} sites)}.
\]
If $|\al_u|<\eta_0$, then $z_u$ is close to $-1$ and $p$ close to $\frac12$. On $\mathcal U$, $|\al_u|\ge\frac12$. For a moderate $u$, by Lemma~\ref{lem:site}(a),
\begin{equation}\label{eq:modfield}
 |\xi_u|^2=\frac{2\rz_u}{|\al_u|^2}\le\frac{2\rz_u}{\eta_0^2}\le\frac j{\eta_0^2},\qquad\text{since}\quad\rz_u\le2aq=2jpq\le\frac j2 .
\end{equation}
For $u\in S'$ let $\deg_{C'}(u)$ be the number of its neighbours in $C'$. Taking out of $f_v$ the factors $\al_u$ of the moderate sites, we get $f_vg_v=\Psi_v\prod_{u\in N(v)\cap S'_{\mathrm m}}\al_u$ with
\begin{equation}\label{eq:Psi}
 \Psi_v=g_v\prod_{u\in N(v)\cap S'_{\mathrm m}}\Bigl(1+\frac{\xi_u\xi_v}j\Bigr)\prod_{u\in N(v)\cap\XX}(\al_u+\beta_u\xi_v),
\end{equation}
and, as $|\al_u|\le\e^{-\rz_u/j}$,
\begin{equation}\label{eq:modgain}
 \prod_{v\in C'}\prod_{u\in N(v)\cap S'_{\mathrm m}}|\al_u|\le\exp\Bigl(-\sum_{u\in S'_{\mathrm m}}\frac{\rz_u\deg_{C'}(u)}j\Bigr).
\end{equation}

\subsection{The perturbations}\label{ss:IIIdata}
For $v\in C'$ put $k_v=|N(v)\cap\XX|$,
\begin{equation}\label{eq:gammakappa}
 \gamma'_v=\frac1j\sum_{u\in N(v)\cap S'_{\mathrm m}}\xi_u,\quad\gamma''_v=\frac{l_v-pr_v}\sigma,\quad\gamma_v=\gamma'_v+\gamma''_v,\quad
 \kappa_v=\frac{l_v+p^2r_v}a+\sum_{u\in N(v)\cap S'_{\mathrm m}}\frac{|\xi_u|^2}{j^2} .
\end{equation}

\begin{lemma}\label{lem:IIIdata}
There are constants $C_7$ and $C$, independent of $\eta_0$, such that the following holds for $j\ge j_0(\eta_0)$. Let
\[
 C_{\mathrm m}=\{v\in C':\ k_v=0,\ C_7(|\gamma_v|+\kappa_v)\le c_3\},\qquad J=C'\setminus C_{\mathrm m},
\]
$d_v=C_7(|\gamma_v|+\kappa_v)$ on $C_{\mathrm m}$, $d_v=0$ on $J$, and $A_v=C(2\eta_0)^{k_v}\e^{C|\gamma'_v|^2}$ on $J$. Then:
\begin{enumerate}
\item[(a)] these are data for $(\Psi_v)_{v\in C'}$ in the sense of \eqref{eq:data}, for the set $C'$;
\item[(b)] for $|x|\le c_0$ and $v\in C_{\mathrm m}$, $\mu_v(x)=\Pm_x[\Psi_v]$ satisfies $|\mu_v(x)|\le\exp\bigl(|m(x)||\gamma_v|+C(|\gamma_v|^2+\kappa_v)\bigr)$;
\item[(c)] for every $C_{10}\ge1$ there is $C_8$, independent of $\eta_0$, with
\[
 \prod_{v\in J}(C_{10}A_v)\le(C_8\eta_0)^{\sum_{v\in C'}k_v}\,\exp\Bigl(C_8\sum_{v\in C'}\bigl(|\gamma'_v|^2+|\gamma''_v|^2\bigr)\Bigr).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
On the support of $\LR$, $|\xi|\le R$. By Lemma~\ref{lem:site}(a), with $\xi=\xi_v$,
\begin{equation}\label{eq:gform}
 g_v=\Bigl(1+\frac{q\xi}\sigma\Bigr)^{l_v}\Bigl(1-\frac{p\xi}\sigma\Bigr)^{r_v-l_v},\qquad|g_v|=|\al_v|^{-r_v}=\Bigl(1+\frac{|\xi|^2}j\Bigr)^{r_v/2}\le\e^{w_v|\xi|^2/2}\le\e^{j^{-6\rho}|\xi|^2} .
\end{equation}
Here $R/\sigma\le2j^{-19\rho}$ is small, and, by \eqref{eq:modfield}, $|\xi_u\xi/j|\le R/(\eta_0\sqrt j)$ is small for moderate $u$. Also, by Lemma~\ref{lem:closure}(b) and \eqref{eq:modfield},
\begin{equation}\label{eq:kappasmall}
 \sum_{u\in N(v)\cap S'_{\mathrm m}}\frac{|\xi_u|^2}{j^2}\le j^{1-\rho/2}\cdot\frac j{\eta_0^2j^2}=\frac{j^{-\rho/2}}{\eta_0^2},\qquad\frac{p^2r_v}a=\frac{pr_v}j\le j^{-6\rho}.
\end{equation}

\emph{Sites with $k_v=0$.} Expanding the logarithms, with $0\le l_v\le r_v$ and $\frac{l_vq^2+(r_v-l_v)p^2}{\sigma^2}\le2\,\frac{l_v+p^2r_v}a$,
\begin{equation}\label{eq:Psiexp}
 \Psi_v=\exp\bigl(\gamma_v\xi+\mathsf e_v(\xi)\bigr),\qquad|\mathsf e_v(\xi)|\le C\kappa_v|\xi|^2,
\end{equation}
because the coefficient of $\xi$ coming from $g_v$ is $\frac{l_vq-(r_v-l_v)p}\sigma=\frac{l_v-pr_v}\sigma=\gamma''_v$. Let $C_7(|\gamma_v|+\kappa_v)\le c_3\le1$ with $C_7$ large. Then $|\Psi_v-1|\le(|\gamma_v||\xi|+C\kappa_v|\xi|^2)\e^{|\gamma_v||\xi|+C\kappa_v|\xi|^2}\le C(|\gamma_v|+\kappa_v)\e^{|\xi|^2/80}$, and \eqref{eq:expmoment} gives $\int|\Psi_v-1|\e^{|\xi|^2/40}|\dif\LR|\le d_v$ if $C_7$ is large. This proves (a) on $C_{\mathrm m}$. For (b), $\Psi_v=1+\gamma_v\xi+O\bigl((|\gamma_v|^2+\kappa_v)\e^{|\xi|^2/80}\bigr)$ and $\Pm_x[1]=1$, $\Pm_x[\xi]=m(x)$, so $|\mu_v(x)|\le1+|m(x)||\gamma_v|+C(|\gamma_v|^2+\kappa_v)$.

\emph{Sites of $J$.} For $u\in\XX$, $|\al_u+\beta_u\xi|\le\eta_0+Rj^{-1/2}\le2\eta_0$. The product over the moderate sites is $\exp(\gamma'_v\xi+\mathsf e'_v(\xi))$ with $|\mathsf e'_v(\xi)|\le Cj^{-\rho/2}\eta_0^{-2}|\xi|^2$, by \eqref{eq:kappasmall}. With \eqref{eq:gform}, for $j\ge j_0(\eta_0)$,
\[
 |\Psi_v|\le(2\eta_0)^{k_v}\e^{|\gamma'_v||\xi|+|\xi|^2/200}\le(2\eta_0)^{k_v}\e^{C|\gamma'_v|^2}\e^{|\xi|^2/100},
\]
and \eqref{eq:expmoment} gives $\int|\Psi_v|\e^{|\xi|^2/40}|\dif\LR|\le A_v$, with a constant which does not depend on $\eta_0$. This completes (a).

(c) If $v\in J$ and $k_v\ge1$, then $C_{10}A_v\le C_{10}C(2\eta_0)^{k_v}\e^{C|\gamma'_v|^2}\le(C_8\eta_0)^{k_v}\e^{C_8|\gamma'_v|^2}$. Let $v\in J$ and $k_v=0$. Then $|\gamma_v|+\kappa_v>c_3/C_7$. By \eqref{eq:kappasmall}, for $j\ge j_0(\eta_0)$, either $|\gamma_v|\ge c'$ or $l_v\ge c'a$, with $c'=c_3/(4C_7)$. In the first case $|\gamma'_v|\ge\frac{c'}2$ or $|\gamma''_v|\ge\frac{c'}2$. In the second case $pr_v=aw_v\le\frac{c'}2a$ for $j\ge j_0$, so $\gamma''_v\ge\frac{c'a}{2\sigma}\ge\frac{c'}2$. In all cases $|\gamma'_v|^2+|\gamma''_v|^2\ge\frac{c'^2}4$, and $C_{10}A_v\le C_{10}C\e^{C|\gamma'_v|^2}\le\exp(C_8(|\gamma'_v|^2+|\gamma''_v|^2))$.
\end{proof}

\emph{Choice of $\eta_0$.} Let $C_8$ be the constant of Lemma~\ref{lem:IIIdata}(c) when $C_{10}$ is the larger of the constants $C$ of Corollary~\ref{cor:centre} and of \eqref{eq:far}. These constants depend on $\rho_2$, $c_0$, $C_0$, $\kappa_0$, $c_1$ and $c_2$, not on $\eta_0$. We fix $\eta_0\in(0,\frac1{10})$ with $C_8\eta_0\le\e^{-1/2}$. As $\sum_{v\in C'}k_v=\sum_{u\in\XX}\deg_{C'}(u)$ and $\rz_u\le\frac j2$,
\begin{equation}\label{eq:extgain}
 (C_8\eta_0)^{\sum_vk_v}\le\exp\Bigl(-\frac12\sum_{u\in\XX}\deg_{C'}(u)\Bigr)\le\exp\Bigl(-\sum_{u\in\XX}\frac{\rz_u\deg_{C'}(u)}j\Bigr),
\end{equation}
which has the same form as \eqref{eq:modgain}: the extreme sites gain at least what the moderate ones do.

\begin{lemma}\label{lem:sums}
For $j\ge j_0(\eta_0)$,
\begin{align*}
 \sum_{v\in C'}|\gamma'_v|^2&\le j^{-\rho}\Sig,&\sum_{v\in C'}|\gamma'_v|&\le j^{-\rho/4}\Sig,\\
 \sum_{v\in C'}\kappa_v&\le2n_S+j^{-\rho}\Sig,&\sum_{v\in C'}|\gamma''_v|&\le4\sqrt a\,n_S .
\end{align*}
Moreover $d_v\ne0$ for at most $j(n_S+|S'|)$ sites $v\in C'$.
\end{lemma}

\begin{proof}
Let $y\in\C^{S'}$ have the entries $\xi_u$ for $u$ moderate and $0$ on $\XX$. By \eqref{eq:modfield} and Lemma~\ref{lem:closure}(d), $|y|^2\le\frac2{\eta_0^2}\Sig+j^{-\rho/3}\Sig\le\frac3{\eta_0^2}\Sig$. As $\gamma'=\frac1jA_{C',S'}y$, Lemma~\ref{lem:closure}(c) gives $\sum|\gamma'_v|^2\le4j^{-2\rho}|y|^2\le j^{-\rho}\Sig$ for $j\ge j_0(\eta_0)$. Each $u\in S'$ has at most $j$ neighbours, so $\sum_v|\gamma'_v|\le\sum_u|y_u|\le\frac1R\sum_{u\in T}|y_u|^2+R|\mathcal U|\le j^{-\rho/4}\Sig$, and $\sum_v\sum_{u\in N(v)}\frac{|y_u|^2}{j^2}\le\frac{|y|^2}j\le j^{-\rho}\Sig$. By \eqref{eq:demandsum} and $\sum_vr_v\le jn_S$, $\sum_v\frac{l_v+p^2r_v}a\le n_S+pn_S\le2n_S$ and $\sum_v|\gamma''_v|\le\frac{an_S+pjn_S}\sigma=\frac{2an_S}\sigma\le4\sqrt a\,n_S$. Finally, if $d_v\ne0$, then $v$ has a neighbour in $S\cup S'$, because $l_v\le r_v$.
\end{proof}

\subsection{The energy of the closure}\label{ss:energyS}
\begin{lemma}\label{lem:energyS}
For $j\ge j_0$,
\[
 \prod_{uu'\in G[S']}|q+pz_uz_{u'}|\cdot\exp\Bigl(-\sum_{u\in S'}\frac{\rz_u\deg_{C'}(u)}j\Bigr)\le\exp\bigl(-(1-j^{-\rho/2})\sum_{u\in S'}\rz_u\bigr).
\]
\end{lemma}

\begin{proof}
Put $\tau_u=1-\cos\phi_u=\frac{\rz_u}{aq}$ and $\varsigma_u=\sin\phi_u$. Then $1-\cos(\phi_u+\phi_{u'})=\tau_u+\tau_{u'}-\tau_u\tau_{u'}+\varsigma_u\varsigma_{u'}$. Let $\deg_{S'}(u)$ be the degree in $G[S']$. As $\tau_u^2\le2\tau_u$ and $\varsigma_u^2=\tau_u(2-\tau_u)\le2\tau_u$, Lemma~\ref{lem:closure}(c) gives
\[
 \sum_{uu'\in G[S']}\bigl(1-\cos(\phi_u+\phi_{u'})\bigr)=\sum_u\tau_u\deg_{S'}(u)-\tfrac12\tau^\T A_{S',S'}\tau+\tfrac12\varsigma^\T A_{S',S'}\varsigma\ge\sum_u\tau_u\bigl(\deg_{S'}(u)-4j^{1-\rho}\bigr).
\]
Since $|q+pz_uz_{u'}|\le\exp(-pq(1-\cos(\phi_u+\phi_{u'})))$ and $pq\tau_u=\rz_u/j$, the left side of the lemma is at most $\exp(-\sum_u\rz_u(\frac{\deg_{S'}(u)+\deg_{C'}(u)}j-4j^{-\rho}))$, and $\deg_{S'}(u)+\deg_{C'}(u)=j-r_u\ge j(1-j^{-6\rho})$.
\end{proof}

\subsection{The other sites, for a fixed configuration on the closure}\label{ss:IIIsites}
Put
\begin{equation}\label{eq:cost}
 \mathsf c=n_S+an_Sj^{-60\rho}+\sum_{v\in C'}|\gamma''_v|^2 .
\end{equation}

\begin{proposition}\label{prop:IIIsites}
For $j\ge j_0$, every $T$ with $|T|\le\bar M$ and every $z_{S'}$ in the domain of \eqref{eq:JTbound},
\[
 \Bigl|\bigotimes_{v\in C'}(\Psi_v\LR)\Bigl[\prod_{vv'\in G[C']}\Bigl(1+\frac{\xi_v\xi_{v'}}j\Bigr)\Bigr]\Bigr|\le C\,I_0\,\e^{C\mathsf c+j^{-\rho/5}\Sig}\,\exp\Bigl(-\sum_{u\in\XX}\frac{\rz_u\deg_{C'}(u)}j\Bigr).
\]
If $n_S=0$ and $T=\varnothing$, the left side without the modulus is $I_0(1+O(N^{-4}))$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:collective} the left side is $\bigl|\sqrt{\frac N{2\pi}}\int_\R\e^{-Nx^2/2}\,\Wc_{C'}(x;\Psi_v\Pm)\dif x\bigr|$. Let
\[
 \Lambda=\sum_{v\in C'}\bigl(|\gamma_v|^2+\kappa_v\bigr)\le C\bigl(\mathsf c+j^{-\rho}\Sig\bigr),
\]
by Lemma~\ref{lem:sums}. Since $d_v\le1$ and $\kappa_v\le C$, $|d|^2\le C\Lambda$.

\emph{The part $|x|\le c_0$.} By Lemma~\ref{lem:closure}(b), \eqref{eq:zf-standing} holds for $C'$. We apply Corollary~\ref{cor:centre} to $C'$ and the data of Lemma~\ref{lem:IIIdata}, with $n'=|[N]\setminus C'|=n_S+|S'|$. Its terms are bounded as follows; $|m(x)|\le C|x|+CN^{-100}$, and the terms with $N^{-100}$ contribute $O(N^{-50})$.
\begin{itemize}
\item By Lemma~\ref{lem:IIIdata}(b), $\prod_{C_{\mathrm m}}|\mu_v(x)|\le\exp(|m(x)|\sum|\gamma_v|+C\Lambda)$.
\item By Lemma~\ref{lem:IIIdata}(c) and \eqref{eq:extgain}, $\prod_J(CA_v)\le\exp(-\sum_\XX\rz_u\deg_{C'}(u)/j)\,\exp(C\Lambda')$ with $\Lambda'=\sum(|\gamma'_v|^2+|\gamma''_v|^2)\le\mathsf c+j^{-\rho}\Sig$.
\item $\frac1j\|d\|_1\le\frac1j\sum_{d_v\ne0}(1+d_v^2)\le n_S+|S'|+C\Lambda$, by Lemma~\ref{lem:sums}.
\item $|m(x)|(n'+\|d\|_1)\le C|x|\bigl(n'+\sum|\gamma_v|+\sum\kappa_v\bigr)+O(N^{-50})$.
\item $d^\T K'd\le\|K'\||d|^2\le C\Lambda$.
\item By Lemma~\ref{st:XVII.2} and \eqref{eq:s42}, $|\Wc_{C'}(x;\Pm)|\le2\,\e^{\Sp(x)+Cn'(j^{-1}+x^2)}$.
\end{itemize}
Here $\sum|\gamma_v|\le j^{-\rho/4}\Sig+4\sqrt an_S$ and $|S'|\le j^{-\rho/3}\Sig$, by Lemmas~\ref{lem:sums} and~\ref{lem:closure}(d), and $|x|\le1$. So, for $j\ge j_0$,
\[
 \e^{-Nx^2/2}|\Wc_{C'}(x;\Psi_v\Pm)|\le C\,\e^{\varphi(x)+C\sqrt a\,n_S|x|}\,\e^{C\mathsf c+\frac12j^{-\rho/5}\Sig}\,\exp\Bigl(-\sum_\XX\frac{\rz_u\deg_{C'}(u)}j\Bigr).
\]
Let $x^*$ be the maximum point of $\varphi$ (Lemma~\ref{lem:central}), $|x^*|\le C/j$. As $\varphi''\le-N$, $\varphi(x)\le\varphi(x^*)-\frac N2(x-x^*)^2$; with $\beta=C\sqrt a\,n_S$, $\beta|x|\le\beta|x^*|+\beta|x-x^*|$ and $\beta y\le\frac{Ny^2}4+\frac{\beta^2}N$,
\[
 \sqrt{\frac N{2\pi}}\int_{-c_0}^{c_0}\e^{\varphi(x)+\beta|x|}\dif x\le C\,\e^{\varphi(x^*)+\beta|x^*|+\beta^2/N}\le C\,I_0\exp\Bigl(C\frac{\sqrt a\,n_S}j+C\frac{an_S^2}N\Bigr)\le C\,I_0\,\e^{C\mathsf c},
\]
by Lemma~\ref{lem:central}(b) and $n_S\le Nj^{-60\rho}$.

\emph{The part $|x|\ge c_0$.} Apply Lemma~\ref{lem:far} to $C'$, $R_0=R$: $R^4=j^{124\rho}\le j^{1/2}$, $R^2\le\sigma^2/2500$, and $a$ and $R$ are as large as we like for $j\ge j_0$. So \eqref{eq:far} holds for all $|x|\ge c_0$. With $\sum d_v^2\le C\Lambda$ and Lemma~\ref{lem:IIIdata}(c), the contribution is at most
\[
 C\sqrt N\,\e^{-\kappa_0N}\,\e^{C\Lambda+C\Lambda'}\exp\Bigl(-\sum_\XX\frac{\rz_u\deg_{C'}(u)}j\Bigr),
\]
and $C\sqrt N\,\e^{-\kappa_0N}\le N^{-5}I_0$ by Lemma~\ref{lem:central}(c). The sum of the two parts gives the claim.

\emph{The homogeneous case.} If $n_S=0$ and $T=\varnothing$, then $C'=[N]$, $l=0$ and $\Psi_v=1$. By Lemma~\ref{st:XVII.2}, the part $|x|\le c_0$ is $I_0(1+O(N^{-5}))$, and the other part is at most $N^{-5}I_0$.
\end{proof}

\subsection{Summation}\label{ss:sumT}
\begin{proposition}\label{prop:IIImain}
In regime (III), if $S=\varnothing$, then $cZ_a(G)/B(j,a)=2I_0(1+O(N^{-4}))$. In general
\begin{equation}\label{eq:s72}
 \Tor(l)\le C\,I_0\exp\Bigl(C\Bigl[n_S+an_Sj^{-60\rho}+\sum_{v\in C}\frac{(l_v-pr_v)^2}{\sigma^2}\Bigr]\Bigr).
\end{equation}
\end{proposition}

\begin{proof}
Let $T\ne\varnothing$, $|T|\le\bar M$. Insert in \eqref{eq:JTbound} the factorisation \eqref{eq:Psi}, the gain \eqref{eq:modgain}, Proposition~\ref{prop:IIIsites} and Lemma~\ref{lem:energyS}. The factors of the moderate and of the extreme sites together are $\exp(-\sum_{u\in S'}\rz_u\deg_{C'}(u)/j)$. So
\[
 |\Tor_T|\le C\,I_0\,\e^{C\mathsf c}\int\prod_{u\in S'}\frac{\dif\phi_u}{2\pi\theta_0}\,\exp\bigl(-(1-2j^{-\rho/5})\sum_{u\in T}\rz_u-(1-j^{-\rho/2})\sum_{u\in\mathcal U}\rz_u\bigr).
\]
The integral is a product. By Lemma~\ref{lem:site}(b), a site of $\mathcal U$ contributes at most $C$. On $T$, $\rz_u\ge R^2/4$, and a site contributes at most
\[
 \int_{\{\rz\ge R^2/4\}}\sigma\,\e^{-0.9\rz}\dif\phi\le\e^{-R^2/8}\int\sigma\,\e^{-0.4\rz}\dif\phi\le C\,\e^{-R^2/8}.
\]
As $|\mathcal U|\le|T|$, $|\Tor_T|\le C\,I_0\,\e^{C\mathsf c}(C^2\e^{-R^2/8})^{|T|}\le C\,I_0\,\e^{C\mathsf c}\,\e^{-R^2|T|/10}$ for $j\ge j_0$. In $\mathsf c$ we bound the sum over $C'$ by the sum over $C$. The set $S'$ is determined by $T$, so
\[
 \sum_{T\ne\varnothing}|\Tor_T|\le C\,I_0\,\e^{C\mathsf c}\bigl[(1+\e^{-R^2/10})^N-1\bigr]\le N^{-10}I_0\,\e^{C\mathsf c},
\]
because $R^2=j^{62\rho}$ is larger than any multiple of $\log N$ for $N\ge N_0$. For $T=\varnothing$, $S'=\varnothing$ and $\Sig=0$; Proposition~\ref{prop:IIIsites} gives $|\Tor_\varnothing|\le C\,I_0\,\e^{C\mathsf c}$, and $\Tor_\varnothing=I_0(1+O(N^{-4}))$ if $S=\varnothing$, in which case $\mathsf c=0$. With Lemma~\ref{lem:peak} and $\e^{-N}\le N^{-5}I_0$, both claims follow.
\end{proof}

\subsection{Reinsertion of the removed vertices}\label{ss:IIIreinsert}
\begin{lemma}\label{lem:binomial}
For every constant $C$ there are $C'$ and $j_0$ such that, in regime (III) and for $j\ge j_0$, if $v\in C$ and $l_v$ has the law $\Bin(r_v,p)$, then
\[
 \E\bigl[\e^{C(l_v-pr_v)^2/\sigma^2}\,\ind_{\{l_v\le a\}}\bigr]\le1+C'w_v .
\]
\end{lemma}

\begin{proof}
Write $r=r_v$, $w=w_v$, $l=l_v$, $y=pr=aw\le aj^{-6\rho}$ and $\mathsf Y=(l-y)^2/\sigma^2$. Then $\E\mathsf Y=rpq/\sigma^2=r/j=w$. As $\e^s\le1+s\e^s$ for $s\ge0$, it suffices to show that $\E[\mathsf Y\e^{C\mathsf Y}\ind_{l\le a}]\le C'w$. We may assume $r\ge1$. Let $H\ge2$ be a large constant, depending on $C$.

\emph{(i) $H\max(y,1)\le l\le a$.} Then $0\le l-y\le l$ and $\mathsf Y\le l^2/\sigma^2\le2l^2/a\le2l$. Since $\PP(l_v=k)\le\binom rkp^k\le(\e y/k)^k\le\frac{\e y}k(\e/H)^{k-1}$ for $k\ge H\max(y,1)$, this range contributes at most
\[
 \sum_{k\ge1}\frac{2k^2}a\,\e^{2Ck}\,\frac{\e y}k\Bigl(\frac\e H\Bigr)^{k-1}\le C'\frac ya=C'w,
\]
if $H\ge\e^{2C+3}$.

\emph{(ii) $y\ge1$ and $l<Hy$.} Put $\mathsf Z=(l-y)^2/y$, so that $\mathsf Y=\frac y{\sigma^2}\mathsf Z$ with $\frac y{\sigma^2}=\frac wq\le2w\le2j^{-6\rho}$. By Bernstein's inequality, $\PP(|l-y|\ge t)\le2\e^{-t^2/(2y+2t/3)}\le2\e^{-t^2/(C_Hy)}$ for $t\le Hy$. Hence $\E[\mathsf Z\,\e^{2Cj^{-6\rho}\mathsf Z}\ind_{l<Hy}]\le C'$ for $j\ge j_0$, and this range contributes at most $2w\cdot C'$.

\emph{(iii) $y<1$ and $l<H$.} Then $\mathsf Y\le H^2/\sigma^2\le2H^2/a\le1$ for $j\ge j_0$, and this range contributes at most $\e^C\E\mathsf Y=\e^Cw$.
\end{proof}

\begin{proposition}\label{prop:IIIout}
In regime (III), for every outcome without failure and with $n_S>0$,
\[
 \frac{cZ_a(G)}{B(j,a)}\le I_0\exp\bigl(C\,n_S\log j+C\,an_Sj^{-60\rho}\bigr).
\]
For every $j$-regular graph $G$ and $1\le a\le j/2$, $cZ_a(G)/B(j,a)\le\theta_0^{-N}\le(3\sqrt a)^N$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:formula}(a),(c), $cZ_a(G)/B(j,a)=\theta_0^{-N}\PP(\text{all degrees are }a)$ when each edge of $G$ is kept independently with probability $p$. This gives the second claim, by Lemma~\ref{lem:site}(b). For the first one, let $l_v$ be the number of kept edges from $v\in C$ to $S$. The variables $l_v$ are independent of each other and of the edges of $G[C]$, and $l_v$ has the law $\Bin(r_v,p)$. If all degrees are $a$, then $l_v\le a$, $\sum_vl_v\le an_S$, and every $v\in C$ has degree $a-l_v$ in the kept part of $G[C]$. So
\[
 \frac{cZ_a(G)}{B(j,a)}\le\theta_0^{-n_S}\,\E\Bigl[\Tor(l)\,\ind_{\{l\le a,\ \sum_vl_v\le an_S,\ \sum_v(a-l_v)\text{ even}\}}\Bigr],
\]
by Lemma~\ref{lem:formula}(a); the parity condition may be added because $\Tor(l)$ would otherwise be $0$. Insert \eqref{eq:s72} and Lemma~\ref{lem:binomial}, and use the independence of the $l_v$ and $\sum_vw_v\le n_S$:
\[
 \frac{cZ_a(G)}{B(j,a)}\le(3\sqrt a)^{n_S}\,C\,I_0\,\e^{C(n_S+an_Sj^{-60\rho})}\prod_{v\in C}(1+C'w_v)\le I_0\exp\bigl(Cn_S\log j+Can_Sj^{-60\rho}\bigr).\qedhere
\]
\end{proof}

\subsection{End of the proof of the local estimate}\label{ss:IIIproof}
\emph{Regime (III).} Let $\varepsilon_2=\frac14\min(\rho,\omega)$ with $\rho=\rho_2$, $\omega=\omega_2$, and $\lambda=j^{1+\varepsilon_2}/a$, so that
\begin{equation}\label{eq:lambdaIII}
 2j^{\varepsilon_2}\le\lambda\le j^{1+\varepsilon_2-100\rho}.
\end{equation}
We show that
\begin{equation}\label{eq:IIIresult}
 \E_{\mu_j}|X-1|\le\frac Cj,\qquad\frac1\lambda\log\E_{\mu_j}X^\lambda\le\frac Cj .
\end{equation}
Let $G$ have the law $\mu_j$, and let $\mathcal G$ be the event that the cleaning does not fail and $S=\varnothing$. Put $Y=C_Y(\Dev+\frac1j)$ with $C_Y$ large. By \eqref{eq:s43}, $2I_0=c\,\e^{u(a)/N+O(\Dev+j^{-3/2})}$ for every $G$.

\emph{(i) No removal.} On $\mathcal G$, Proposition~\ref{prop:IIImain} gives $|\log X|\le Y$.

\emph{(ii) Moments of $Y$.} Put $\Lambda_0=2C_Yj^{1+\omega}$. By Proposition~\ref{prop:patterns}, $\E\e^{\Lambda_0\Dev}\le C$. For $0\le\lambda'\le2\lambda$ we have $\lambda'C_Y\le\Lambda_0$, and by Jensen's inequality
\begin{equation}\label{eq:momY}
 \log\E\e^{\lambda'Y}\le\frac{C_Y\lambda'}j+\frac{\lambda'C_Y}{\Lambda_0}\log\E\e^{\Lambda_0\Dev}\le\frac{C\lambda'}j .
\end{equation}
Also $\E[|X-1|;\mathcal G]\le\E[Y\e^Y]\le\frac Cj$, since $\E\Dev^2\le Cj^{-2-2\omega}$ and $\E\e^{2Y}\le C$.

\emph{(iii) No failure and $n_S>0$.} By Proposition~\ref{prop:IIIout}, $\lambda\log X\le\lambda Y+C\lambda n_S\log j+C\lambda an_Sj^{-60\rho}$. By \eqref{eq:lambdaIII}, $\lambda n_S\log j\le n_Sj^{1+\varepsilon_2-100\rho}\log j$ and $\lambda an_Sj^{-60\rho}=n_Sj^{1+\varepsilon_2-60\rho}$, and $\mathsf L_S\ge n_Sj^{1-6\rho}$. So $\lambda\log X\le\lambda Y+\frac12\mathsf L_S$ for $j\ge j_0$, and as in Section~\ref{ss:IIproof}
\[
 \E[X^\lambda;\,G\notin\Bad,\,n_S>0]\le\bigl(\E\e^{2\lambda Y}\bigr)^{1/2}\bigl(\E[\e^{\mathsf L_S};\,G\notin\Bad,\,n_S>0]\bigr)^{1/2}\le C\e^{-j^{1-7\rho}/2},
\]
because $\lambda/j\le j^{\varepsilon_2}/a\le1$.

\emph{(iv) Failure.} For every $G$, $\log X\le N\log(3\sqrt a)+1$, so $\lambda\log^+X\le CNj^{1+\varepsilon_2-100\rho}\log j\le\frac12Nj^{1-70\rho}$, and \eqref{eq:Pfail} gives $\E[X^\lambda;\Bad]\le N^{-10}$.

\emph{(v) Conclusion.} $\E X^\lambda\le\e^{C\lambda/j}+C\e^{-j^{1-7\rho}/2}+N^{-10}\le\e^{C\lambda/j+2N^{-9}}$ for $N\ge N_0$, and $\frac{N^{-9}}\lambda\le\frac1j$; this is the second bound of \eqref{eq:IIIresult}. As $|X-1|\le2+X^\lambda$ and $\PP(\mathcal G^c)\le2\e^{-j^{1-7\rho}}$, the first one follows from (ii)--(iv).

Since $a>j^\zeta$, $\frac1j\le\frac aj\,j^{-\zeta}$. So \eqref{eq:IIIresult} implies \eqref{eq:LU} in regime (III) for every $\varepsilon\le\min(\varepsilon_2,\zeta)$, by the monotonicity of $s\mapsto\frac1s\log\E X^s$.

\emph{Regime (I).} Apply Theorem~\ref{thm:BDlocal} with $\Delta=a_1$. As $a\ge1$, $j^{-1-\omega_0}\le\frac aj\,j^{-\varepsilon}$ for $\varepsilon\le\omega_0$, and $\frac1{\lambda_0}\log\E X^{\lambda_0}\le Cj^{-1-\omega_0}$; by monotonicity \eqref{eq:LU} holds for $\varepsilon\le\varepsilon_0$.

\emph{End of the proof.} Take $\varepsilon=\min(\varepsilon_0,\varepsilon_1,\varepsilon_2)$, $K$ the largest of the constants obtained, and $N_0$ large enough. The regimes cover all $1\le a\le j/2$, and all the constants are absolute. \qed

\section{Exact values for small orders}\label{sec:numerics}

Table~\ref{tab:exact} compares \eqref{eq:main} with exact values of $R(\dd)$. The numbers $R(1,\dots,1)$ for $N=10,12,14$ are the known numbers of one-factorizations of $K_N$ (sequence A000438 of the OEIS, as quoted in \cite{OF}) multiplied by $(N-1)!$; the other values were computed in exact integer arithmetic, by eliminating the vertices one at a time. On six lists with $N\le8$ the result was checked with a second program, which enumerates the factors. Table~\ref{tab:X} gives the empirical mean and standard deviation of $\log X_{j,a}(G)$ for a few random $j$-regular graphs $G$, where $Z_a(G)$ is computed exactly, for values of $a$ up to $j/2$. The graphs are obtained from a circulant graph by random switchings, and the number of switchings is heuristic. The two programs run in less than a minute and are distributed with the article.

\begin{table}[ht]
\centering\small
\begin{tabular}{rlrrrr}
\toprule
$N$ & $\dd$ & $\frac1N\sum_iu(d_i)$ & $\log(R/\Phi)$ & difference & $N\times{}$difference\\
\midrule
8 & $1^7$ & $-0.1458$ & $-0.0314$ & $+0.1145$ & $+0.916$\\
10 & $1^9$ & $-0.1500$ & $-0.1873$ & $-0.0373$ & $-0.373$\\
12 & $1^{11}$ & $-0.1528$ & $-0.1607$ & $-0.0079$ & $-0.095$\\
14 & $1^{13}$ & $-0.1548$ & $-0.1641$ & $-0.0094$ & $-0.131$\\
9 & $2^4$ & $-0.0926$ & $-0.0973$ & $-0.0047$ & $-0.043$\\
9 & $2^2,4$ & $-0.0718$ & $-0.0666$ & $+0.0052$ & $+0.046$\\
10 & $3^3$ & $-0.0667$ & $-0.0608$ & $+0.0058$ & $+0.058$\\
10 & $1,4^2$ & $-0.0625$ & $-0.0538$ & $+0.0087$ & $+0.087$\\
10 & $2,3,4$ & $-0.0660$ & $-0.0595$ & $+0.0065$ & $+0.065$\\
11 & $2,4^2$ & $-0.0606$ & $-0.0533$ & $+0.0073$ & $+0.081$\\
11 & $2^2,6$ & $-0.0593$ & $-0.0499$ & $+0.0094$ & $+0.104$\\
12 & $1,5^2$ & $-0.0528$ & $-0.0427$ & $+0.0100$ & $+0.121$\\
12 & $2,3,6$ & $-0.0556$ & $-0.0468$ & $+0.0087$ & $+0.105$\\
12 & $3,4^2$ & $-0.0567$ & $-0.0495$ & $+0.0072$ & $+0.087$\\
12 & $2^3,5$ & $-0.0715$ & $-0.0668$ & $+0.0047$ & $+0.057$\\
13 & $4^3$ & $-0.0529$ & $-0.0454$ & $+0.0075$ & $+0.098$\\
13 & $2,4,6$ & $-0.0518$ & $-0.0432$ & $+0.0087$ & $+0.113$\\
\bottomrule
\end{tabular}
\caption{Exact values. Here $d^k$ means $k$ factors of degree $d$, and the difference is $\log(R/\Phi)-\frac1N\sum_iu(d_i)$.}\label{tab:exact}
\end{table}

\begin{table}[ht]
\centering\small
\begin{tabular}{rrrrrr}
\toprule
$N$ & $j$ & $a$ & graphs & mean of $\log X_{j,a}$ & standard deviation\\
\midrule
12 & 6 & 1 & 30 & $+0.0031$ & $0.0248$\\
12 & 6 & 2 & 30 & $-0.0087$ & $0.0216$\\
12 & 6 & 3 & 30 & $+0.0020$ & $0.0229$\\
13 & 6 & 2 & 20 & $-0.0053$ & $0.0167$\\
14 & 6 & 3 & 10 & $+0.0009$ & $0.0239$\\
14 & 8 & 2 & 8 & $+0.0004$ & $0.0065$\\
\bottomrule
\end{tabular}
\caption{The ratio $X_{j,a}$ for random regular graphs.}\label{tab:X}
\end{table}

These values agree with the constants in the formula. \emph{They have no asymptotic meaning}: the proof concerns values of $N$ which are out of reach, and the tables test neither the uniformity nor the rate of convergence. They show no growth of the fluctuations of $X_{j,a}$ with $a$, but the range is too small for a conclusion.

\section{Formal verification}\label{sec:formal}

\leanverified{} have been proved in Lean~4 with the library Mathlib (version \leanversion{} of both). The proofs have no unproved hypothesis: the results of the earlier articles that they need are taken from the formal developments of these articles, where they are proved. They use only the standard axioms \leanname{propext}, \leanname{Classical.choice} and \leanname{Quot.sound}. The code is in the folder \leanfolder{} of the repository \leanrepository; it contains copies of the parts of the earlier developments that are used, so that it can be checked on its own. \leansize{} \leanaudit{}

{\raggedright\setlength{\parindent}{12pt}%
All the statements are in the file \leanname{Challenge.lean}, which imports only Mathlib. The theorems are the following, in the namespace \leanname{AllFactors}.
\begin{itemize}
\raggedright
\item The conjecture of Hasheminezhad and McKay: \leanname{conjecture_explicit}. \emph{This statement uses no definition of the project}: the set of the factorizations and the approximation, in the form of \cite{HM}, are written out. It says that for every $\eps>0$ there are $\delta>0$ and $n_0$ such that the quotient of the two numbers differs from $1$ by at most $\eps$ for all $n\ge n_0$ and all lists $d_0,\dots,d_k$ with $k\le\delta n$. The theorem \leanname{conjecture} is the same result for sequences of lists with $k=o(n)$.
\item Theorem~\ref{thm:main}: \leanname{allLists}, in the form ``for every $\eps>0$ there is $N_0$'', and \leanname{allLists_explicit}, the same without definitions. The form with one sequence $\eta_N$ is \leanname{allText}, in \leanname{AllFactors/Final.lean}.
\item Corollary~\ref{cor:HM}: (a) is \leanname{sublinearLists}, in the equivalent form ``for every $\eps>0$ there are $\delta>0$ and $N_0$, for $r\le\delta N$'' (the form with one sequence $\eps_N$ is \leanname{sublinear_sequence}, in \leanname{AllFactors/ThreeFactorsFinal.lean}), and (b) is \leanname{ratioIff}. The theorem \leanname{linearLists} is a uniform form of the converse: for every $\delta>0$ there is $\eps>0$ such that $R(\dd)\le(1-\eps)\Phi(\dd)$ for $N\ge N_0$ and $r\ge\delta N$.
\item Corollary~\ref{cor:three}: \leanname{factorMean}, uniformly in the degrees, for both parities of $N$ and including $j=N-1$. The theorem \leanname{factorMeanConjecture} is Conjecture~1.6 of \cite{ISMZ} in its original form, and \leanname{factorMean_explicit} is the uniform form without definitions of the project.
\item Theorem~\ref{thm:LU}: \leanname{localUniform}, which also says that $j$-regular graphs exist.
\end{itemize}
\par}

The following is \emph{not} verified: the values in Tables~\ref{tab:exact} and~\ref{tab:X}; the bounds on the constants in Section~\ref{ss:limits}; and what is said about earlier work.

The formal proof follows the plan of the text, and the three regimes are the same. It differs from the text in the following points, so that it does not certify the text line by line. In particular, Lemmas~\ref{lem:IIfar}, \ref{st:IX.1}, \ref{st:IX.3} and~\ref{lem:binomial} are replaced in Lean by statements which are close to them and play the same part, but are not the same.
\begin{itemize}
\item In Section~\ref{sec:reduction}, the coupling is replaced by a subprobability on the partial lists of factors, and the integral which bounds the sum of the errors by sums over consecutive intervals of degrees. Corollary~\ref{cor:three} is deduced from Corollary~\ref{cor:HM}(a), for two and three factors.
\item The truncation of the site measure is continuous, and not sharp as in \eqref{eq:Rchoice}. Accordingly, the torus is not partitioned by indicator functions in Sections~\ref{sec:peak} to~\ref{sec:large}, but by a continuous partition of unity; a configuration may then contribute to several sets $T$, which does not change the estimates.
\item Lemma~\ref{lem:site}(f) is deduced from an exact recursion for the moments of the site measure, obtained by integration by parts.
\item In Section~\ref{sec:zerofree}, the logarithm is obtained from the absence of zeros by the theorem of Borel and Carath\'eodory, and not from a cluster sum. In Proposition~\ref{prop:compare}, the matrix of the quadratic cost is explicit, without a Neumann series, and the insertions are extracted by sums over signs instead of Cauchy's formula.
\item In Proposition~\ref{st:VIII.5}, the error term $\frac1j+x^2$ is replaced by the weaker $\frac1j+|x|$, which is enough.
\item In Lemma~\ref{lem:IIfar}, part (3), two cases for each site are enough, with another threshold for the large fields.
\item In Proposition~\ref{prop:IImain} and Section~\ref{ss:IIreinsert}, the factors $C^{|J|}$ and $\prod_v(1+C(l_v)_3)$ are replaced by $\exp(C\sum_vl_v(l_v-1)/a)$, since $l_v$ is at least a constant times $\sqrt a$ on $J$. The mean of the exponential of the quadratic form (Lemma~\ref{st:IX.3}) is estimated one variable after the other, without the interpolation in the means.
\item Lemma~\ref{lem:binomial} is replaced by a bound for $\E[\exp(Cl_v(l_v-1)/a);\,l_v\le a]$. This leaves an additional term $a\sum_vw_v^2$ in Proposition~\ref{prop:IIIout}, which is absorbed by $\mathsf L_S$ in the same way as in regime~(II).
\end{itemize}

Table~\ref{tab:imports} gives the formal counterparts of the statements quoted from \cite{BD}.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.27\textwidth}>{\raggedright\arraybackslash}p{0.67\textwidth}@{}}
\toprule
Statement used here & Formal counterpart\\
\midrule
Theorem~\ref{thm:BDlocal} & \leanname{localEstimate}\\
Proposition~\ref{prop:regular} & \leanname{RegularCount}, proved by \leanname{regularCount_of_local}\\
Proposition~\ref{prop:smalllists} & \leanname{lists_estimate}, for arbitrary degrees\\
Proposition~\ref{prop:blocks} & the upper bounds for the second moments, for arbitrary degrees: \leanname{mixedSecondMoment}\\
Proposition~\ref{prop:patterns} & \leanname{patternStep_devL}, \leanname{dev_le}: for $j\ge b$ instead of $j\ge N^{1/201}$, for every $L_0$ and an exponent $\omega>0$ depending on $L_0$; each pattern occurs there once for each labelling, which changes $\Dev$ by a bounded factor only\\
Proposition~\ref{prop:cleaning} & \leanname{cleaningStep}: for $j\ge b$ instead of $j\ge N^{1/201}$, and every $\rho<\frac1{500}$\\
Lemmas~\ref{st:VIII.1} and~\ref{lem:coef-trees} & \leanname{placements_le} and \leanname{tree_NT}, in a close form\\
(G5), absence of zeros & \leanname{gas_ne_zero}, \leanname{logGas_spec}, in a close form\\
(G1)--(G4), and the cluster sum in (G5) & not verified in this form: replaced by other arguments\\
\bottomrule
\end{tabular}
\caption{Statements quoted from \cite{BD} and their formal counterparts. Only the case $j\ge b$ of Propositions~\ref{prop:patterns} and~\ref{prop:cleaning} is used in the proof.}\label{tab:imports}
\end{table}

A formal proof of the theorems does not certify the text, which has to be read on its own.

\section*{Declaration}

\emph{Use of AI tools.} This work relies heavily on AI systems. The ideas, the proof, the text and the formalization in Lean are due to Claude Opus~5.6 (Anthropic), used through Claude Code; Claude Sonnet~5.6 was used for searches of the literature. A first, condensed version of the proof was read by a separate AI agent, which found no error and asked for four points to be completed; another one recomputed the parts of \cite{BD} on which the proof rests, except its Sections~7 and~9, which it only read. The proof was then written out again in full, in the present form, by a further AI agent, and read by another one, which found no error and asked for three small corrections. Sections~\ref{sec:zerofree}, \ref{sec:poly} and~\ref{ss:IIreinsert} adapt the text of \cite{BD}. The articles \cite{BD} and \cite{OF}, on which this one and its formal proof depend, were also produced with the help of AI systems, including Astra~6.3 for the first notes or manuscripts, and contain their own declarations. The author directed the work. \leanverified{} have been checked by the Lean kernel (Section~\ref{sec:formal}). No human expert has reviewed the paper.

\bibliographystyle{alphaurl}
\bibliography{references}

\end{document}